\documentclass[12pt,reqno]{amsart}

\advance \topmargin by -\headheight
\advance \topmargin by -\headsep
\evensidemargin \oddsidemargin
\usepackage{amsmath,amssymb,amsthm,mathtools,enumitem,booktabs}
\usepackage[unicode,hidelinks]{hyperref}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\E}{\mathbb E}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\N}{\mathbb N}
\newcommand{\ind}{\mathbf{1}}
\newcommand{\OK}{\mathcal O}
\newcommand{\Nm}{\mathrm N}

\hypersetup{bookmarksdepth=2}
\allowdisplaybreaks[2]
\ifdefined\XeTeXversion
  \DeclareFontShape{OMX}{cmex}{m}{n}{<->cmex10}{}
  \DeclareFontFamily{U}{euf}{}
  \DeclareFontShape{U}{euf}{m}{n}{<->eufm10}{}
  \DeclareMathAlphabet{\mathsf}{OT1}{cmr}{m}{n}
\fi

\title{Sarnak's Conjecture over Number Fields}
\author{Xiyu Hu}
\address{School of Mathematical Sciences, University of Chinese Academy of Sciences, China}
\email{hxypqr@mail.ustc.edu.cn}
\urladdr{https://orcid.org/0009-0007-4528-4309}
\hypersetup{pdftitle={Sarnak's Conjecture over Number Fields},
  pdfauthor={Xiyu Hu},
  pdfsubject={Ordinary Chowla correlations and M\"obius disjointness over number fields}}
\begin{document}
\begin{abstract}
Let $K$ be a number field with ring of integers $\mathcal O_K$.
We propose a proof of Sarnak's disjointness conjecture for the
M\"obius and Liouville functions of principal ideals in $\mathcal O_K$.
For every zero-entropy action of the additive group of $\mathcal O_K$,
the convergence is uniform in the starting point.
The key arithmetic step is cancellation in ordinary Chowla averages
of products of these functions along pairwise nonproportional,
nonconstant affine forms in one variable over $\mathcal O_K$,
with an arbitrary periodic weight.
We use Boyang Hu's zero-free theorem for unitary Hecke $L$-functions
in $\Re s>7/8$ and adapt Vojdanovski's argument by lifting mixed
polynomial coefficients simultaneously, controlling the displacements
of overlapping boxes and passing from prime sublattices to the full
lattice without enlarging the class of nilsequences.
\end{abstract}
\maketitle
\tableofcontents

\section{Introduction}\label{sec:statements}

Let $S$ and $T$ be commuting homeomorphisms of a compact metric space $M$.
Suppose that the $\Z^2$-action they generate has zero topological entropy.
Let $\mu_{\Q(i)}(z)=(-1)^r$ if $z$ is a product of $r$ distinct
Gaussian primes up to associates, and put $\mu_{\Q(i)}(z)=0$ if
$z=0$ or a prime square divides $z$.
For $F\in C(M)$, does one have
\begin{equation}\label{eq:gaussian}
 \lim_{N\to\infty}\sup_{y\in M}
 \left|\frac{1}{(2N+1)^2}\sum_{|m|,|n|\le N}
       \mu_{\Q(i)}(m+in) F(S^m T^n y)\right|=0\,?
\end{equation}

Two features of this question are already visible in the plane. First,
$3$ is a Gaussian prime, so $\mu_{\Q(i)}(3)=-1$, whereas $\mu(9)=0$.
Second, take $S$ to be the full two-sided shift on two symbols and $T$
to be the identity. There are $2^H$ different $H$ by $H$ arrays of the
coordinate observation. Their logarithmic count, divided by $H^2$,
tends to zero. The same holds for every fixed cylinder window, so the
action has zero entropy. Yet a single row can be any binary word.
Thus the full entropy hypothesis does not allow us to apply the
one-dimensional conjecture separately to each row.

Sarnak's disjointness conjecture \cite{Sarnak} concerns observations of
zero-entropy systems along the integers. Sun \cite[Question 1.3]{Sun}
formulated a corresponding question for aperiodic multiplicative
functions on rings of integers and proved a disjointness theorem for
polynomial nilsequences \cite[Theorem 1.4]{Sun}. We consider two
particular arithmetic functions and allow an arbitrary continuous
additive action of zero topological entropy. Our starting point on the
arithmetic side is Vojdanovski's preprint \cite{V} on ordinary Chowla
correlations. We use its proof strategy, including the recovery of
ordinary averages and the iteration on short intervals.

Let $K$ be a number field of degree $D$ and $\mathcal O=\mathcal O_K$
its full ring of integers. Fix an integral basis. Thus
$V=K\otimes_\Q\R$ is identified with $\R^D$ and $\mathcal O$ with
$\Z^D$. Give $\mathcal O$ covolume one. For $n\ne0$ define
\[
 \lambda_K(n)=(-1)^{\sum_{\mathfrak p}v_{\mathfrak p}((n))},
 \qquad
 \mu_K(n)=\lambda_K(n)\prod_{\mathfrak p}
                (1-\ind_{\mathfrak p^2\mid(n)}).
\]
Both functions are zero at zero. The definitions use prime ideals and
apply without a principal ideal assumption on the ring. Write $\Nm$
for the absolute norm of an element or an ideal. All averages below
are ordinary averages. The field and the bounded Jordan measurable
set $\Omega\subset V$ are fixed as $X$ tends to infinity.

We use the following zero-free theorem of Boyang Hu \cite[Theorem~1.2]{Hecke}.
\begin{equation}\tag{$\mathrm H_K$}\label{eq:hecke}
 L(s,\chi)\ne0\quad\text{for }\Re s>7/8
 \quad\text{for every unitary Hecke character $\chi$ of $K$.}
\end{equation}
This includes characters of infinite order and allows the usual pole
for a norm power. We display \eqref{eq:hecke} explicitly in both
theorems below to identify their analytic input. It enters the proof
directly in Lemmas~\ref{lem:prime} and~\ref{lem:ar-low}.

\begin{theorem}[M\"obius disjointness]\label{thm:field}
Assume \eqref{eq:hecke}. Let $(T^n)_{n\in\mathcal O}$ be a continuous
action of the additive group of $\mathcal O$ on a compact metric space
$M$, with zero topological entropy for the full action. For either
$w=\mu_K$ or $w=\lambda_K$, and each $F\in C(M)$, we have
\[
 \lim_{X\to\infty}\sup_{y\in M}
 \left|X^{-D}\sum_{n\in\mathcal O\cap X\Omega}w(n)F(T^n y)\right|=0.
\]
\end{theorem}

For $\operatorname{vol}(\Omega)>0$ we may divide by the number of
lattice points. In particular \eqref{eq:gaussian} follows on taking
$K=\Q(i)$ and $\Omega=[-1,1]^2$. The same conclusion holds for discs.
The starting point may vary with $X$. We make no uniformity assertion
in the field or in the action.

The following arithmetic statement implies Theorem~\ref{thm:field}.
We call $c$ periodic if it factors through a finite additive quotient
of $\mathcal O$, or equivalently through $\mathcal O/d\mathcal O$ for
some positive integer $d$.

\begin{theorem}[Ordinary affine correlations]\label{thm:affine}
Assume \eqref{eq:hecke}. Let $k\ge1$ and let $a_j,b_j\in\mathcal O$
satisfy $a_j\ne0$ and $a_i b_j-a_j b_i\ne0$ for $i\ne j$. For any
periodic $c\colon\mathcal O\to\C$ and each choice
$w_1,\ldots,w_k\in\{\lambda_K,\mu_K\}$ we have
\[
 \lim_{X\to\infty} X^{-D}\sum_{n\in\mathcal O\cap X\Omega}
                c(n)\prod_{j=1}^{k}w_j(a_jn+b_j)=0 .
\]
\end{theorem}

There is one variable in $K$, hence $D$ integral coordinates. The
coefficients $a_j$ act by multiplication in the field. For the
dynamical conclusion it suffices to take $c=1$, $a_j=1$ and
$w_j=\lambda_K$ for every $j$. Indeed, cancellation for all nonempty
subsets of a fixed box of shifts identifies the limiting distribution
of the signs in that box. The entropy assumption then permits a
uniform estimate over all starting points.

There is also an arithmetic reason to study the distribution of primes
in $K$ afresh. In the Gaussian example the primes $p\equiv3\pmod4$
divide a proportion $1/p$ of the rational integers and a proportion
$1/p^2$ of the Gaussian integers. Summing these densities over the indicated primes gives a
divergent series in the first case and a convergent one in the second. Appendix~\ref{sec:obstruction} uses this discrepancy
to construct, for each fixed $K\ne\Q$, a completely multiplicative
sign with all ordinary one-variable affine Chowla cancellations whose
prime-ideal lift has positive mean. Thus complete multiplicativity and the one-dimensional correlations
alone cannot justify this passage to prime ideals.

\subsection*{Short relations, transversality and propagation}

One way to motivate the argument is to ask what a short integer
relation says about the overlap of two pieces of a polynomial orbit.
Consider first the map $u\mapsto Wu\bmod\Z^r$ from $\R^D$ to the
$r$-torus. For $\ell\in\Z^r$, its $\ell$-th character has frequency
$W^{\mathsf T}\ell$. If $W^{\mathsf T}\ell=0$ for a short nonzero
$\ell$, the image lies in a proper subtorus, as one sees by first
dividing $\ell$ by the gcd of its entries. On a bounded window the quantitative obstruction is a
small frequency. For example, with $e(t)=\exp(2\pi i t)$,
\[
 \left|\int_{[0,1]^D} e(\ell\cdot Wu)\,du\right|
 \le \min\{1,(\pi\|W^{\mathsf T}\ell\|_\infty)^{-1}\}
 \qquad (W^{\mathsf T}\ell\ne0).
\]
This estimate just integrates in one coordinate. In our problem the
allowed translations come from pairs of prime elements, and their
distribution has to be tested at the same time as their images on the
torus. The elementary calculation suggests which integer relations
to look for.

There are two iterations. At a fixed length we join two local boxes
when suitable prime dilations overlap. To see the geometry, take
centres $hx,hy$ and a common radius $h$, with $x,y$ of size $Y$ at
each infinite place. For prime elements $p,q$ of size $Q$ near the
positive real direction, an edge and its displacement have the form
\[
       |px-qy|\le \eta Q,\qquad
       \Delta=Y\log\frac{qy}{px}.
\]
Here $\eta$ is small and the logarithm is taken near $1$ in each
component. A comparison on one edge allows a rational correction
that may depend on the edge. A second path with the same endpoints
tests whether these corrections are compatible. This iteration
changes the divisibility of the corrections while keeping $h$ fixed.
The other iteration changes $h$, hence the boxes themselves. We
then need to recover tests of the same kind on the larger boxes.

An elementary calculation illustrates the first requirement. Write
$L_j(a)$ for the action of substitution by $a$ on homogeneous
polynomials of degree $j$ in the integral coordinates. For the
Gaussian primes $\pi=2+i$ and $\bar\pi=2-i$, put $P(x,y)=x^2+y^2$.
Then
\[
  P(2x-y,x+2y)=P(2x+y,-x+2y)=5P(x,y).
\]
The ideals are coprime but $L_2(\pi)-L_2(\bar\pi)$ has a kernel.
Closing a path with two distinct products is therefore insufficient.
We arrange products $R,S$ with $\Nm R\ne\Nm S$. This one inequality
makes $L_j(R)-L_j(S)$ invertible for \emph{every} $j\ge1$, as one
sees by taking norms of monomials in the embeddings of $R/S$.

The metric geometry of tensors \cite{ETG,ATG} suggests a useful
question about these comparisons. How much information is lost if
we keep separate records of the same object at different places?
In the arithmetic tensor problem of \cite{ATG}, one allows both an
error of small Euclidean norm and an error divisible by a high power
of two. In our setting the object is a homogeneous coefficient vector
in a symmetric power of the dual coordinate space. The two constraints
on it can be seen in an elementary example.

Let $a,b\in\mathcal O\setminus\{0\}$ and let $P,Q$ have integral
coefficients and degree at most $j$. Suppose that
$P(t/a)-Q(t/b)$ is bounded by $E$ on a real box of side $R_0$.
Its homogeneous part of degree $j$ has coefficient vector $w$.
Substitution of $ab t$ for $t$ shows that $L_j(ab)w$ is integral.
On the other hand, interpolation on the box gives
\[
  1\le \|L_j(ab)w\|_\infty
     \ll_{D,j} \|L_j(ab)\|\, E R_0^{-j}\qquad(w\ne0).
\]
When the right side is less than one, the whole coefficient agrees.
The point of the simultaneous lift is to retain a common lattice in
which this comparison can be repeated. A related issue arises even
before lifting. The prime generator $p$ determines a residue class and
an Archimedean direction. Bounds for the two marginal distributions
do not in general control their joint distribution. This is why
Lemma~\ref{lem:prime} tests the product $\psi(p)\chi_\xi(p)$ of a
finite character and a continuous multiplicative character.

A second motivation comes from the geometry of Kakeya sets. A line
is determined by its intersections with two parallel hyperplanes
that it crosses. Further slices test the compatibility of these data,
as in the arithmetic approach of Katz and Tao \cite{KT}. In the
three-dimensional argument of Wang and Zahl \cite{WZ}, one also has
to control how tubes cluster on passing to a coarser scale. The two
questions here are which displacements are compatible with a fixed
pair of local shapes, and which tests remain available after passing
to a longer box.

For the first question a diameter bound would already fail for the
linear polynomial $P(u)=u_1$. Translation by any $\Delta$ with
$\Delta_1=0$ leaves it unchanged. Nevertheless, inside a bounded
region the translations with $|\Delta_1|\le\epsilon$ occupy volume
$O(\epsilon)$. Lemma~\ref{lem:flat} turns this observation into a
cover by $O(\epsilon^{1-D})$ boxes of side $O(\epsilon)$ for the
nonflat shapes in the proof. With the endpoint classes fixed,
the volume term in the prime counting estimate is therefore of order
at most $\epsilon^{1-D}\epsilon^D=\epsilon$. It is this gain of one
power, even in the presence of $D-1$ flat directions, that the
argument exploits. For the second question Theorem~\ref{thm:apx}
recovers the original class of nilsequences on the larger box. A
fixed loss in complexity at every step would accumulate over an
unbounded number of scales. The analogies here are motivational.
No theorem on tensors or Kakeya sets is needed.

Finally, an overlap at one position gives information about many
local observations. Recording a separate choice on each prime row
would spend this information too quickly. In the recovery argument
we retain a small set of observations and ask how well they predict
the others. Each time we add an observation we charge its cost against
a decrease in conditional entropy. This leads to a single predictor
that can be tested against many prime rows before any one of them is
selected. Section~\ref{sec:recovery} quantifies this last step.

\subsection*{Organization}
Section~\ref{sec:setup} gives the local criterion and an overview of
the proof. Sections~\ref{sec:spectrum}--\ref{sec:geometry} treat the
prime estimates, the simultaneous lift and the displacement bounds.
Sections~\ref{sec:arithmetic} and~\ref{sec:marked} prove cancellation
at the terminal scale. Sections~\ref{sec:apx} and~\ref{sec:shorttransfer}
pass from prime lattices to arbitrary short boxes.
Sections~\ref{sec:recovery} and~\ref{sec:weighted} recover ordinary
correlations from local uniformity. Section~\ref{sec:return} completes
the proofs of the two theorems. The appendix is independent.

\subsection*{AI statement}
Xiyu Hu proposed the number-field problem and the connections with
short integer relations, arithmetic tensor geometry and Kakeya sets.
ChatGPT developed the candidate extension of Vojdanovski's argument,
worked out the derivations and drafted the manuscript. The author
has checked and understood parts of the proposed proof. The proof
has not been fully verified by a human or formally verified.
The zero-free theorem \eqref{eq:hecke} is cited from Boyang Hu
\cite[Theorem~1.2]{Hecke}.

\section{Proof setup and overview}\label{sec:setup}

We first explain how the two iterations fit into the proof. Write
$\lambda_K(a)=(-1)^{\sum_{\mathfrak p}v_{\mathfrak p}((a))}$ also for
$a\in K^\times$, using the signed valuations of fractional ideals.
Unless specified otherwise, all constants may depend on $K$ and on
the integral basis.

\subsection*{The local criterion}
The precise intermediate target is the following, with
$Q_h=[0,h)^D\cap\Z^D$ and $|\,\cdot\,|_v$ the ordinary real or complex
absolute value. For each fixed $s\ge2$ and $L>1$ put
\[
 U_{s,L}(h,X)=
 \frac1{X^D}\sum_{\substack{n\in\mathcal O\\
                         L^{-1}X\le |n|_v\le LX\ (v\mid\infty)}}
 \big\|i\mapsto \lambda_K(n+i)\big\|_{U^s(Q_h)} .
\]
We seek $\lim_{h\to\infty}\limsup_{X\to\infty}U_{s,L}(h,X)=0$.
Theorem~\ref{thm:local-chowla} deduces all correlations of length at most
$s+1$ from this condition at order $s$. Conversely, expanding the cubes
shows that all unweighted shift correlations imply this condition at
every order. This equivalence is useful even if one changes the analytic
input used to prove local uniformity. The final dynamical argument only
uses unweighted shift correlations. Neither this equivalence nor the
last implication uses \eqref{eq:hecke}.

\subsection*{Arithmetic rigidity}
Sections~\ref{sec:spectrum}--\ref{sec:marked} address local words which
continue to correlate at a power of $\log X$. Here the two direct uses
of $(\mathrm H_K)$ are Lemmas~\ref{lem:prime} and~\ref{lem:ar-low}.
One controls prime elements tested against finite and archimedean
characters simultaneously. The other eliminates the low frequencies
of the remaining Liouville sum. Both require summing over generators
and controlling the resulting twists from the unit group.

On an overlap between two prime dilations a polynomial comparison is
initially known only up to rational coefficients and a smooth error.
In an integral basis multiplication by $a$ is a matrix. Substitution
acts on each homogeneous component by a matrix $L_i(a)$, and the
positive-degree coefficients must be lifted compatibly. The lift
in Proposition~\ref{prop:simlift} uses coprime determinants and a
single simultaneous congruence at each stage. It ends with two
products $R,S$ of different absolute norms. Taking norms in a normal
closure shows that $L_i(R)-L_i(S)$ is invertible in every positive
degree. This is where the mixed monomials are controlled.

\subsection*{Transversality}
In logarithmic coordinates distinct translations can give the same
polynomial along a whole subspace. Lemma~\ref{lem:flat} bounds the
volume of the allowed translations by slicing in one direction of
nonzero derivative. For two-step groups the mixed derivatives add
the skew matrix $W^{\mathsf T}BW$ in \eqref{eq:grad}. When $W$ has
one column this term vanishes identically. Already for $W=I_2$ the
term is the entire alternating matrix $B$. The decisive
estimate is joint distribution of the displacement $\Delta$ and
$W\Delta\bmod\Z^r$ in \eqref{eq:joint}. It excludes the thin set
in \eqref{eq:slab} unless there is a short horizontal relation. A
dimension descent then gives Theorem~\ref{thm:marked}.

\subsection*{Changing the length}
On each prime sublattice the local nilsequence can depend on the
residue class. Theorem~\ref{thm:apx} approximates the average by a
convex mixture on the full box using the original test class. Keeping
this class is necessary because the number of length changes in
Section~\ref{sec:shorttransfer} can tend to infinity. The argument
first uses two nearby prime ranges, and then a fixed number of levels
at the selected prime scale. This proves Theorem~\ref{thm:short} for
every diverging $h=X^{o(1)}$. A diagonal choice gives the required
iterated limit.

\subsection*{Returning to ordinary correlations}
Section~\ref{sec:recovery} retains the archimedean coordinate $n/X$ in
each subsequential law. The density $1/\mathrm N(n)$ in that construction
has a simple dilation rule and can be undone on compact windows by
multiplying by $\mathrm N(n/X)$. Proposition~\ref{prop:recovery} gives
one observation for an entire prime box. If there are $M$ prime
labels, recording one independent bit per label would already cost
$M\log 2$. The entropy iteration instead produces a list of words of
logarithmic cardinality $o(P^D/\log P)$.
The scale $P^D/\log P$ is the order of the number of available prime
ideals. It permits a uniform concentration estimate before the actual
word is selected. Section~\ref{sec:weighted} combines this fact with
the local criterion, a weighted change of length and the prime model
in Lemma~\ref{lem:prime-model}. Section~\ref{sec:return} then passes to
zero-entropy systems.

Symbols for the successive prime scales are local to each section.
In particular the initial divisor scale in Section~\ref{sec:recovery}
measures norm, while lengths of additive boxes always measure side.

\subsection*{Conventions on polynomial sequences}
Nilmanifolds have connected simply connected nilpotent ambient group
and a cocompact lattice, with connected rational filtration subgroups
and an adapted Mal'cev basis. The filtration starts at $G_0=G_1=G$.
Complexity bounds the degree, dimension, rationality of the basis and
Lipschitz norm. It does not bound the polynomial coefficients.
In fixed degree and dimension a polynomial loss in the rationality
or in the Lipschitz norm is allowed when explicitly indicated.
We use the ordinary normalized Gowers norm, taking the mean over
integer cubes contained in the box, followed by the $2^s$-th root.
All logarithms are natural except when the base is indicated.

\begin{lemma}[Box inverse theorem]\label{lem:boxinverse}
For fixed $D\ge1$ and $s\ge2$, a one-bounded function on
$Q_l=[0,l)^D\cap\Z^D$ of $U^s$ norm at least $\delta>0$ has correlation
of modulus at least $c_{D,s,\delta}>0$ with a one-bounded polynomial
nilsequence of degree at most $s-1$ and complexity bounded in terms
of the same data.
\end{lemma}
\begin{proof}
Embed $x$ by $1+\sum_{i=1}^D x_i(4l)^{i-1}$ and extend by zero on the
interval of length $(4l)^D$. Every supported parallelogram identity
lifts coordinatewise since digit differences cannot cause a carry.
The face identities characterize cubes, so all supported cubes correspond
bijectively. The two cube counts used for normalization are comparable
to $l^{D(s+1)}$. Apply the one-dimensional inverse theorem
\cite{GTZ,LSS} (Fourier inversion and Parseval if $s=2$) and restrict
back along the affine embedding, preserving polynomial degree.
\end{proof}

\section{Prime elements, smooth weights and spectral comparison}\label{sec:spectrum}

In this section $\mathcal P$ consists of the generators $p$ of prime ideals in
$QU$, where $U$ is a fixed sufficiently small closed box about $1$ in $V^\times$.
Here and below $p\in QU$ refers to the generator, not to its ideal. Distinct
generators in this box give distinct ideals, since $U/U$ meets the unit group
only at $1$. Put $N=|\mathcal P|$. A prime element of residue degree greater
than one can be included. The number of generators of any one absolute norm
in $QU$ is at most $D$.

Write $G=V^\times$, $G^1=\ker\Nm$, $a^1=a/(\Nm a)^{1/D}$, and let $d^\times a$
be multiplicative Haar measure. On $G$ use logarithms of the absolute values,
angles in radians at the complex places, and signs at the real places. The dual
is a product of real, integral and finite factors. Write $|\xi|$ for the
Euclidean size of the unbounded components of a frequency. In particular
$\chi_\xi(a)=(\Nm a)^{it}\chi_\sigma(a^1)$ for suitable $(t,\sigma)$ of
comparable combined height. The letters $X$ and $Y$ below can denote different
large parameters.

\begin{lemma}[Prime sum]\label{lem:prime}
Let $\psi$ be a character of $(\mathcal O/b\mathcal O)^\times$ extended by
zero, $b$ a positive integer. Let $w$ be smooth, supported in a fixed compact
subset of $G$. If $b+|\xi|\le Y^C$, $(\log Y)^B\le Q\le Y$ with $B$ sufficiently
large in terms of the field, then
\[
 \frac{\log Q}{Q^D}\sum_{(p)\ {\rm prime}} w(p/Q)\psi(p)\chi_\xi(p)
 \ll_{A,C,w}
 {\bf1}_{\psi=1}(1+|\xi|)^{-A}+(Q^D/\log Q)^{-1/10}.
\]
The sum is over elements. For both characters trivial, with $b=1$, the main
term is a fixed positive constant times
$\int_G w(u)\Nm u\,\frac{\log Q}{\log\Nm(Qu)}\,d^\times u$.
The error constant uses finitely many smooth seminorms on the fixed compact.
In particular $N\asymp Q^D/\log Q$. In a box of relative side $\eta$ about
$1$, or inside $U$, this order is multiplied by $\eta^D$ when
$\eta^{-1}=Q^{o(1)}$.
\end{lemma}

\begin{proof}
We give the details because a zero-free region for finite-order characters
alone does not give the spectral comparison used here. We use the strip
$\Re s>7/8$ in \cite[Theorem 1.2]{Hecke} for all unitary Hecke characters.
On principal ideals prime to $b$, periodize over the units $\mathcal U$
by summing
$\psi(e)\chi_\sigma(ev) w(r^{1/D}ev)$ over $e\in\mathcal U$,
where $r=\Nm p/Q^D$ and $v=p^1$. The resulting function of $v$ transforms
by $\psi^{-1}$ on $\mathcal U$. Fourier expansion on the compact quotient
$G^1/\mathcal U$ with this twist gives
\[
 \sum_{\tau|_{\mathcal U}=\psi^{-1}} c_\tau(r)\chi_\tau(v),
 \qquad
 |(r\partial_r)^j c_\tau(r)|\ll_{j,A,w}(1+|\tau-\sigma|)^{-A}.
\]
Indeed unfolding gives the Fourier transform of $w(r^{1/D}\cdot)$ on $G^1$
translated by $\sigma$, with a fixed measure constant. The allowed frequencies
form a translate of a fixed discrete subgroup of bounded local multiplicity.
The finite sign components are included. The function
$\psi(p)\chi_\tau(p^1)$ is well defined on principal fractional ideals prime
to $b$ (extend multiplicatively). It extends to the full group of ideals
prime to $b$ by extraction of roots in the circle. Averaging over extensions
inserts the principal-class restriction. These are Hecke characters by the
ray condition, with finite conductor dividing $b\mathcal O$ and archimedean
parameters controlled by $1+|\tau|$.

For clarity, the smoothed prime ideal formula used on each term follows by
applying Mellin inversion to $-L'/L$ with weight $c_\tau(r)/\log(Q^D r)$
and with the imaginary shift $t$. Move the line to
$\sigma_0=7/8+1/100$. On that line, after allowing for a simple pole, the
logarithmic derivative is
\[
 O_K\big(\log^2(3b(2+|t|+|\tau|+|\Im s|))\big).
\]
This follows from the partial fraction formula for the completed Hecke
function, grouping zeros within height one and using the zero count
$O_K(\log(3b(2+|t|+|\tau|+|\Im s|)))$ there. The fixed gap $1/100$
bounds each nearby denominator. Equivalently subtract the logarithmic
derivative at real part $2$ and sum the remaining inverse-square tails.
The count follows by taking real parts of the completed logarithmic derivative
at $2$ and using Stirling's formula. Omitted Euler factors obey the same bound.
The rapidly decreasing Mellin transform permits the shift and summation over
$\tau$. Prime powers and the finitely many missing prime ideals cost
$O_w((Q^{D/2}+\log(2b))\log^2(2Q))$ before normalization.
The normalized line integral is
$O_{C,w}(Q^{-D(1-\sigma_0)}\log^3(2Y))$, sufficient by increasing $B$.

A pole requires the extension before the $t$ shift to be a norm power.
Testing positive rational integers $1\bmod b$ forces that power to be
trivial (the ratios of successive such integers tend to one).
In every invertible residue class the points $p^1$ of \emph{all} nonzero
integral elements in that class are dense in $G^1$, by lattice rounding
on rays. Thus $\tau$ and $\psi$ must both be trivial. Radial integration
by parts and the displayed bound for $c_\tau$ give the stated decay in
that case. Unfolding the constant term gives the indicated main term.
Smooth minorants and majorants on boxes at scale $\eta$ have derivatives
of polynomial size in $\eta^{-1}$, giving the last assertion. For fixed
small scales independent of $Y$ one can always take $Y$ comparable to $Q^2$.
\end{proof}

\subsection{Labelled vertices and small displacement sets}

Take a $1$-separated set $\mathcal A\subset Y\Omega$, $\Omega$ fixed compact
in $G$ and $Q=Y^{o(1)}$ with the above logarithmic lower bound.
Throughout, $x$ and $y$ here may be real archimedean points. The displacement
$\Delta=Y\log(qy/(px))$ uses the local real logarithm in the identity component,
with the angle chosen near zero. Only ratios near $1$ enter. The coordinates
of the logarithm run over $\R^D$.
We count prescribed edges satisfying $|px-qy|\le c_0Q$, where $c_0$
is small enough for uniqueness of $y$ for fixed $x,p,q$ and conversely.
The following bounds also majorize arbitrary subsets of those edges.

\begin{lemma}[Expansion and operator comparison]\label{lem:expansion}
For $S,S'\subset\mathcal A$ restrict $\Delta$ to a fixed bounded region
and a box of side lengths $w_i\in[Y^{-1},1]$. Optionally let $H$ be a
quotient of $(\mathcal O/b\mathcal O)^\times$, $b\le Y^C$, attach labels
$a_x\in H$, and require $p,q$ invertible modulo $b$ and $q a_x=p a_y$
in $H$. The count divided by $N^2$ is
\begin{equation}\label{eq:expansion}
 \ll N^{-1/10}\sqrt{|S||S'|}
      +\frac{\prod_i w_i}{|H|}\frac{|S||S'|}{Y^D}.
\end{equation}
Without the optional restriction take $|H|=1$. With vertex measure $Y^{-D}$,
the edge kernel $T(x,y)=Y^D N^{-2}\#\{(p,q)\text{ retained}\}$
has the entrywise upper bound
\begin{equation}\label{eq:spectral}
 0\le T(x,y)\le B_*(x,y)+E_*(x,y),\qquad
 |B_*|\ll1,\quad \|E_*\|_{\rm op}\le N^{-1/10}.
\end{equation}
\end{lemma}
\begin{proof}
For any translated frequency box of sides $L_i\ge Y$,
\[
 \int_{\rm box}\left|\sum_{x\in S} a'_x\chi_\xi(x)\right|^2d\xi
 \ll \prod_i L_i\sum_x |a'_x|^2 .
\]
Here integration includes counting on the integral dual and the finite sign
group. Split into sign components. In logarithmic coordinates the points
are separated by $\gg1/Y$ in the product metric. Majorize the frequency box
by a product of suitably dilated squared sinc functions whose inverse transform
is supported within the separation radius. On angular components periodize
the inverse transform. Only the diagonal survives.

Use a nonnegative smooth weight supported inside $G$ and at least one on $U$
to enlarge both prime sums. Majorize the displacement box by a translated
product of squared sinc functions in its coordinates, at the indicated widths,
and periodize the angles with period $2\pi Y$. Its transform on $G$ is bounded
by $O(Y^{-D}\prod w_i)$ with support of widths $O(Y/w_i)$. The identity sign
restriction costs a finite Fourier sum. Character orthogonality in $H$ adds a
normalized sum over $\widehat H$. The prime factor in each term is the square
of the modulus of a normalized sum in Lemma~\ref{lem:prime}. The squared
error $O(N^{-1/5})$ gives the first term by the preceding mean square inequality
and Cauchy--Schwarz. The integrable main bound uses the trivial position
bounds, and only the trivial character of $H$ contributes. This proves
\eqref{eq:expansion}. For \eqref{eq:spectral} take centered majorants of
constant width covering the allowed displacements, with nonnegative transform.
After the factor $Y^D$ the spectral density is bounded by
$C_A(1+|\xi|)^{-A}+O(N^{-1/5})$ on a box of widths $O(Y)$.
Its minimum with the first term gives the bounded kernel. The remaining
density gives an operator of norm $O(N^{-1/5})$ by the same mean square
inequality in vertex measure, proving the claim.
\end{proof}

\section{Simultaneous lifting of polynomial comparisons}
\label{sec:field-lift}

We give a common argument for scalar phases and for the centre of a
two-step group. We use the graph construction of \cite[Sections A.21--A.25
and A.28]{V}. In several variables it is important to lift the entire
polynomial at once. The lattice at a given level is a pullback lattice,
and different prime elements over the same rational prime must be
treated as a single colour.

Use the full set $\mathcal P$ of prime elements in $QU$ of size
$N\asymp Q^D/\log Q$ and
the position region $Y\Omega$ of Lemma~\ref{lem:expansion}. Here
$\Omega$ is compact in $V^\times$, $U$ is a fixed sufficiently small
neighbourhood of $1$, and
\[
 (\log Y)^{B_0}\le Q\le Y^{o(1)},\qquad Q^{20}\le h\le Y .
\]
We take $B_0>10^6$ sufficiently large. All lower bounds by inverse powers of
$T$, including the one on $\sigma$ below, have fixed exponents specified
before the small exponent $c$ is chosen. The norm on $V$ is a fixed Euclidean
norm. Choose $\eta_0>0$ sufficiently small that for fixed $x,p,q$ there
is at most one $y$ in a $1$-separated set satisfying
$|px-qy|\le\eta_0 Q$. This follows from $\|q^{-1}\|_{\rm op}\ll Q^{-1}$
for multiplication by $q^{-1}$. All polynomial coefficients on $V$
refer to a fixed integral basis of $\mathcal O$.

\begin{proposition}[Simultaneous lifting]\label{prop:simlift}
Fix $d\ge1$, $r\ge0$ and a constant $C_0$. Let $2\le T\le N^c$,
where $c>0$ is sufficiently small in terms of the fixed data.
Let $A\subset Y\Omega$ be $1$-separated, with a symmetric family of
distinct edges
\[
 e=(x,y,p,q)\in A^2\times\mathcal P^2,\qquad
 |px-qy|\le\eta_0Q,\qquad |E|\ge T^{-1}Y^DN^2.
\]
The reverse edge is $(y,x,q,p)$. On $\R^r\times\R$ take the law
\[
 (v,z)(v',z')=(v+v',z+z'+B(v,v')),
\]
where $B$ is an alternating bilinear form with integer coefficients
of size at most $T$. For $x\in A$ let $g_x=(v_x,z_x)$ have polynomial
coordinates on $V$ of total degree at most $d$. The coefficients of
$v_x$ have size at most $Y^{C_0}$. Suppose on each edge
\begin{equation}\label{eq:lift-comparison}
 g_x(qt)=\varepsilon_e(t)\,g_y(pt)\,(c_e,D_e(t)),
 \qquad c_e\in\Z^r,\quad D_e\in\Z[t_1,\ldots,t_D],\quad \deg D_e\le d,
\end{equation}
where the coordinates of $\varepsilon_e$ are bounded by $T$ on
$|qt-hx|\le h$. Use inverse factors for reversed comparisons, allowing
a fixed power of $T$ in the smooth bound. Then for some fixed $C$
at least one of the following conclusions holds.
\begin{enumerate}
\item There is $0\ne\ell\in\Z^r$ with $|\ell|\le T^C$ such that on
at least $T^{-C}Y^D$ vertices
\[
 \ell\cdot v_x(t)=R_x(t)+O(T^C)\qquad (|t-hx|\le h),
\]
with $R_x$ rational of degree at most $d$ and denominator at most $T^C$.
\item On a symmetric subfamily of at least $T^{-C}Y^DN^2$ edges
one can replace $z_x$ by $\beta_x=z_x-R_x$, with $R_x$ rational of
degree at most $d$ and one common denominator at most $T^C$.
All nonconstant coefficients of $\beta_x$ have size $Y^{O(1)}$.
The comparisons \eqref{eq:lift-comparison} hold with exactly the same
$\varepsilon_e,c_e$ and with $D_e(t)$ replaced by $D_e(0)$.
\end{enumerate}
In particular only the second alternative is possible when $r=0$.
\end{proposition}

In the proof, polynomial bounds mean $O(T^{O(1)})$, with constants
depending only on fixed data. A positive mass means at least
$T^{-O(1)}$. We may shrink $c$ to absorb any fixed list of polynomial
losses into any prescribed positive power of $N$.

\subsection{A robust set for paths}

Choose $L=C_\Omega Y^D$ such that $|A|\le L$ and put mass $1/L$ on
each vertex, writing $\mu$ for this measure. An edge has mass
$1/(LN^2)$, and a labelled path of length $j$ has mass $1/(LN^{2j})$.
For a symmetric subgraph let $\mathcal T(x,y)$ be $L/N^2$ times
the number of its labels from $x$ to $y$, acting with measure $\mu$.
Its row and column integrals are at most one. By
Lemma~\ref{lem:expansion}, with the constant change in normalization,
\[
 0\le\mathcal T(x,y)\le B_*(x,y)+E_*(x,y),\qquad
 \|B_*\|_\infty\ll1,\quad\|E_*\|_{\rm op}\le \epsilon=N^{-1/12}.
\]
Applying this to absolute values gives
\begin{equation}\label{eq:lift-L1}
 |\langle f,\mathcal T g\rangle|
 \ll\|f\|_1\|g\|_1+\epsilon\|f\|_2\|g\|_2.
\end{equation}
Discard pairs $p,q$ above the same rational prime. Each rational
prime accounts for $O_K(1)$ labels, by ideal factorization and the
bounded number of units in a compact subset of $V^\times$. The cost
is $O(N^{-1})$ in mass. Choose $d_0\gg T^{-1}$ sufficiently small
and delete vertices of degree below $d_0N^2$, losing at most $2d_0$
in mass. The remaining graph has positive mass.

We record the path argument of \cite[Lemma A.15]{V} to specify its
uniformity. There is a $\kappa\gg d_0^6$ such that for any
$0<\sigma\le\kappa/10$ of inverse polynomial size one can find
$U_0$ of measure at least $\kappa$ with
\begin{equation}\label{eq:lift-path}
 \langle 1_S,\mathcal T^4 1_{S'}\rangle\ge\beta,\qquad
 S,S'\subset U_0,\quad \mu(S),\mu(S')\ge\sigma,
 \qquad \beta\gg(\kappa\sigma)^{O(1)}.
\end{equation}
Here $\kappa$ is independent of $\sigma$.
Indeed the remaining measure $m$ is $\gg d_0$ by
\eqref{eq:lift-L1}. Truncate the real orthonormal spectral expansion
of $\mathcal T$ at $|\lambda_j|\ge a=\epsilon^{1/8}$ to obtain $J$.
Write $M_2=\sum_j\lambda_j^2$ and $G=\sum_j|\lambda_j|f_j^2$ over
these indices. Row Cauchy--Schwarz gives $a^2G\le\mathcal T G$, so
\eqref{eq:lift-L1} gives $\|G\|_2\ll M_2/a^3$. Consequently
\[
 M_2^2=\left(\iint\mathcal T(x,y)J(x,y)\,d\mu(x)d\mu(y)\right)^2
 \le\iint\mathcal T(x,y)J(x,y)^2\,d\mu(x)d\mu(y)
 \ll M_2+\epsilon\|G\|_2^2 .
\]
For the error expand $J(x,y)^2$ against $E_*$ and test on
$f_i f_j$. Thus $M_2\ll1$. Put $H=J^2$ by composition,
$b(x)=1+H(x,x)$ and $F(x,y)=H(x,y)^2/(b(x)b(y))$.
Then $0\le F\le1$, $\int b\ll1$ and
$\iint F\gg(\iint H)^2\gg d_0^6$ since
$\|H-\mathcal T^2\|_{\rm op}\le a^2$. On any rectangle $S\times Z$,
\[
 \iint_{S\times Z} F\,d\mu\,d\mu
 \le \langle 1_S,\mathcal T^2 1_Z\rangle+O(a^2).
\]
In fact replacing one factor $H$ by $\mathcal T^2$ costs at most
$a^2M_2$ by expanding the other in its eigenbasis. The remaining
multiplier has modulus at most one.

Let $D_*(x,y)=1_{F(x,y)\ge h_0}$, choosing
$h_0,\kappa\asymp d_0^6$ sufficiently small that $\iint D_*\ge4\kappa$.
For $z$ distributed by $\mu/m$ the set
$U_0=\{x:D_*(x,z)=1\}$ has measure at least $\kappa$ with probability
at least $\kappa$. The expected mass in $U_0^2$ of pairs with
common neighbourhood of measure below $v=\kappa\sigma^2/100$
is at most $mv$. Thus one may take $U_0$ of the required size with
exceptional mass at most $\sigma^2/2$. If $A_S(w)=\int_S D_*(x,w)d\mu(x)$,
then $\int\min(A_S,A_{S'})\ge\int A_S A_{S'}\ge v\sigma^2/2$.
Apply the rectangle bound on $Z=\{\mathcal T^2 1_S\le\mathcal T^2 1_{S'}\}$
and its complement, using $F\ge h_0D_*$. This bounds the integral
of $\min(\mathcal T^2 1_S,\mathcal T^2 1_{S'})$ below by
$h_0v\sigma^2/2-O(a^2)$. Cauchy--Schwarz proves \eqref{eq:lift-path}.

Take $t_0=d_0\kappa/100$ and $\sigma$ at most a sufficiently small
constant times $t_0^4$, with a further polynomial reduction specified
below. Pruning the bipartite graph from $U_0$ to the remaining vertices
at threshold $t_0N^2$ leaves $U_1\subset U_0$ and $W_1$ of measures
at least $t_0$, each with that minimum degree into the other.
This costs at most $4t_0$ in mass. Put $V_0=U_1\cup W_1$ and
$t_1=\min(t_0,\beta/1000)$. Form $V_i$ by adding all vertices with
degree at least $t_1N^2$ into $V_{i-1}$, for $1\le i\le4$.
Restrict to $V_4$. In paths starting from $U_1$ the mass leaving these
sets at the first failed step is at most $4t_1$ by the row and column
bounds. Thus \eqref{eq:lift-path} holds on $U_1$ with $3\beta/4$.

We will perform $J_0=\lfloor(\log Y)^{10}\rfloor$ rounds. In each
round allow external deletions of at most $N^{-\gamma/2}$ in edge mass,
where $\gamma=10^{-4}$. Then prune, one vertex at a time, to maintain
the requirements into the designated sets with thresholds halved.
For the set $R$ pruned up to any point, \eqref{eq:lift-L1} on the
initial graph gives
\[
 (t_1/2)\mu(R)\le J_0 N^{-\gamma/2}
       +C\mu(R)^2+C\epsilon\mu(R).
\]
Every lost required edge was deleted externally or went to an earlier
pruned vertex. Take $B_0$ large enough that $J_0\le N^{\gamma/4}$.
As increments are $1/L$, the measure cannot cross $t_1/(8C)$, so
$\mu(R)\ll N^{-\gamma/4}/t_1$. The loss in paths is at most
$4(J_0N^{-\gamma/2}+2\mu(R))$. Hence throughout the construction
the surviving $U_1,W_1$ have measures at least $t_0/2$ and the path
bound on $U_1$ holds with $\beta/2$. This is a cumulative estimate.

\subsection{Coefficient lattices and local comparisons}

For $a\in K^\times$ let $L_i(a)$ denote substitution $t\mapsto at$
on degree-$i$ homogeneous coefficient columns, of dimension $m_i$.
These maps commute and $L_i(ab)=L_i(a)L_i(b)$. For $a\in\mathcal O$
they are integral, and
\[
 |\det L_i(a)|=(\mathrm N a)^{i m_i/D}.
\]
Indeed over $\C$ the eigenvalues are the monomials of degree $i$
in the $D$ embeddings of $a$, with common multiplicities given by
the monomial basis. Assign to a prime element the colour of the
rational prime below it. In particular products with disjoint
colour sets give matrices with coprime determinants.

Two distinctions in this argument are already visible in $\Z[i]$.
The prime elements $2+i$ and $2-i$ generate coprime ideals, yet both
multiplication matrices have determinant $5$. Furthermore substitution
of either element in the quadratic polynomial $x^2+y^2$ gives
$5(x^2+y^2)$. Thus the difference of the two degree-two substitutions
is singular. We will need coprimality of rational colours for lattice
intersections, and unequal absolute norms to close a path.

For $M\in\mathcal O\setminus\{0\}$ put
\[
 \Lambda_M=\bigoplus_{i=1}^d L_i(M)\Z^{m_i},\qquad
 \mathfrak D_M=\Z\oplus\Lambda_M .
\]
A comparison has level $M$ if its right factor lies in
$\Z^r\times\mathfrak D_M$. This condition survives composition,
inversion and substitution by any integral multiplier.
Indeed $g_1=E_1 g_2 R_1$ and $g_2=E_2 g_3 R_2$ give
$g_1=(E_1E_2)g_3(R_2R_1)$. The possibly large horizontal entries
of the right factors do not enter the left error.
When $a,b$ have disjoint colour sets,
\begin{equation}\label{eq:lift-intersection}
 L_i(a)^{-1}L_i(M)\Z^{m_i}\cap L_i(b)^{-1}L_i(M)\Z^{m_i}
       = L_i(M)\Z^{m_i}.
\end{equation}
Cancel $L_i(M)$ and use the adjugate identity for each matrix.
This needs no coprimality with $M$.

We shall repeatedly use polynomial interpolation. A polynomial of
bounded degree that is bounded by $H$ on a ball of radius $R$ is
bounded by $O((1+C)^dH)$ on the concentric $C$-fold enlargement
for degree at most $d$. If its highest positive degree is $i$,
its homogeneous coefficient vector there has norm $O(HR^{-i})$,
independently of the centre. These assertions follow by translation
and rescaling. Products of one or two labels have all archimedean
absolute values comparable to the corresponding power of $Q$.
Suppose $P(t/a)-P'(t/b)$, for integral polynomials $P,P'$ and such
products $a,b$, is polynomially bounded on a ball of radius
$\gg h/Q$. A highest nonzero positive coefficient vector $w_i$ would
give
\[
  1\le |L_i(ab)w_i|\ll T^{O(1)}Q^{4i}(Q/h)^i<1.
\]
Thus only a constant difference is possible. For coefficients at
level $M$, \eqref{eq:lift-intersection} then recovers level $M$ for
the common positive part when the colours are disjoint. In particular
none of these comparisons incurs any condition-number loss from $M$.

We assume the first conclusion of Proposition~\ref{prop:simlift} fails
with sufficiently large polynomial bounds. We may impose the
corresponding exclusion at every vertex before constructing the robust
graph. Indeed for each nonzero integral form of polynomial height the
exceptional vertices, even with denominators varying up to a fixed
polynomial bound, can be discarded. There are polynomially many forms,
and the degree is at most $N^2$, so the total cost can be made less
than $1/(4C_\Omega T)$ in mass. This only changes the initial choice
of $d_0$ by an absolute factor. All exclusion bounds below will be
specified using only the original comparison bounds and a fixed
number of enlargements.

At each $x$ mark a polynomially bounded number of colours so that
for a product $a$ of one or two unmarked labels one cannot have
\begin{equation}\label{eq:lift-forbid}
 k\cdot v_x(at)=P(t)+O(H)\quad (|at-hx|\le h),\qquad
 0\ne k\in\Z^r,\quad |k|\le H,\qquad P\in\mathfrak D_1 ,
\end{equation}
where $H$ is a prescribed polynomial bound. For a fixed $k$, mark
the colours of one offending product if it exists. Another offending
product of disjoint colours would by interpolation and
\eqref{eq:lift-intersection} yield an integral approximation to
$k\cdot v_x$ on the original ball. This contradicts the exclusion.

The following uniqueness will be used only for a bounded number of
composed comparisons. If
$g_x(at)=E_i(t)g_y(bt)(c_i,D_i(t))$ for $i=1,2$ at level $M$,
with $a$ as above and both left factors polynomially bounded on
$|at-hx|\le h$, then $D_1-D_2$ is constant. In fact $c_1-c_2$ is
polynomially bounded and the centre of $E_2E_1^{-1}$ is
\[
 2B(v_x(at),c_1-c_2)+D_1(t)-D_2(t)-B(c_2,c_1).
\]
By \eqref{eq:lift-forbid} the form $2B(\,\cdot\,,c_1-c_2)$ must
vanish, taking $H$ large enough. The claim follows by interpolation
on a ball of radius $\gg h/Q^2$. For $r=0$ no marking is needed.

\subsection{Clusters and transport}

Work at one level $M$, initially $1$. Call $(x,p)$ and $(y,q)$ related
at radius $C$ if $|px-qy|\le CQ$ and a level-$M$ comparison exists
with left factor bounded by $C$ on both balls of radius $h/Q$ centred
at $hx/q,hy/p$. A cluster is a set of pairwise related points.
Original edges are related at a polynomial radius. Each cluster has
$O((1+C)^{O(1)})$ points per colour by separation. Every radius and
every comparison bound below is obtained by a fixed number of
polynomial increases. In particular, substituting a comparable label
and comparing on either endpoint ball costs only a polynomial factor.
For detail, two centres differ by $O(Ch/Q)$ by the location condition,
and division by a further label changes both the scale and this
distance by comparable factors. Interpolation applies to the left
coordinates, which have bounded degree by the group law.

Two points $(x,p),(z,r')$ with sufficiently many common neighbours
of distinct colours are related at a larger polynomial radius.
Indeed a neighbour with label $a$ gives
\[
 g_x(r'at)=E_a(t)g_z(pat)(c_a,D_a(t)).
\]
After $t\mapsto t/a$ all left factors are bounded on the required
balls. The integer vectors $c_a$ vary in a ball of polynomial radius
by the horizontal equation. Choose two labels of different colours
with the same vector. Their left factors differ only by a bounded
central correction, so that $D_a(t/a)-D_b(t/b)$ is bounded there.
Interpolation and \eqref{eq:lift-intersection} prove the claim.
A second rule concerns related pairs
\[
 ((x,p),(y,q)),\quad ((x',p),(y',q)),\quad ((x,s),(x',s')) .
\]
Then $|sy-s'y'|\ll CQ$ with a fixed implied constant, and unless
$(y,s),(y',s')$ are related at a larger polynomial radius,
there are at most polynomially many choices of $p$ for fixed
$y,y',s,s'$. Compose the three comparisons to compare
$g_y(s'pt)$ with $g_{y'}(spt)$ via $g_x(s'qt),g_{x'}(sqt)$
and run the preceding argument with varying $p$.

Here are the covering and transport counts, keeping polynomial
factors explicit as $T^{O(1)}$. For a given radius there are covering
clusters $K'$ of enlarged radius with
$\sum |K'|\ll T^{O(1)}LN$, such that each point of any cluster $S$
of size at least $N^{.99}$ at the given radius belongs to one of
size at least $|S|$ in the cover. Except at $O(T^{O(1)}LN^{.04})$
labelled points, the union of all such $S$ through the point is empty
or is a cluster at a polynomial radius. Call such points regular.
To verify this choose greedily largest eligible clusters $F_i$ subject
to pairwise intersections smaller than $m_0$, where $m_0$ is polynomial
and large enough to force the union of two clusters meeting in
$m_0$ points to have bounded enlarged radius, by the common neighbour
rule. In a window of radius $O(CQ)$ for $px$, all clusters meeting
the window have $O(T^{O(1)}N)$ available points. For $m$ choices
meeting it, Cauchy--Schwarz on their multiplicity gives
\[
 m^2N^{1.98}\ll T^{O(1)}N(mN+m^2m_0).
\]
Thus $m\ll T^{O(1)}N^{.02}$. Enlarge each $F_i$ by every eligible
cluster meeting it in at least $m_0$ points. Two applications of the
common neighbour rule give bounded enlarged radius. Two enlargements
meeting in sufficiently many points again have bounded union.
All smaller nonempty intersections have total size
$O(T^{O(1)}LN^{.04})$ by the local count and a cover of the location
range by $O(L)$ windows. This proves regularity. For the covering,
at each point choose a largest eligible $S$ through it and assign the
point to the first $F_i$ meeting $S$ in at least $m_0$ points.
Then $|F_i|\ge|S|$. Add the assigned points to $F_i$ to obtain $K'$.
The sum of the original sizes is at most $|A|N$ plus the sum of their
pairwise intersections, which proves the asserted bound.

Fix a label $p_*$. For each edge $(x,y,p,q)$ count triples $(x',y',s)$
with $(x',y',p,q)$ an edge and $(x,p_*),(x',s)$ related, but
$(y,p_*),(y',s)$ unrelated at the increased radius of the second rule.
The total is $O(T^{O(1)}LN^2)$, by choosing $y,y',s$ using location,
then $p$ by the second rule, then $q$, which determines $x,x'$.
Also count pairs of further edges $(x_i,y_i,p,q)$ with labels $s_i$,
$i=1,2$, where $(x,p_*),(x_1,s_1)$ and $(x_1,s_1),(x_2,s_2)$
are related, but the latter relation fails at the increased radius on
the target pair. The total is $O(T^{O(1)}LN^3)$, by applying the
first count to the indexed edges for each $s_1$ and using location
for $x,y$. Outside $O(T^{O(1)}LN^{1.05})$ edges the counts are at most
$N^{.95},N^{1.95}$ respectively. On such an edge suppose a cluster
through $(x,p_*)$ has a subset of size $s_0\ge N^{.989}$ containing
this point, each member $(x',s)$ having a corresponding edge
$(x',y',p,q)$. The targets $(y',s)$ are distinct by uniqueness of
the source. Among them $(y,p_*)$ is related to all but $o(s_0)$
others and all but $o(s_0^2)$ pairs are related. Retain those of
degree at least $3s_0/4$. This retains $(y,p_*)$ and at least $s_0/2$
targets. Each two have enough common neighbours of different colours
to give a cluster at a further polynomial radius.

\subsection{One simultaneous lift}

Consider length-two walks in the current labelled graph with middle
point $(u,a)$ over the surviving $U_1$. By Cauchy--Schwarz over the
labels at $u$ there are at least $t_0^3LN^3/8$ such walks.
There are $O(LN^2)$ endpoint pairs by location and $O(LN^2)$ walks
with endpoint colours equal, by uniqueness per label. For fixed
endpoints of distinct colours group walks by the sum of their two
oriented right horizontal vectors. There are at most $J_1=T^{O(1)}$
possible sums. Indeed composition and removal of the common
intermediate label over the reals show that the sum differs from the
same endpoint horizontal difference by a polynomially bounded amount.
All middle points of a single class form a cluster at polynomial
radius. For two middle points the paths between them via the two
endpoints have equal horizontal sums by subtraction. Cancelling the
two intermediate endpoint labels gives bounded central difference
as in the common neighbour argument, and their distinct colours
give level $M$ by \eqref{eq:lift-intersection}.

Now specify $\sigma=c_1t_0^4/(1+J_1)$ with $c_1$ small. The bound
$J_1$ uses only the original smooth bounds and is independent of the
path parameters and of $M$. Classes of size below $\sigma N$ cost
$O(J_1\sigma LN^3)$ walks. Each middle point accounts for at most
$N^2$ walks. It follows that for at least $\alpha N$ choices of
$p_*$, with $\alpha\gg t_0^3$, at least $4\sigma L$ points $(u,p_*)$
over $U_1$ belong to these initial clusters.

Use radii $C_i$, $0\le i\le12$, starting with the initial cluster
bound, each next one large enough for covering and then transport.
Include regularity at the last radius. All bounds are polynomial,
so the marking and exclusion thresholds above can now be fixed.
For some available $p_*$ there are nested symmetric sets of edges
$E_s\subset E_w$ with omitted masses, relative to the current graph,
at most
\[
 K_1\alpha^{-1}(\theta+N^{-.8}),\qquad
 K_1\alpha^{-1}N^{-\gamma}
\]
respectively, where $K_1$ is polynomial and independent of $\theta$.
Take $\theta=c_2\alpha\beta/K_1$ with $c_2$ small, so that
$\theta\ge N^{-\gamma}$. We require the following properties.
\begin{enumerate}
\item The endpoints with label $p_*$ are regular at all radii, and
at least $3\sigma L$ of the initial points are regular. Neither label
of a retained edge is marked at either endpoint.
\item The two transport counts at all covering radii satisfy the
bounds $N^{.95},N^{1.95}$.
\item For each covering cluster through $(x,p_*)$ and retained edge
$(x,y,p,q)$, at least a fraction $\xi$ of its members $(x',s)$ have
a corresponding edge $(x',y',p,q)$ in the current graph before
deletions. Here $\xi=\theta$ on $E_s$ and $\xi=N^{-\gamma}$ on $E_w$.
\end{enumerate}
To see this, average over the available choices. The expected number
of irregular points is $O(T^{O(1)}\alpha^{-1}LN^{-.96})$, and the
marking cost is $O(T^{O(1)}/N)$ by bounded colour multiplicity.
The transport estimates hold for each choice outside the indicated
exceptional edges. For the last property fix a covering cluster and
$p,q$. When the property fails, fewer than $\xi$ times its size
can be choices of $(x,p_*)$ on a witnessing edge, each with unique
$y$. Sum the covering sizes, multiply by $N^2$ and divide by
$\alpha N$. Markov's inequality and symmetric deletion give the
claims simultaneously. This argument uses covering families chosen
before $p_*$.

Starting from the regular initial points, take four steps along $E_s$.
The mass lost in four-step paths is at most $\beta/4$, so
\eqref{eq:lift-path} leaves fewer than $\sigma L$ points of $U_1$
unreached. Take one step along $E_w$. If the unreached set of $W_1$
has measure $u$, the degree condition and \eqref{eq:lift-L1} give
\[
 (t_0/2)u\ll K_1\alpha^{-1}N^{-\gamma}
                  +\sigma u+\epsilon\sqrt{\sigma u}.
\]
Hence $u\ll T^{O(1)}N^{-\gamma}$ by the choice of $\sigma$. One more
weak step reaches all but this order of mass in $U_1$ by the degree
and column bounds. Four more weak steps give the same estimate for
$V_1,\ldots,V_4$, using $t_1/2$ in the degree condition.

At a reached source replace its cluster by a covering cluster of at
least equal size, select the members witnessing the last property,
including the source, and transport to a cluster through the target.
Including one final transport for checking edges, all required sizes
are at least
\[
 \sigma N(\theta/2)^4(N^{-\gamma}/2)^7\ge N^{.995}
\]
for sufficiently small $c$. At every reached $x$ the regular union
$S(x)$ at the last radius therefore contains the needed clusters
through $(x,p_*)$ and has polynomial radius. More precisely, store at
each reached point its first arrival cluster at a radius $C_j$, $j\le10$,
including the starting clusters at $j=0$. For the last verification of
an edge, cover and transport this stored cluster just once. The enlarged
source cluster and the resulting target cluster both have radius at most
$C_{12}$, and both have size at least $N^{.99}$. Hence they belong to
the corresponding regular unions. No transport of a last-radius union
itself is needed.

For each $(x',a)\in S(x)$ of colour distinct from $p_*$ and unmarked
at $x$, choose a comparison
\[
 g_x(at)=E_a(t)g_{x'}(p_*t)(c_a,D_a(t)),\qquad D_a\in\mathfrak D_M ,
\]
suppressing the dependence on $x'$. There is a single polynomial
$\tau_x\in\mathfrak D_M$ with zero constant such that
\begin{equation}\label{eq:lift-crt}
 D_a(t)+\tau_x(at)\in\mathfrak D_{Mp_*}
\end{equation}
for all these members. To solve for one member, substitution by $a$
is an automorphism of $\Lambda_M/\Lambda_{Mp_*}$. In degree $i$,
cancel $L_i(M)$ to identify the quotient with
$\Z^{m_i}/L_i(p_*)\Z^{m_i}$. The operator $L_i(a)$ commutes with
$L_i(p_*)$, and its determinant is coprime to the order of the
quotient. Its adjugate also commutes, giving an inverse after
multiplying by a suitable integer. For another member $(x'',b)$,
compare $g_x(abt)$ with $g_{x''}(p_*at)$ directly and via
$g_{x'}(p_*bt)$. The link from $x'$ to $x''$ uses a cluster comparison
evaluated at $p_*t$. Uniqueness for the unmarked product $ab$ gives
\[
 D_b(at)-D_a(bt)\in\mathfrak D_{Mp_*},
\]
since products of right horizontal vectors contribute only integral
constants. Add $\tau_x(abt)$ on each side of the congruence and
cancel the substitution by $a$ in the quotient. This proves
\eqref{eq:lift-crt}, also when $a,b$ have the same colour.

For an edge $(x,y,p,q)\in E_w$ with reached endpoints, use the final
transport to choose corresponding $(x',a)\in S(x)$ and
$(y',a)\in S(y)$ with $(x',y',p,q)$ an edge before deletions.
We can require $a$ unmarked at both endpoints and of colour different
from $p_*$, by the size bound and polynomial occupancy per colour.
Compare $g_x(qat)$ with $g_y(pat)$ directly and via
$g_{x'}(p_*qt),g_{y'}(p_*pt)$. Uniqueness for $qa$ gives
\[
 D_e(at)-D_{x,a}(qt)+D_{y,a}(pt)\in\mathfrak D_{Mp_*}.
\]
Using \eqref{eq:lift-crt} and cancelling $a$ gives
\[
 D_e(t)+\tau_x(qt)-\tau_y(pt)\in\mathfrak D_{Mp_*}.
\]
Thus adding $\tau_x$ to each central coordinate lifts to level $Mp_*$
and leaves every retained left factor and right horizontal vector
unchanged. Delete externally all edges outside $E_w$ or incident to
unreached vertices, at cost $O(T^{O(1)}N^{-\gamma})\le N^{-\gamma/2}$,
and prune as above. In particular the next round starts with the
original smooth bounds.

\subsection{Closed paths and the common denominator}

After $J_0$ rounds the minimum degree is at least $t_1N^2/2$.
For the product $M$ of the lifting labels every $\|L_i(M)^{-1}\|$,
$1\le i\le d$, is smaller than any fixed negative power of $Y$.
Indeed each embedding of every label has modulus $\gg Q$ and one
can diagonalize all the substitutions in the same embedding basis.
Let $a_{x,i}$ denote the degree-$i$ vector in the corrected central
coordinate. On each surviving edge,
\begin{equation}\label{eq:lift-terminal}
 L_i(q)a_{x,i}-L_i(p)a_{y,i}
     =L_i(M)b_{e,i}+O(Y^{O(1)}),\qquad b_{e,i}\in\Z^{m_i}.
\end{equation}
The integer vector is from the right central polynomial at level $M$.
Indeed $c_e$ is polynomially bounded in $Y$ by the horizontal equation,
and every coefficient of the left factors is polynomially bounded in
$Y$ by interpolation and translation of the centre. Thus all terms
involving $B$ satisfy the stated error bound.

From each vertex take paths of length
$\ell_0=\lceil(D+2)\log Y/\log N\rceil$ with no rational prime
occurring in both label columns. This excludes $O_K(\ell_0N)$ choices
at a step. The number of paths is at least $(t_1N^2/4)^{\ell_0}$.
For prescribed ratio of absolute norms of the two column products,
their norms are separately determined by coprimality. There are at
most $C_K^{2\ell_0}(\ell_0!)^2$ possible ordered label lists.
Indeed for each rational prime split its exponent into residue degrees
of size at most $D$, in at most $2^j$ ways for exponent $j$, and
use bounded multiplicity and $\sum j\le D\ell_0$ per column. Each
list determines the path from its initial point. For large $B_0$
and small $c$, $t_1\ge N^{-1/20}$ and
$\log \ell_0\le(\log N)/10$. Hence the path count exceeds
$LC_K^{2\ell_0}(\ell_0!)^2$. Two paths to the same endpoint have
distinct ratios. Closing the walk gives two products $R,S$ with
$\mathrm N R\ne\mathrm N S$ and archimedean sizes $Y^{O(1)}$.

Every $L_i(R)-L_i(S)$ is invertible for $i\ge1$. Otherwise a degree-$i$
monomial in the embeddings of $R/S$ equals one. Taking absolute norms
in a normal closure $K'$ gives
$(\mathrm N R/\mathrm N S)^{i[K':K]}=1$, a contradiction. The matrix
and its inverse have size at most $Y^{O(1)}$ by integrality and the
adjugate formula. Telescope \eqref{eq:lift-terminal} around this walk,
multiplying by the intervening substitutions. All partial products
have size $Y^{O(1)}$ and the substitutions commute. We obtain
\[
 (L_i(R)-L_i(S))a_{x,i}\in L_i(M)\Z^{m_i}+O(Y^{O(1)}).
\]
It follows that
$a_{x,i}=L_i(M)u_{x,i}+w_{x,i}$, where $u_{x,i}$ is rational of
denominator at most $Y^{O(1)}$ and $|w_{x,i}|\le Y^{O(1)}$.
Return to \eqref{eq:lift-terminal} and apply $L_i(M)^{-1}$.
The rational discrepancy has polynomial denominator and is smaller
than any fixed negative power of $Y$, so
\begin{equation}\label{eq:lift-orbit}
 L_i(q)u_{x,i}-L_i(p)u_{y,i}=b_{e,i}.
\end{equation}

Fix $i$ and maximize the additive order $b$ of
$u_{x,i}\bmod\Z^{m_i}$ over vertices. Temporarily remove labels whose
rational prime divides $b$, at cost $O_K(N\log Y)$ per vertex.
On the component of a maximizing vertex every order is $b$ by
\eqref{eq:lift-orbit}. In fact the operator at that vertex is invertible
modulo $b$, so $b$ divides the other order, which is at most $b$.
The vectors $bu_{x,i}\bmod b$ therefore belong to one orbit of
$G=(\mathcal O/b\mathcal O)^\times$ acting by $L_i$. The action is
well defined by the integral polynomial entries and multiplicativity.
As $G$ is abelian this orbit identifies with a quotient $G/H_1$,
and the labels $\xi_x$ in it satisfy $q\xi_x=p\xi_y$.
Its size is at least
\[
 |G/H_1|\ \ge\
 \frac{\varphi(b)}{|\{a\in(\Z/b\Z)^\times:a^i=1\}|}
 \gg_i b^{1/2}.
\]
Indeed scalar units act by $a^i$ and the vector has additive order
$b$. The root count is at most $(2i)^{\omega(b)}$ by the prime-power
unit groups. Apply Lemma~\ref{lem:expansion} on this component using
the quotient labels. The surviving minimum degree implies
\[
 t_1\ll N^{-1/10}+|G/H_1|^{-1},
 \qquad b\ll t_1^{-2}.
\]
The estimate is automatic for $b=1$. Shrinking $c$, all denominators
are now smaller than every rational prime underlying a label, since
$\mathrm N p\asymp Q^D$ and each residue degree is at most $D$.
Restoring the temporary deletions shows that orders in every degree
are constant on each connected component. Each component has measure
$\gg t_1$ by \eqref{eq:lift-L1} and minimum degree, hence edge mass
$\gg t_1^2$. Choose one component. The product of its orders over
$1\le i\le d$ is polynomially bounded in $T$.

Finally subtract from the corrected central coordinates the polynomials
with positive coefficient vectors $L_i(M)u_{x,i}$ and zero constant.
By \eqref{eq:lift-orbit} all positive terms of the right central
polynomials vanish. Every earlier correction was integral with zero
constant, so the net subtraction from the original $z_x$ has the
stated common denominator. The left factors and the original central
constants are unchanged. This proves Proposition~\ref{prop:simlift}.

\section{Logarithmic coordinates and the mixed terms}\label{sec:geometry}

In one variable one can peel off the leading coefficient by subtracting a
Taylor polynomial of a logarithm. In several parameters this would assume
the very compatibility of mixed coefficients we need to prove. Instead use
Proposition~\ref{prop:simlift} on the entire polynomial, and recover
compatibility by a displacement argument.

Keep the preceding parameters. A polynomial bound means $O(T^C)$ with fixed
exponent. Significant means $\gg T^{-C}$, counting edges in units of $Y^DN^2$
and vertices in units of $Y^D$. We may decrease the exponent in $T\le N^c$
a fixed number of times. Put
\[
 u_x(t)=Y\log(t/(hx)),\qquad t=hx\exp(u/Y),\qquad
 \Delta=Y\log(qy/(px)).
\]
Use the local logarithm near the identity in the archimedean algebra. Then
$u_y(pt)=u_x(qt)-\Delta$ for bounded $u_x(qt)$.

\begin{lemma}[Flattening]\label{lem:flat}
Let $P_x$ be vectors of exponential polynomials in $u\in\R^D$.
In each coordinate they belong to a fixed span of
$u_j^m\exp(\alpha u_j/Y)$ with $\alpha$ in a fixed finite subset of $\C$ and
$m$ bounded. Suppose on a significant family of edges
\[
 P_x(u)-P_y(u-\Delta)=O(T^C)
\]
on every fixed bounded box, allowing box-dependent constants. There is a
significant subfamily on whose endpoints $P_x(u)=A+O(T^{C'})$
for a common constant vector $A$, on every fixed bounded box.
\end{lemma}
\begin{proof}
In each variable use the monic differential operator
$\prod_\alpha(\partial_j-\alpha/Y)^{m_0+1}$ for a suitable $m_0$.
The finite rectangular array of initial derivatives determines the function
by successive one-variable initial value problems. The unit box supremum
controls those jets uniformly. Otherwise normalize their maximum to one
and pass to a limit by continuous dependence, obtaining zero with a nonzero
initial jet. All fixed derivatives on fixed enlargements are controlled,
bounded families have nets of size polynomial in the inverse precision,
and all smooth subsequential limits as $Y\to\infty$ are polynomials.
The same facts hold in one variable.

Put $M_x=\sup_{[-1,1]^D}|DP_x|$ and bound the edge errors and their required
derivatives by $K_0$ of polynomial size. Along edges $M_x+K_0$ and $M_y+K_0$
are comparable. For dyadic $M_x\asymp L\gg K_0/\epsilon$, divide both
functions by $L$, partition their constant values at zero into unit cubes
and quantize the shapes after subtraction of those integer parts at
precision $\epsilon$ on a fixed large box. Opposite integer parts differ
by $O(1)$, so each class has $O(\epsilon^{-C_1})$ possible opposite classes.
Each vertex occurs at a bounded number of scales.

For a fixed pair of classes the allowed $\Delta$ are covered by
$O(\epsilon^{1-D})$ cubes of side $O(\epsilon)$. Indeed take a representative
of the second shape with a partial derivative in direction $j$ of some
component bounded away from zero at a point of the unit box. For two
displacements differing by $O(\epsilon)$ in all other coordinates,
subtract their relations using the two representative shapes. The translates
of the chosen component then differ by $O(\epsilon)$, after aligning the
other coordinates with bounded derivatives. Restrict to the line in
direction $j$ through the chosen point. A translation of size $s$ in a fixed
bounded range causes a supremum difference $\gg |s|$ on an enlarged
interval. A counterexample with $s\to0$ gives a zero derivative at the
point, while a nonzero limiting shift gives a nonconstant periodic polynomial.
Thus the $j$th components differ by $O(\epsilon)$. This proves the covering
assertion even when the allowed set has large diameter.

Apply \eqref{eq:expansion} to these cubes. The main terms sum to
$O(\epsilon)$ in normalized mass, using all pairs at each scale.
For errors use $2\sqrt{ab}\le a+b$ and the bound on opposite classes,
giving $O(\epsilon^{-C_2}N^{-1/10})$. Choose $\epsilon$ a sufficiently
small inverse polynomial. Significant edge mass remains with both gradients
polynomially bounded. Divide $P_x(0)$ into cubes of this polynomial width,
enlarged to cover the error. Each cube has $O(1)$ possible neighbours.
Edges touching cubes of normalized size below $\eta$ have mass
$O(\eta+N^{-1/10})$ by \eqref{eq:expansion}. Take $\eta$ sufficiently small
of inverse polynomial size and select a pair of large cubes by pigeonholing.
This gives the common value.
\end{proof}

\begin{proposition}[Abelian comparison]\label{prop:ab}
Let $P_x$ be real polynomials of bounded degree on $V$. Suppose on
significantly many prescribed edges
\[
 P_x(qt)-P_y(pt)=R_e(t)+O(T^C)\qquad (|qt-hx|\le h),
\]
where the $R_e$ are polynomials of bounded degree with a common polynomially bounded denominator, allowing
arbitrary real constants by rounding. Then on the endpoints of significantly
many retained edges
\[
 P_x(t)=R_x(t)+a_x+ W u_x(t)+O(T^{C'}),\qquad |t-hx|\le C_0h.
\]
Here $W$ is one row vector of size $Y^{O(1)}$, $a_x$ is constant, and the
$R_x$ have bounded degree and a common polynomially bounded denominator. The error has each
fixed derivative of order $j$ bounded by $O_{C_0,j}(T^{C'}h^{-j})$.
\end{proposition}
\begin{proof}
Clear denominators, use Proposition~\ref{prop:simlift} with zero horizontal
space and subtract its rational polynomials. The remaining $P_x^0$ have
positive-degree coefficients at most $Y^{O(1)}$. The edge differences
are constants plus bounded polynomials on the windows. Interpolation
extends the bound to any fixed enlargement after removal of the constant.
Put $P_x^*(u)=P_x^0(hx\exp(u/Y))$. These are exponential polynomials as in
Lemma~\ref{lem:flat}, since complex coordinates use sine and cosine in the
angular variables. Apply the lemma to $\nabla P_x^*$ and integrate on the box.
The bound for $W$ follows from the coefficient bounds. Derivatives are
controlled by the jet bounds and the chain rule. Divide back by the original
denominator.
\end{proof}

\begin{proposition}[Central obstruction]\label{prop:center}
Suppose $g_x=(v_x,z_x)$ are bounded-degree polynomial maps into
$\R^r\times\R$, with multiplication
$(v,z)(v',z')=(v+v',z+z'+B(v,v'))$ for a nonzero integral alternating
form of polynomial height. Suppose on a significant family of edges
\[
 g_x(qt)=\epsilon_e(t)g_y(pt)\gamma_e(t),
\]
with both outer maps polynomial of bounded degree, the left coordinates
polynomially bounded for $|qt-hx|\le h$, and the right coordinates of
common polynomially bounded denominator. Then some $0\ne\ell\in\Z^r$ of
polynomial size satisfies, at significantly many vertices,
\[
 \ell\cdot v_x(t)=R_x(t)+O(T^{C_1})\quad (|t-hx|\le h)
\]
with rational $R_x$ of bounded degree and polynomially bounded denominator.
\end{proposition}
\begin{proof}
If any prescribed polynomial size of obstruction occurs at significantly
many vertices, pigeonhole a form. Otherwise delete all such vertices at
negligible cost. Thresholds will be fixed in terms of finitely many powers.
Apply Proposition~\ref{prop:ab} successively to the horizontal coordinates,
round constants, multiply on the right by the inverse rational horizontal
maps and dilate by $(v,z)\mapsto(bv,b^2z)$ to clear denominators. Thus
\[
 v_x(t)=W u_x(t)+O(T^{C_2}),\qquad
 \gamma_e=(c_e,D_e(t)),\qquad
 c_e=W\Delta+O(T^{C_2})\in\Z^r .
\]
To see the effect of the changes of coordinates, write $(a_e,d_e)$ for
the old right factor, and abbreviate the rational corrections by
$R_x=R_x(qt)$ and $R_y=R_y(pt)$. Before dilation the new right factor is
\[
 (R_y,0)(a_e,d_e)(-R_x,0)
 =\big(R_y+a_e-R_x,\ d_e+B(R_y,a_e)-B(R_y+a_e,R_x)\big).
\]
Thus a common denominator $b$ for all old right coordinates and corrections
makes the new coordinates integral after the indicated dilation. Absorb
$b$ into $W$ and the polynomial bounds.
The horizontal right coordinate differs from the constant $W\Delta$
by a polynomial bound on a ball of radius $\gg h/Q$, forcing it to be
constant by interpolation and integrality. Here $W$ is an $r\times D$ matrix.
The coefficients of $v_x$ are $Y^{O(1)}$ by interpolation. Absence of the
horizontal obstruction allows us to impose
\begin{equation}\label{eq:largeslope}
 |W^{\mathsf T}k|\ge H_2\qquad
 (k\in\Z^r,\ 0<|k|\le H_1)
\end{equation}
for any required polynomial $H_1,H_2$. Apply Proposition~\ref{prop:simlift}
again. In the absence of its horizontal conclusion, subtract the rational
central terms so that each $D_e$ is constant.

In the $u$ coordinates multiply on the left by $(-(v_x-Wu),0)$ to put
the horizontal coordinate exactly at $Wu$, writing $Z_x$ for the new
central function. Only bounded left factors change in the comparisons.
Set $B(v,w)=v^{\mathsf T}Bw$ and $v_e=c_e-W\Delta$. The two bilinear terms
are $B(W\Delta-c_e,W(u-\Delta))$ and $B(Wu-c_e,c_e)$. Hence
\begin{align}
 \nabla Z_x(u)-\nabla Z_y(u-\Delta)
  &=W^{\mathsf T}BW\Delta+2W^{\mathsf T}Bv_e+O(T^{C_3}),\label{eq:grad}\\
 \nabla^2 Z_x(u)-\nabla^2 Z_y(u-\Delta)&=O(T^{C_3}).\nonumber
\end{align}
The skew term in \eqref{eq:grad} is necessary in several dimensions.
The error bounds follow by the exponential-polynomial jet argument.
Apply Lemma~\ref{lem:flat} to the Hessians to obtain a common matrix $A$
up to polynomial error on a significant subgraph.

Write $L=\max(\|A-W^{\mathsf T}BW\|,\|2W^{\mathsf T}B\|)$ using maximum
entry norms, $b_x=L^{-1}\nabla Z_x(0)$, $A_1=(A-W^{\mathsf T}BW)/L$,
$B_1=2W^{\mathsf T}B/L$. By \eqref{eq:largeslope} on a nonzero column of
$B$, $L$ can be required larger than any prescribed polynomial.
Integrating the Hessian and using \eqref{eq:grad} gives
\begin{equation}\label{eq:slab}
 b_x-b_y+A_1\Delta-B_1v_e=O(T^{C_4}/L),\qquad
 |v_e|\le T^{C_4},\quad v_e\equiv-W\Delta\pmod{\Z^r}.
\end{equation}
The endpoint marks differ by a polynomial amount. By the last binning
argument of Lemma~\ref{lem:flat}, after one common translation the marks
are polynomially bounded on a significant set of edges.

For arbitrary subsets $S,S'$ and boxes $I,J$ in the bounded displacement
region and $\R^r/\Z^r$, respectively, the normalized count of quadruples with
$\Delta\in I,\ W\Delta\bmod\Z^r\in J$ is
\begin{equation}\label{eq:joint}
 \ll \frac{|S||S'|}{Y^{2D}}\,|I|\,|J|+\epsilon_0
\end{equation}
for any prescribed inverse polynomial $\epsilon_0$. Majorize each indicator
by convolving its $\eta$-enlargement with a positive band-limited approximate
identity at scale $\eta$, multiplied by a fixed constant. Products of
squared sinc functions and Fej\'er kernels suffice. The transform bounds
are $O(|I|+\eta)$ and $O(|J|+\eta)$ with cutoffs $O(1/\eta)$.
Periodize the entire nonnegative product in the angular coordinates of
$\Delta$ with periods $2\pi Y$. The term of torus frequency $k$ has
transform supported where
\[
 |\xi/Y-2\pi W^{\mathsf T}k|\ll 1/\eta
\]
with size $O(Y^{-D}(|I|+\eta)(|J|+\eta))$. Thus angular frequencies
are sampled at integers and $W$ needs no integrality.
For $k=0$ the proof of Lemma~\ref{lem:expansion} gives the main term plus
$O(\eta)$ and the spectral error. For $k\ne0$ take $H_1,H_2$ in
\eqref{eq:largeslope} greater than the cutoffs by large constants.
All frequencies now have size between $Y$ and $Y^{O(1)}$. Use
Lemma~\ref{lem:prime} and the translated mean square bound to get
$O(\eta^{-O(1)}N^{-1/10})$ for the errors. Take $\eta$ a sufficiently small
multiple of $\epsilon_0$ and reduce $c$.

Partition the two marks, displacement and torus into cubes of inverse
polynomial side $\zeta$. For fixed mark bins the union of displacement
and torus cubes meeting \eqref{eq:slab} has volume $O(T^{C_5}\zeta)$, provided
$L\ge T^{C_4}/\zeta$. Indeed there are polynomially many integer translates
for $v_e$ and one row of $(A_1,-B_1)$ has a coefficient of modulus one.
Fubini in that coordinate bounds the enlarged slabs. Sum \eqref{eq:joint}
over the bins. The main terms cost $O(T^{C_5}\zeta)$ since the vertex subsets
partition the vertices. Choose $\zeta$ to put this below half the retained
mass and then $\epsilon_0$ to absorb the polynomially many errors. This is
a contradiction. All bounds used to prescribe \eqref{eq:largeslope} depend
only on the original comparisons, the fixed lifting bounds, and the surviving
edge density. None uses the exclusion threshold to bound a new smooth error.
\end{proof}

\section{Prime divisors on short boxes and the arithmetic comparison}
\label{sec:arithmetic}

This section supplies the arithmetic steps corresponding to
\cite[Appendix A, \S\S~A.32--A.34]{V}. We give the details of the multiplicative
Fourier argument, including residue classes that are not invertible and
number fields of positive unit rank. Throughout, lattice coordinates are
in a fixed integral basis. Use the side-length convention
\[
 L=\log X,\quad R=\log L,\quad L^{a/2}\le P\le L^{2/3},
 \quad L^B\le Q\le L^{B'},\quad Q^{20}\le h\le L^{C_*},
\]
where $a>0$ is fixed and $B$ is sufficiently large for Lemma~\ref{lem:prime}.
We work on fixed compact subsets of $V^\times$ after rescaling by the
ambient side length. All constants may depend on such subsets, the field,
the fixed exponents and fixed dimension and degree bounds.

Let $U$ be a small closed box about $1$ in $V^\times$ such that
$UU^{-1}\cap\mathcal O^\times=\{1\}$. Take a subset $\mathcal P$
of the prime elements in $P U$ and all prime elements $\mathcal Q$ in $Q U$.
No two elements in a given list generate the same prime ideal.
Fix $0\le w\le 1$ smooth, supported in the interior of $U$, of positive integral.
Put
\[
 V_P=\sum_{p\in\mathcal P}\frac1{\mathrm N(p)}\ge R^{-5},
 \qquad V_Q=\sum_{q\in\mathcal Q}\frac{w(q/Q)}{\mathrm N(q)}
 \asymp\frac1{\log Q},\qquad M_Q=Q^D V_Q .
\]
Here $\mathrm N$ on $V^\times$ denotes the absolute value of the norm.
In particular $|\mathcal Q|\ll M_Q$ by a smooth majorant or the prime ideal
theorem. For any fixed nonnegative integer $j$, use the marks
\begin{equation}\label{eq:ar-marks}
 \nu_j(n)=V_P^{-j}\!\!\sum_{p_1,\ldots,p_j\in\mathcal P}
       1_{p_1\cdots p_j\mid n},
 \quad W(n)=V_Q^{-1}\!\sum_{q\in\mathcal Q} w(q/Q)1_{q\mid n},
 \quad f(n)=\lambda_K(n)\nu_j(n)W(n).
\end{equation}
Tuples are ordered and may have repetitions. The empty tuple gives
$\nu_0=1$. The argument also allows $j\le \log R$ in this section.
We write $\lambda_K(n)=(-1)^{\Omega_K((n))}$ for $n\ne 0$,
where $\Omega_K$ counts prime ideals with multiplicity. We use the same
notation for the corresponding function on integral ideals.

\subsection{Removing the marks from local tests}

\begin{lemma}\label{lem:ar-marks}
Let $\rho$ denote any of $\nu_j,W,\nu_j W$.
On any box of side comparable to $Z$, $X^{1/2}\le Z\le X^2$, the average of
$\prod_{i=1}^k\rho(n+t_i)$ at any fixed number of distinct shifts
$t_i\in\mathcal O$, $|t_i|\le \exp(2R^3)$, equals
$1+O(P^{-D+o(1)})$. With repetitions the upper bound is $P^{o(1)}$.

For fixed dimension and degree there is $c_0>0$ as follows.
Let $P\le b\le \exp(R^3)$, and let $u$ run over the lattice points of
the box above. Then
\begin{equation}\label{eq:ar-local}
 \frac1{Z^D b^D}\sum_u\ \sup_{I,\psi,F,g}
 \left|\sum_{n\in I\cap\mathcal O}(\rho(n)-1)\psi(n)F(g(n)\Gamma)\right|
 \ll P^{-c_0}.
\end{equation}
Here $I$ is any convex subset of $u+[0,b]^D$, $\psi$ is one-bounded
of period $d\mathcal O$ for an integer $1\le d\le P^{c_0}$, and
$g$ is a polynomial map into a filtered nilpotent Lie group.
The rationality of the adapted basis and the Lipschitz constant of the
one-bounded $F$ are at most $P^{c_0}$. The same conclusion holds with
$Z^{-D}$ normalization and a sum over any family of side-$b$ boxes whose
centres lie in the specified box of side comparable to $Z$ (or a fixed
dilate of it) and have bounded multiplicity in balls of radius $b$.
\end{lemma}

\begin{proof}
Expand the prime labels and group them by equality.
The number of tuples and the norms of all the combined moduli are
$X^{o(1)}$. A compatible set of congruences modulo ideals with least
common multiple $\mathfrak d$ has density $1/\mathrm N\mathfrak d$
by the Chinese remainder theorem. Counting in boxes of side
$\mathrm N\mathfrak d$ gives total rounding error $X^{-1/2+o(1)}$,
since $\mathrm N\mathfrak d\cdot\mathcal O\subset\mathfrak d$.
The disjoint choices of all labels contribute one up to the probability
of a repeated label under independent normalized reciprocal norm weights.
This probability is $O((j+1)^2R^5P^{-D})$. In an actual tuple a repeated
prime in one divisibility condition incurs at least a squared reciprocal
norm, summing to $O(P^{-D})$. If a label occurs at two distinct shifts,
its ideal must divide their nonzero difference, which has at most
$O_K(R^3/\log P)$ prime ideal factors in the indicated ranges.
Each such label costs at most $O(P^{-D})$ before normalization.
In estimating all other labels, one reciprocal norm per distinct label
suffices. Their sums are bounded, the normalizations cost $R^{O(j+1)}$,
and the number of equality patterns is at most
$(C(j+1))^{C(j+1)}$. This proves both moment assertions.

Take $s\ge 2$ strictly larger than the filtration degree. Set
$m=\lceil b\rceil+1$, $l=10sm$ and use normalized averages on
$G_0=(\Z/l\Z)^D$. Put $B_m=\{0,\ldots,m-1\}^D$ and
$v_u(x)=1_{B_m}(x)(\rho(u+x)-1)$. Every cube supported on $B_m$
lifts to an integer cube. The proportion of cubes with a repeated vertex
is $O_s(m^{-D})$. Expanding the centred products on the other cubes
cancels the constant terms. Hence
\begin{equation}\label{eq:ar-cubes}
 \E_u\|v_u\|_{U^s(G_0)}^{2^s}\ll P^{-D+o(1)}.
\end{equation}

For clarity we give the direct nilsequence estimate with its parameter
dependence. For a rectangular cut $J\subset B_m$, test parameters bounded
by $M\ge 2$, $0<\epsilon<1/2$, and $v$ supported on $B_m$, one has
\begin{equation}\label{eq:ar-direct}
 \left|\E_{x\in G_0}v(x)1_J(x)\psi(x)F(g(x)\Gamma)\right|
 \ll \epsilon\,\E|v|+(M/\epsilon)^{O(1)}
              (\log(2l))^D\|v\|_{U^s(G_0)} .
\end{equation}
Here $g$ and $\psi$ may incorporate a translation.
We recall the corner argument underlying this inequality. A polynomial
cube has a representation by ordered face coefficients $c_A\in G_{|A|}$,
one for each $A\subset\{1,\ldots,s\}$, with the vertex at $B$ equal to
the ordered product over $A\subset B$ (including $A=B$).
This follows by successive differences, or the face group description
of polynomial cubes. Order by increasing cardinality. The last coefficient
is trivial. Multiplication on the right by a lattice face supported
on the vertices containing $A$, with value in $\Gamma\cap G_{|A|}$,
preserves the cube and its projection. It reduces $c_A$ without changing
earlier coefficients. Thus all coefficients can be made polynomially
bounded in $M$ by reduction in an adapted basis.

In these representatives, closeness within $\xi$ on the quotient at
all but the last vertex implies closeness within $M^{O(1)}\xi$ there
as well, for $\xi\le M^{-C}$ with $C$ sufficiently large.
Indeed, at each proper face index $A$, after aligning earlier coefficients,
choose a lattice element on the right aligning the two lifts of the
vertex $A$ within $2\xi$. Its coordinates are polynomially bounded by
the group law and the coordinate bounds in \cite[Appendix A]{GT}.
Cancelling earlier factors shows that this lattice element is within
$M^{O(1)}\xi$ of $G_{|A|}$. Since the basis is adapted, the transverse
Mal'cev coordinates are integers and must vanish. Right multiplication
by this lattice face therefore aligns the two coefficients with only
a polynomial loss. There are boundedly many steps. The last vertex is
now controlled by the earlier ones. Reversing all directions gives the
same assertion with the initial vertex missing. Partition each of the
other vertex spaces into $(M/\epsilon)^{O(1)}$ cells of sufficiently
small diameter. Sampling one compatible cube for each occupied product
cell approximates $F$ at the missing vertex to error $\epsilon$ by a
sum of $(M/\epsilon)^{O(1)}$ products of one-bounded functions at the
other vertices.

For $x\in B_m$ restrict the singleton vertices to $B_m$.
The probability is $(m/l)^{Ds}$ independently of $x$, and the remaining
vertices have unambiguous representatives in $[-sm,sm]^D$.
Insert the corner approximation, absorb the singleton restrictions into
their factors, and apply Gowers--Cauchy--Schwarz. This gives the second
term with $\|v1_J\psi\|_{U^s}$ and without the logarithms.
The Fourier $\ell^1$ norm on $G_0$ of the rectangular cut times the
periodic function is $O_D(M^D\log^D(2l))$ by expanding its at most
$M^D$ periodic modes and using geometric sums in each coordinate.
This proves \eqref{eq:ar-direct} by invariance under linear twists.

Approximate a convex cut by a union of $O_D(\epsilon^{-D})$ grid boxes
of mesh comparable to $\epsilon b$. Its boundary layer has
$O_D((\epsilon+b^{-1})b^D)$ lattice points by the elementary parallel
body bound for a convex subset of a cube. Cauchy--Schwarz and the second
moment bound control this layer, even for cuts chosen separately at every
$u$. Use \eqref{eq:ar-direct} with accuracy $\epsilon^{2D+2}$ on each
grid box, then \eqref{eq:ar-cubes} and H\"older. Taking
$\epsilon=P^{-\gamma}$ for sufficiently small fixed $\gamma>0$ and then
$c_0$ sufficiently small gives \eqref{eq:ar-local}. Finally each fixed
box lies in $\gg b^D$ translated boxes of side $3b$ and the multiplicity
at each translated box is bounded. The argument allows such constant
enlargements. This gives the last assertion.
\end{proof}

\subsection{The small frequencies and noninvertible residue classes}

Write $G_\infty=V^\times$, with Haar measure $d^\times x$ and dual
$\widehat G_\infty$. A frequency $\alpha$ is a continuous unitary
character. Write $|\alpha|$ for a norm of its real logarithmic and
integral angular parameters, ignoring the finitely many real signs.
Balls of radius $A\ge 1$ in this dual have Plancherel measure $O_K(A^D)$.
For $d\in\Z_{>0}$ let $C$ be supported on one orbit of
$(\mathcal O/d\mathcal O)^\times$ acting on $\mathcal O/d\mathcal O$,
with $|C|\le 1$ and
\[
 C(tn)=\chi(t)C(n)\qquad ((t,d)=1)
\]
for a character $\chi$ of the unit group of this finite ring. We allow
$d=1$ with the trivial group. Finite Fourier expansion on the orbit of
a given residue shows that its indicator is a combination of such $C$
with sum of absolute coefficients one.

\begin{lemma}\label{lem:ar-low}
For a fixed smooth compactly supported $\Phi$ on $G_\infty$, any fixed
$A>0$, $d,1+|\alpha|\le L^A$ and $X^{1/2}\le Y\le X^2$,
\[
 Y^{-D}\left|\sum_{n\ne0}\lambda_K(n)C(n)\alpha(n)\Phi(n/Y)\right|
 \ll_{A,\Phi,K}Y^{-D/32}.
\]
\end{lemma}

\begin{proof}
We explain the ideal expansion to avoid a principal-ideal assumption.
The orbit consists of residues with a given
$\mathfrak g=(n)+d\mathcal O$. Indeed this is the local valuation
description modulo each prime power in $d\mathcal O$, including the
zero residue at that prime power. Put $\mathfrak b=d\mathcal O/\mathfrak g$
(ideal quotient). Then the principal ideals in question are precisely
$\mathfrak g\mathfrak a$ with $(\mathfrak a,\mathfrak b)=1$ and
$[\mathfrak a]=[\mathfrak g]^{-1}$. Crucially, $\mathfrak a$ need not
be coprime to every prime of $d$. The stabilizer of a residue is the kernel
of reduction to $(\mathcal O/\mathfrak b)^\times$.
Unless $C=0$, $\chi$ factors through that group. For a fractional
$t\in K^\times$ which is a unit at $\mathfrak b$, whenever $n,tn$ are
integral and both in the orbit one still has $C(tn)=\chi(t)C(n)$.
To see this, lift the local residues of $t$ modulo $\mathfrak b$ to a
unit modulo $d$ and multiply by $n$. At primes absent from
$\mathfrak b$ both residues are zero.

Let $G^1$ be the kernel of the absolute norm and $U_K=\mathcal O^\times$.
Use $x^\circ=x/\mathrm N(x)^{1/D}$, so
$G_\infty=\R_{>0}\times G^1$ in coordinates $(\mathrm N x,x^\circ)$.
By the unit theorem $G^1/U_K$ is compact. Put $H(x)=\alpha(x)\Phi(x)$.
On summing over generators, ordinary Mellin inversion and Fourier series
on this compact quotient give
\begin{align}
 \sum_{u\in U_K}\chi(u)H(uy)
 &=\sum_{\substack{\omega\in\widehat {G^1}\\
                 \omega|_{U_K}=\chi^{-1}|_{U_K}}}
   \frac{1}{2\pi i}\int_{\Re s=2}
       H_\omega(s)\,\omega(y^\circ)(\mathrm N y)^{-s}\,ds .
 \label{eq:ar-units}
\end{align}
Here the coefficients are the transforms obtained by integrating
$H(x)\overline{\omega(x^\circ)}(\mathrm N x)^s$ against $d^\times x$,
with the fixed quotient-volume normalization. This follows by unfolding
a fundamental domain. Equivalently one first divides the left side by
a character extending $\chi^{-1}|_{U_K}$ and expands the periodic result.
Such an extension exists by the log-unit lattice description, including
the finite torsion subgroup. The frequencies form a translate of the
dual lattice of the compact quotient, so their count in a ball of radius
$A_1\ge1$ is $O_K((1+A_1)^D)$ uniformly in the translate.
For $15/16\le\Re s\le2$ and each $m\ge1$, integration by parts gives
\[
 |H_\omega(s)|\ll_{m,\Phi,K}
 (1+|\alpha|)^m(1+|\omega|+|\Im s|)^{-m}.
\]

The prescription $(t)\mapsto\chi(t)\omega(t^\circ)$ on principal
fractional ideals prime to $\mathfrak b$ is well defined by the unit
condition. Extend it to all fractional ideals prime to $\mathfrak b$.
This is possible by taking roots along a cyclic decomposition of the
finite class group. The extension $\Psi$ is a unitary Hecke character
with finite conductor dividing $\mathfrak b$ and archimedean parameters
of size $O_K(1+|\omega|)$. If $(n)=\mathfrak g\mathfrak a$, then
\[
 C(n)\omega(n^\circ)=c_\omega\Psi(\mathfrak a),\qquad |c_\omega|\le1,
\]
by taking ratios with any fixed generator in the orbit. Thus in
\eqref{eq:ar-units}, applied at $y=n/Y$, the Dirichlet series after
summation over $\mathfrak a$ is a linear combination over ordinary
class characters $\xi$ of
\[
 \lambda_K(\mathfrak g)c_\omega
 \left(\frac{Y^D}{\mathrm N\mathfrak g}\right)^s
 \frac{L^{(\mathfrak b)}(2s,(\Psi\xi)^2)}
      {L^{(\mathfrak b)}(s,\Psi\xi)}.
\]
The class filter coefficients have absolute sum one and the superscript
omits primes dividing $\mathfrak b$. This expansion at $\Re s=2$ is
absolutely convergent.

By \cite[Theorem 1.2]{Hecke} the reciprocal in this formula is
holomorphic for $\Re s>7/8$, including at a possible norm-character pole.
On $15/16\le\Re s\le2$ the ratio is bounded by
$(2+\mathrm N\mathfrak b+|\omega|+|\Im s|)^{O_K(1)}$.
Indeed the numerator is absolutely convergent. For a primitive
denominator, remove any pole by multiplying by
$(s-1-it_0)/(s+1-it_0)$ when the character is the $it_0$ norm power.
On discs centred at $2+it$ of radius $35/32$ the logarithm exists, its
real part has the usual logarithmic upper bound from the Hecke functional
equation and convexity, and its value at the centre can be chosen
bounded by the Euler product. Borel--Carath\'eodory on radius $17/16$
gives the asserted polynomial reciprocal bound. Restoring the omitted
Euler factors costs at most a fixed power of $\mathrm N\mathfrak b$.
Move each line to $\Re s=15/16$ and sum the integrals by rapid decay.
The result before normalization is $O(Y^{15D/16}L^{O_{A,K}(1)})$,
which proves the claim.
\end{proof}

\subsection{Elimination of a common Archimedean character}

\begin{lemma}\label{lem:ar-arch}
Fix $A>0$. There is $c>0$ such that for $0<\eta\le c$, $T=P^\eta$,
the following estimate holds uniformly for a common character
$\alpha\in\widehat G_\infty$ with $|\alpha|\le X^A$.
Take $h$-separated points $z_i\in X\Omega$, with $\Omega$ compact in
$V^\times$, and convex sets $I_i$ in balls of radius $O(h)$ about
$z_i$. At each $i$ one may use a different one-bounded $\psi_i$ of
period $d_i\mathcal O$, $1\le d_i\le T^A$. Then
\[
 \sum_i\left|\sum_{n\in I_i\cap\mathcal O}
           f(n)\psi_i(n)\alpha(n)\right|\ll_A X^D T^{-A}.
\]
The result holds with any other fixed power saving in $T$ by decreasing
$c$. It also allows an extra one-bounded factor on each $I_i$ of
Lipschitz constant at most $T^A/h$. For any larger desired saving, first
increase $A$ to exceed its exponent.
\end{lemma}

\begin{proof}
We first prove a fixed power saving in $P$ for any one function $C$
as in Lemma~\ref{lem:ar-low} in place of all $\psi_i$, with
$d\le P^{1/2}$. The prime elements $q\in\mathcal Q$ are then coprime
to $d$, since otherwise $\mathrm N(q)\le d^D$. Set $Y=X/Q$ and
choose a smooth compactly supported $\Phi$ in $G_\infty$ equal to one
on a neighbourhood of $\Omega U^{-1}$. Consider the measure
\[
 \sigma=-\frac1{M_QY^D}
 \sum_{q\in\mathcal Q}\sum_{m\ne0}
     w(q/Q)\chi(q)\lambda_K(m)\nu_j(m)C(m)\alpha(qm)
           \Phi(m/Y)\,\delta_{qm/X}.
\]
On a fixed neighbourhood of $\Omega$ this is precisely the measure
with mass $X^{-D}f(n)C(n)\alpha(n)$ at $n/X$: the two prime lists are
coprime, and $\lambda_K(qm)=-\lambda_K(m)$ even if $q\mid m$.
Write the Fourier transform with characters in the integrand.
Up to a factor of modulus one its value at $\beta$ is the product
$D_1(\alpha\beta)D_2(\alpha\beta)$, where
\[
 D_1(\gamma)=\frac{1}{M_Q}\sum_{q\in\mathcal Q}w(q/Q)\chi(q)\gamma(q),
 \qquad
 D_2(\gamma)=\frac{1}{Y^D}\sum_{m\ne0}
     \lambda_K(m)\nu_j(m)C(m)\Phi(m/Y)\gamma(m).
\]
Both factors are bounded by the first moment estimate.
By Lemma~\ref{lem:prime}, for $|\gamma|\le 3X^{A+3}$ and fixed $m_0$,
\begin{equation}\label{eq:ar-prime}
 |D_1(\gamma)|\ll_{m_0} (1+|\gamma|)^{-m_0}+M_Q^{-1/10}.
\end{equation}

For $|\gamma|\le P$ we have $D_2(\gamma)\ll X^{-D/64}$:
expand $\nu_j$, write $m=p_1\cdots p_j t$, and apply
Lemma~\ref{lem:ar-low} to $t$. All $p_i$ are coprime to $d$.
The new side length is $Y/P^j=X^{1-o(1)}$. The smooth weight becomes
$\Phi(u\,\cdot)$ with $u=\prod_i(p_i/P)$, so its support and all
fixed seminorms cost at most $\exp(O(j))$ in the preceding proof
(using multiplicative derivatives and the change of variable $x\mapsto ux$).
The normalizations cost at most $\exp(O(j))$ also, since
$P^{-Dj}|\mathcal P|^j V_P^{-j}\ll C_K^j$.
This proves the stated low frequency bound.

We record the mean square estimate, uniformly in the centre $\beta_0$,
\begin{equation}\label{eq:ar-ms}
 \int_{|\beta|\le H}|D_2(\beta_0\beta)|^2\,d\beta
       \ll (1+H/Y)^D P^{o(1)}\qquad(H\ge1).
\end{equation}
Indeed the support points $m/Y$ are separated by $\gg Y^{-1}$
in multiplicative coordinates on the fixed compact support.
Convolve the measure giving $D_2$ (using points $m/Y$ and twisting
by $\beta_0$) with a smooth probability density supported in a ball
about $1$ of radius $c_1/(H+Y)$ for sufficiently small $c_1>0$.
The translates are disjoint, the Fourier multiplier has modulus at least
$1/2$ on the indicated ball, and the squared norm of the density is
$O((H+Y)^D)$. Plancherel and the second moment of $\nu_j$ give
\eqref{eq:ar-ms}.

Put $\theta=P^{-1/10}$, $r_0=\theta h/X$. Let $\kappa$ be a smooth
probability density in the radius-$r_0$ ball about $1$, with Fourier
transform $\ll_m(1+r_0|\beta|)^{-m}$ for each fixed $m$.
Plancherel gives
\[
 \|\sigma*\kappa\|_2^2
  =\int_{\widehat G_\infty}
    |D_1(\alpha\beta)D_2(\alpha\beta)\widehat\kappa(\beta)|^2\,d\beta
  \ll P^{-2}.
\]
In fact $r_0^{-1}\ll Y$. Thus the squared error in
\eqref{eq:ar-prime} contributes $\ll M_Q^{-1/5}P^{o(1)}$ by dyadic
summation of \eqref{eq:ar-ms}. The first term there is handled by
the low frequency bound for $|\alpha\beta|\le P$ and by integrable
decay with $m_0$ large outside this region. Frequencies
$|\beta|>X^{A+3}$ are negligible by the rapid decay of the multiplier.
The exponent $2$ is available by the choice of $B$.

Integrate the smoothed measure over each $I_i/X$ and sum absolute
values. The supports have bounded multiplicity, so Cauchy--Schwarz
on a fixed compact set gives $O(P^{-1})$. Undoing the convolution can
only change contributions from points within $O(\theta h)$ of the
original boundaries. These layers have bounded multiplicity and
$O(\theta X^D)$ lattice points in total, since $\theta h\gg1$.
The second moment of $\nu_jW$ bounds their normalized contribution by
$O(P^{-1/20+o(1)})$. This proves the desired fixed saving.

For arbitrary periods sum over $d\le T^A$ and its $d^D$ residues.
The orbit decomposition above introduces no extra loss for a residue.
For the Lipschitz version, subdivide each box on a grid of mesh
$hT^{-3A}$, freezing the extra factor on each piece. Its total normalized
error is $O(T^{-2A})$ by the first moment. Apply the preceding estimate
separately to the $O(T^{3AD})$ grid indices, retaining the original
centres. Choosing $\eta$ sufficiently small absorbs all losses.
\end{proof}

\subsection{Producing overlaps without arithmetic weights}

\begin{lemma}\label{lem:ar-graph}
Fix $A>0$ and fixed degree and dimension bounds. Set $T=P^\eta$ for
sufficiently small $\eta>0$. Suppose that there are at least
$T^{-A}(X/h)^D$ points $z_i\in X\Omega$ separated by $h$.
At each point take a test
\[
 A_i(n)=1_{I_i}(n)\psi_i(n)F_i(g_i(n)\Gamma_i)
\]
as in Lemma~\ref{lem:ar-marks}, with parameter bounds $T^A$,
where the convex set $I_i$ is contained in a ball of radius $O(h)$
about $z_i$. Suppose
\[
 \left|\sum_{n\in\mathcal O} f(n)A_i(n)\right|\ge T^{-A}h^D
 \qquad\text{for every }i .
\]
There is $A_1=O_{A,K}(1)$, also depending on the fixed geometric bounds,
such that at least $T^{-A_1}(X/h)^D M_Q^2$ distinct ordered quadruples
$(i,k,p,q)$ with $p,q\in\mathcal Q$, $i\ne k$, $p\ne q$, satisfy
\begin{align}
 |p z_i-q z_k|&\ll Qh,\nonumber\\
 \left|\sum_{m\in\mathcal O} A_i(qm)\overline{A_k(pm)}\right|
   &\ge T^{-A_1}(h/Q)^D .
 \label{eq:ar-overlaps}
\end{align}
These quadruples may be taken symmetric under
$(i,k,p,q)\mapsto(k,i,q,p)$.
\end{lemma}

\begin{proof}
Multiply the tests by unit scalars to make the given sums positive,
and add them to form $A_0=\sum_i A_i$. Opening $W$ gives
\[
 T^{-2A}X^D\le
 \frac1{V_Q}\left|\sum_m\lambda_K(m)\nu_j(m)
          \sum_{q\in\mathcal Q}w(q/Q)A_0(qm)\right|.
\]
All contributing $m$ lie in $(X/Q)$ times a fixed compact set.
Cauchy--Schwarz with weight $\nu_j$ and its first moment give
\[
 \sum_m \nu_j(m)
      \left|\sum_{q\in\mathcal Q}w(q/Q)A_0(qm)\right|^2
   \gg T^{-4A}(X/Q)^D M_Q^2.
\]
For each fixed $p,q$ the expansion involves the convex overlaps
$q^{-1}I_i\cap p^{-1}I_k$ of diameter $O(h/Q)$.
Each $i$ permits only boundedly many $k$ by separation and the bounds
on $p/Q,q/Q$ and their inverses. The centres $q^{-1}z_i$ have bounded
multiplicity at scale $h/Q$. On an overlap the product test is a
polynomial nilsequence on the product manifold times a function of
period at most $T^{2A}$. Indeed multiplication by $p,q$ is integral
linear and preserves polynomial degree. By Lemma~\ref{lem:ar-marks}
the total error on replacing $\nu_j$ by one is
$O(P^{-c_0}(X/Q)^D M_Q^2)$ with adjusted $c_0>0$.
This is negligible for small enough $\eta$. The terms with $p=q$
cost $O((X/Q)^D M_Q)$ by bounded overlap. A nonempty overlap gives
$|p z_i-q z_k|\ll Qh$. For $i=k$ this forces $|p-q|\ll Qh/X=o(1)$,
since $z_i/X$ has bounded inverse. Thus no loops remain.
There are at most $O((X/h)^D M_Q^2)$ terms and each unweighted inner
sum has absolute value $O((h/Q)^D)$. The triangle inequality followed
by thresholding proves \eqref{eq:ar-overlaps}. Undoing the initial
unit scalars does not change the absolute values.
\end{proof}

\section{Cancellation at the last scale}\label{sec:marked}

\begin{theorem}[Marked estimate]\label{thm:marked}
Use the parameters and $f$ of \eqref{eq:ar-marks}, with $j$ fixed and $B$
larger than a constant depending only on $K$ and fixed degree and dimension
bounds. For $u\in X\Omega$, $\Omega$ compact in $V^\times$, let the tests be
\[
 1_I(n)\psi(n)F(g(n)\Gamma),\qquad I\subset u+[0,h]^D\text{ convex}.
\]
The connected simply connected nilpotent group has bounded dimension,
the logarithmic coordinates of $g$ have bounded total degree and the
Mal'cev basis has rationality at most $T$. Both functions have modulus at
most one, $\psi$ is periodic modulo $b\mathcal O$ with $b\le T$ and $F$
has Lipschitz constant at most $T$. There is $\eta>0$ such that for $T=P^\eta$
\[
 \frac1{X^D h^D}\sum_{u\in X\Omega\cap\mathcal O}
 \sup_{I,\psi,g,F,\Gamma}
 \left|\sum_{n\in I\cap\mathcal O} f(n)\psi(n)F(g(n)\Gamma)\right|
 \ll T^{-1}.
\]
\end{theorem}

\begin{proof}
We use the comparison in \cite[Section A.34]{V}, with a direct use of
the central factorization theorem to produce a graph subgroup.
Throughout the proof polynomial bounds and significance have the same
meaning as in Section~\ref{sec:geometry}, with $T=P^\eta$. Constants can
depend on all fixed data. We induct on dimension, allowing any fixed degree
at each dimensional induction. We give details of the uniformity in $T$.

\subsection*{Selections}
If the estimate fails, one can select significantly many $u$ in units of
$X^D$ with significant normalized correlation. Indeed the local mass of
$\nu_jW$ on boxes of side $h$ is one up to a mean absolute error $O(P^{-c_0})$
after normalization, by Lemma~\ref{lem:ar-marks} with constant test.
Discard boxes whose normalized mass exceeds two. Their total normalized
mass is bounded by twice the sum of the absolute errors. Among the remaining centers with significant correlation choose
points $z_i$ separated by $Ch$, with $C$ a sufficiently large fixed constant,
by a greedy covering. There are significantly many in units of $(X/h)^D$.
The initial cutoffs remain within $O(h)$ of their centers, independently
of $C$. Set
\[
 H=Ch,\qquad Y=X/H,\qquad x_i=z_i/H .
\]
We will use $H$ as the window length in the geometric estimates. The first
inequality of \eqref{eq:ar-overlaps} then gives $|p x_i-q x_k|\le\eta_0 Q$
by the choice of $C$. All later restrictions of individual tests are
subsets of their initial windows. In particular no loss of edge density
from a subsequent spatial thinning is needed.

We may choose one group model on a significant subset, since rational
structure constants of bounded height in fixed dimension have polynomially
many possibilities, and the ordered Mal'cev basis specifies the lattice.
All rational coordinate changes of bounded depth below cost polynomial
factors. Indeed the group law and the conversion between first and second
kind coordinates have bounded degree with rational coefficients of
polynomial height. A rational subspace or quotient is handled by elimination
in bounded dimension and clearing denominators. For a rational subgroup,
ordered coordinates along an adapted rational basis, scaled by a common
polynomial multiple, give a sublattice of polynomial index in the induced
lattice. Conversely induced lattice coordinates have denominators dividing
a polynomial integer by the same coordinate changes. One can either work
on the resulting finite cover or use the rational subgroup and metric
bounds of \cite[Appendix A]{GT}. We use right-invariant group metrics
and quotient metrics. A polynomial map of bounded logarithmic degree is
adapted to a bounded degree filtration by repeating each lower central
layer sufficiently many times. This follows by assigning each logarithmic
coordinate of degree $i$ to a filtration layer containing it at index $i$
and using the bracket rule. All layers are connected rational subgroups.

\subsection*{Boxes inside cutoffs}
In the unweighted comparison on an edge, the common convex domain is
in a ball of radius $O(h/Q)$. A significant normalized sum of a one-bounded
test there persists on an equal-sided lattice cube of side
$\gg T^{-C_1}h/Q$ in a single residue class of its polynomially bounded
period, in the coordinates of that class. Indeed split into the classes,
then tile with cubes of this smaller side. The number of lattice points
in a boundary strip of width $l$ about a convex body in a ball of radius
$R_0$ is $O_D((l+1)(R_0+l+1)^{D-1})$, by thickening and the elementary
surface area bound for convex bodies. Choose the relative width sufficiently
small. There are polynomially many pieces. A rational plus smooth
polynomial identity on the chosen cube can be returned to the original
variable by undoing the integral affine substitution. Denominators suffer
only polynomial losses since its linear part is a scalar integer of
polynomial size. Interpolation enlarges a smooth coordinate bound to
the whole comparison ball at polynomial cost. The same argument applies
to two polynomial factors in a group identity by using logarithmic
coordinates.

\subsection*{Abelian case}
Dimension zero follows from Lemma~\ref{lem:ar-arch}. For a torus, apply
Fej\'er convolution to $F$ in bounded coordinates. A power of $T$ as
cutoff gives any prescribed inverse polynomial error since the Lipschitz
bound is polynomial (the first absolute moment of the Fej\'er kernel is
$O(\log M/M)$). Choose a significant Fourier summand on each box.
The local mass bound makes the approximation harmless.
For the resulting phases $e(P_i(n))$, $e(t)=\exp(2\pi i t)$, apply
Lemma~\ref{lem:ar-graph}. On each significant edge apply the multiparameter
quantitative Leibman theorem on equal boxes \cite[Theorem 8.6, with
erratum]{GT} to $P_i(qt)-P_k(pt)$ on the subcube just described.
In the circle case this gives a nonzero integer multiplier of polynomial
size and binomial coefficients within $O(T^{C_2}l^{-|\alpha|})$ of
integers for nonzero multiindices $\alpha$, where $l$ is the cube side.
Clearing bounded factorials and undoing the substitution gives precisely
the hypothesis of Proposition~\ref{prop:ab}, after pigeonholing the common
denominator and including reversed edges. The theorem applies since
$h/Q$ dominates all required powers of $T$. The resulting common phase
$e(WY\log(n/z_i))$ equals a constant times one common character of
$V^\times$ of height $X^{O(1)}$ times a smooth local factor. In fact round
each real angular frequency in radians, after multiplication by $2\pi$,
to a nearest integer. The error has bounded angular derivatives on the
local branch and derivative $O(1/X)$ in $n$. The other smooth factors
have Lipschitz constants $O(T^{C_3}/h)$ and rational phases have polynomial
period. Lemma~\ref{lem:ar-arch} with a sufficiently large saving contradicts
the significant correlations on these vertices.

\subsection*{Dimension descent}
For a nonabelian model first convolve along the central torus. Its rational
coordinates and translation bounds are polynomial by the basis bounds
above. Select one significant component per vertex and then one common
central frequency by pigeonholing. The projected observable still has
polynomial Lipschitz norm and modulus at most one. Quotient by the
connected kernel of the selected character when that kernel is
positive-dimensional, using induction. Thus we may suppose that the
center is one-dimensional and the vertical character is nonzero.
In this paragraph a horizontal form means a nonzero rational linear form
on the Lie algebra vanishing on the commutator, with polynomial height.

We may exclude on the remaining vertices any horizontal relation
\begin{equation}\label{eq:horizontal}
 \ell(\log g_i(t))=R_i(t)+O(T^{C_4})\quad(|t-z_i|\le H)
\end{equation}
of prescribed polynomial bounds, where $R_i$ has fixed bounded degree and rational coefficients
of polynomially bounded common denominator at each vertex. Indeed if there are significantly many such vertices, choose
$\ell$ by pigeonholing, take rational $U_0$ of polynomial height with
$\ell(U_0)=1$, and write
\[
 g_i(t)=\exp((\ell(\log g_i(t))-R_i(t))U_0)\,
             g'_i(t)\exp(R_i(t)U_0).
\]
Then $g'_i$ takes values in the proper rational normal subgroup
$G'=\exp(\ker \ell)$. The right factor modulo the lattice is periodic
with polynomial period by the coordinate formulas. On each class use
a rational representative $y$ of polynomial height in a fixed fundamental
domain. Split into polynomially many small subboxes, keeping the original
convex cutoff. On each such piece freeze the left factor at a point $a$
to any required inverse polynomial accuracy, by interpolation and right
invariance. The test becomes a Lipschitz observable
$z\mapsto F_i(ayz\Gamma)$ on $G'/(G'\cap\Gamma)$ along the polynomial
$y^{-1}g'_i(t)y$. The model and Lipschitz bounds remain polynomial.
Selecting one piece and residue per vertex retains significant correlation.
This contradicts the smaller-dimensional estimate, since each of the
separated windows is contained in $\gg h^D$ sliding boxes of a fixed
multiple of the side length with bounded overlap. Increase the fixed upper
length exponent $C_*$ by one in this appeal to induction. Periodic factors include
the new residue indicators. The same sliding comparison justifies every
other appeal to dimensional induction. More explicitly, if a selection
has left a normalized lower bound $\gg P^{-A\eta}$ and parameters
at most $P^{A\eta}$, take $A\eta<\eta'$ for the lower-dimensional
exponent $\eta'$ at the enlarged fixed degree and length bounds.
The resulting upper bound $O(P^{-\eta'})$ contradicts this lower bound.

For each vertex only polynomially many labels $q$ can yield such a
relation for $g_i(qt)$ on $|qt-z_i|\le H$. For a fixed form and denominator,
two labels above distinct rational primes would give \eqref{eq:horizontal}
on the original window. After clearing denominators, substitution by
$q^{-1}$ and $(q')^{-1}$ gives two approximants with bounded difference.
Pulling back their difference by $qq'$ makes its coefficients integral.
Its top positive-degree coefficient must vanish by interpolation since
$H\gg Q^{20}$. Descend through all positive degrees, then use coprimality
of the two pullback determinants to give an integral polynomial up to a
constant, which may be rounded. The number of labels of one rational
prime is bounded. Thus the excluded edges cost only $T^{O(1)}Y^DN$,
where $N=|\mathcal Q|$.

\subsection*{A graph subgroup}
Apply Lemma~\ref{lem:ar-graph} with the vertical tests. On the equal-sided
subcube for each significant edge apply \cite[Theorem 5.4]{LSS} to the pair
$(g_i(qt),g_k(pt))$ in $G^2$, with the central line $Z(G)\times\{1\}$
and the product observable $F_i\otimes\overline{F_k}$. The character on
that line is nonzero. To impose the identity initial value, write the
initial pair at parameter zero as $a\gamma$ with $a$ in a bounded
fundamental domain and $\gamma$ a lattice point, and use $a^{-1}g\gamma^{-1}$
in place of the pair $g$, translating the observable by $a$. Right
multiplication by $\gamma$ on restoring the identity gives rational
coefficients of controlled denominator even when its entries are large.
The theorem gives
\[
 (g_i(qt),g_k(pt))=\epsilon(t)g_0(t)\gamma(t),\qquad
 g_0(t)\in J,\qquad J\cap(Z(G)\times\{1\})=\{1\}.
\]
Here $J$ is a connected rational subgroup of polynomial height,
$\epsilon$ is polynomially bounded on the full comparison region, and
$\gamma$ has polynomial denominator. Indeed smoothness from the identity
bounds group coordinates on the small cube by summing the distance bounds
along paths, using the polynomial coordinate estimates for the group.
If the step bounds start on the positive grid, interpolate the fixed-degree
polynomials $\log(\epsilon(v+e_j)\epsilon(v)^{-1})$ from a fixed positive
grid to $\{0,1\}^D$ first, as detailed in Section~\ref{sec:apx}.
Rationality implies polynomial denominators by interpolation at a fixed
grid. Undo the subcube change of variables as above. The relation specifying
$J$ holds on the extended real polynomial by the Lie algebra equations.
The side-length threshold in that theorem is a fixed power of $T$ at fixed
dimension and filtration degree.

Both projections of $J$ are onto. Otherwise an annihilating horizontal
form of polynomial height gives an excluded relation on a dilated orbit.
Here a subalgebra surjecting to the abelianization generates the entire
nilpotent algebra by successive brackets. The kernel of the second
projection gives an ideal of the first algebra since the first projection
is onto. A nonzero ideal meets the center by iterated bracketing, impossible
by the central-line exclusion. Thus the second projection is an isomorphism
and dimension gives the same for the first. The subgroup is the graph
of a rational automorphism $\varphi$ of polynomial height. In particular
\[
 g_i(qt)=\epsilon_1(t)\varphi(\epsilon_2(t)^{-1})
          \,\varphi(g_k(pt))\,\varphi(\gamma_2(t)^{-1})\gamma_1(t).
\]
Fix one automorphism and denominator by pigeonholing. A random bipartition
retains at least a quarter of the directed edges from left to right for
some choice. Apply $\varphi$ at the right vertices and symmetrize by
inversion.

Finally factor the Lie algebra by third commutators and project the
second layer onto one nonzero rational coordinate. This is possible
because the second layer modulo third commutators is nonzero. A rational
splitting of the abelianization and a scaling of the central coordinate
give exactly the law of Proposition~\ref{prop:center} by the two-step
Baker--Campbell--Hausdorff formula. All heights are polynomial and the
whole abelianization survives. That proposition gives \eqref{eq:horizontal}
on significantly many vertices, also after undoing $\varphi$. This
contradicts the exclusion.

\subsection*{Order of choices}
First fix the loss in selecting vertices, components, the edge threshold
and the factorization. These determine the polynomial sizes in the graph
and central obstruction, hence the dilated exclusions and finally
\eqref{eq:horizontal} on the original vertices. Deleting exceptional vertices
is done before graph extraction if needed, retaining at least half the
selected vertices. All powers in this finite list can be absorbed by
choosing $\eta$ small, also relative to the inductive exponent. The lower
threshold for $B$ comes only from the prime estimate, spectral comparison
and cumulative graph deletions. A sufficiently large fixed value, for
instance after imposing $B>10^6$ and the field threshold, is independent
of the later $j,B',C_*$. This avoids a circular choice of the last scale.
\end{proof}

\section{Approximation on prime lattices}\label{sec:apx}

We prove the analogue of \cite[Theorem A.10]{V}. The input on arithmetic
progressions is now simultaneous in all integral coordinates. The
multiplication matrix matters twice, in the convolution of two lattice
measures and in the transport of rational factors. In the latter step a
single evaluation in the direction of the identity element detects the
whole homogeneous polynomial as the prime varies.

Use integral coordinates on $\mathcal O$, and put $Q_L=[0,L)^D\cap\Z^D$.
Write $M_a$ for multiplication by $a$ and $\Lambda_a=M_a\Z^D$. Fix a
bounded box $U$ about $1$ with closure in $V^\times$. A prime in this
section is a generator $\pi\in PU$ of a prime ideal. Use at most one
generator per ideal. Thus
\[
 \|M_\pi\|\ll P,\qquad \|M_\pi^{-1}\|\ll P^{-1},\qquad
 d_\pi=[\Z^D:\Lambda_\pi]=\mathrm N((\pi))\asymp P^D .
\]
Choose representatives $b$ in $M_\pi[0,1)^D$. Define
\[
 I_{\pi,b}=\{t\in\Z^D:b+M_\pi t\in Q_N\},\qquad
 L_{\pi,b}g(t)=g(b+M_\pi t).
\]
When $N=Ph$, the sets $I_{\pi,b}$ have diameter $O(h)$ and contain
lattice cubes of side $\gg h$ for $h$ sufficiently large.

Fix a finite list of connected simply connected filtered nilpotent groups
with lattices and rational filtrations of bounded degree, in the degree
convention of \cite{LSS}. Filtration subgroups are connected. For each
nilmanifold fix any family of observables of modulus at most one and
bounded Lipschitz norm. The local meaning of a wave is
\[
    z\,1_{\Delta}(t)F(g(t)\Gamma),\qquad |z|=1,
\]
where $\Delta$ is a simplex in $\R^D$ and $g$ is a polynomial map
for the filtration, with $D$ integral parameters. On a finite set $I$
let $\mathcal A(I)$ be the closed convex hull of these restrictions
and zero. One can permit arbitrary open or closed faces, by perturbing
the defining inequalities on the finite set. The preimage of a simplex
under an invertible affine map is again a simplex. Intersecting it with a
box or a parallelotope costs at most a bounded number of simplices by
triangulation, choosing common faces by an infinitesimal generic
translation. The number of traces of simplices on $m$ points is
$(1+m)^{O_D(1)}$, by counting sign regions of linear inequalities
in the parameters of each face.

\begin{theorem}\label{thm:apx}
There is $c>0$, depending on the fixed data, with the following
property. Let $H_0,P$ be integers with $H_0$ sufficiently large and
\[
 H_0^{1/20}\le\log P\le H_0^{1/5},\qquad
 h=H_0P^i,\quad i\in\Z_{\ge0},\quad N=Ph,\quad
 2\le r\le(\log\log\log H_0)^c .
\]
Let $w_\pi\ge0$ have sum one and
$\max w_\pi\le C_0 e^r(\log P)/P^D$ for fixed $C_0$.
Suppose $L_{\pi,b}C_\pi\in\mathcal A(I_{\pi,b})$ for every residue,
and set $C=\sum_\pi w_\pi C_\pi$ on $Q_N$. Then
\[
     \min_{A\in\mathcal A(Q_N)}\|C-A\|_{L^2(Q_N)}\le e^{-r}
\]
for probability normalization. The original list and the allowed
observables are unchanged.
\end{theorem}

In the proof below a bound of the first kind is $\exp(r^{O(1)})$
and an admissible bound is $\exp(\exp(r^{O(1)}))$. The implicit
constants may be enlarged a bounded number of times depending only
on fixed data. Taking $c$ sufficiently small makes every admissible
bound used below $(\log H_0)^{o(1)}$. In particular a power of an
admissible bound with exponent of the first kind is admissible.
We write $A\ll B$ with the fixed data understood.

\subsection{Combining directions}

For a finite set $I$ let $D_s(f)$ denote the sum of alternating
products over all integer $s$-cubes for a function zero outside $I$.
Thus $\|f\|_{U^s(I)}^{2^s}=D_s(f)/D_s(1_I)$. The following
version of \cite[Lemma A.8]{V} also applies to ordinary rational
prime steps.

\begin{lemma}\label{lem:apx-concat}
Let $\mathcal P$ consist of $M$ pairwise coprime integral elements
with all singular values of $M_a$ comparable to $P$. Assume
$N/P$ sufficiently large, $s\ge2$, $l=2^s-1$ and $|f|\le1$ on
$Q_N$. Put
\[
 \delta=\E_{a\in\mathcal P}\E_{b\bmod\Lambda_a}
       \|L_{a,b} f\|_{U^s(I_{a,b})}^{2^s}.
\]
Then for some $C$ depending only on $D,s$ and the comparability
constants,
\[
 \delta^C\ll\|f\|_{U^l(Q_N)}^{2^l}+M^{-1}+P^2/N .
\]
\end{lemma}
\begin{proof}
Assume $\delta>0$, $P^2<N$, and set $L=\lceil AN\rceil$ with
$A=C_1/\delta$ for a large constant $C_1$. Work in
$G=(\Z/L\Z)^D$. Use the difference law $\mu_a$ of two independent
uniform points of $Q_L\cap\Lambda_a$, and use $*$ for convolution
of probability measures. If $a\ne a'$, then
\[
   \|\mu_a*\mu_{a'}-1\|_\infty\ll P^2/L
\]
in densities relative to the uniform measure. Indeed, for a given
$t$, split $Q_L$ into at most $2^D$ boxes according to the reduction
of $x-t$ modulo $L$. In each, $x\in\Lambda_a$ and
$(x-t\bmod L)\in\Lambda_{a'}$ specify a single coset of
$\Lambda_{aa'}$ by the Chinese remainder theorem. A fundamental cell
has diameter $O(P^2)$ and volume $d_a d_{a'}$. Counting cells gives a
total error $O((L+P^2)^{D-1}P^2/(d_a d_{a'}))$ around
$L^D/(d_a d_{a'})$. A single sample set has size
$(L^D/d_a)(1+O(P/L))$. This proves the assertion for the difference
of the two samples, hence for its convolution with its reflection.

Write $B_{a^s}(f)$ for the cube average on $G$ with uniform
origin and $s$ independent steps of law $\mu_a$, extending $f$ by
zero. More generally a list of subscripts gives the step laws, with
$G$ denoting the uniform law. All such diagonal averages are
nonnegative by expressing a step as a difference. We have
\[
 B_{a^s}(f)
 = L^{-D}(d_a/L^D)^s\sum_b D_s(L_{a,b}f)
       + O((N/L)^{D(s+1)+1}).
\]
Indeed a supported step has a representative with
$\|t\|_\infty<N$. For these representatives the contribution without
wraparound has mass
$(d_a/L^D)1_{\Lambda_a}(t)(1+O(N/L))$ by the same cell count.
The total wrapped mass in this range is $O((N/L)^{D+1})$ since the
first point lies within $N$ of a face and the second is in a box
of side $2N$ about it modulo $L$. Each other step and the origin
cost $O((N/L)^D)$, and all supported face identities hold over the
integers. The denominators $D_s(1_{I_{a,b}})$ are
$\gg (N/P)^{D(s+1)}$. Consequently
$\E_a B_{a^s}(f)\gg\delta^{D(s+1)+1}$.

For completeness, with $t\ge1$ the Cauchy--Schwarz replacement is
\[
  (\E_a B_{a^t}(g))^{2^{2t-1}}
  \le \E_{a,a'} B_{a^{t-1},(a')^{t-1},G}(g)
                +O(P^2/L+1/M),\qquad |g|\le1 .
\]
Squaring after removing the factor at the origin duplicates the
label and the steps. Freeze the last two steps $u,v$. The remaining
product is a mixed $(2t-2)$-cube with the function
$\overline{g(\cdot+u)}g(\cdot+v)$ at its origin, bounded functions
on the two individual faces and ones at mixed vertices. The one-vertex
Cauchy--Schwarz bound raises this average to power $2^{2t-2}$ and
replaces every vertex by the alternating copies of the origin function.
This bound follows by writing each step as $y_j^1-y_j^0$,
translating the uniform origin to $x+\sum_j y_j^0$, and successively
removing the factors using $y_j^1$ by Cauchy--Schwarz, duplicating
$y_j^0$. For $t=1$ the squared expression itself suffices. Translate
by $u$ and use the law of $v-u$, with the collision $a=a'$ costing
$1/M$. This proves the replacement by Jensen. Other independent
directions can be frozen first and included in $g$ by differencing.
Replacing a family of $t$ equal labels creates two families of size
$t-1$ with independent labels and one uniform step. After $2^s-1$
replacements only uniform steps remain. The resulting power on $G$
is at most $\|f\|_{U^l(Q_N)}^{2^l}$ by zero extension and the
integer face identities. This proves the lemma.
\end{proof}

\subsection{A global witness}

Let $s\ge2$ exceed the maximum wave degree. We use the following
elementary detection fact in parameter dimensions $k=D$ and $k=1$.
Suppose $f$ is bounded by one and supported in a box of side $O(L)$
in $\Z^k$, and
\[
     \left|\sum_x f(x)1_\Delta(x)F(g(x)\Gamma)\right|
                 \ge \rho L^k .
\]
Then $D_s(f)\gg \rho^{O(1)}L^{k(s+1)}$, provided
$L\ge C\rho^{-C}$. Here the implied constants depend on the fixed
data. To see this, embed the box in the middle of a torus of side
$L'\asymp L$ with a sufficiently large fixed ratio. Use independent
steps which are differences of uniform samples from a box of side
$\lfloor c_1\rho L\rfloor$, $c_1$ sufficiently small. On the support
of $f$ all vertices have unambiguous integer coordinates. Completion
of the missing vertex of a degree $<s$ nilmanifold cube is Lipschitz
on the projected cube set, as in \cite[Lemma A.7]{V}. This assertion
is about the $s$-cube of orbit values, independent of the number of
parameters. Equivalently the projection deleting one vertex is an
injective homomorphism on the filtered cube group with rational image
and inverse on the image, preserving the corresponding lattices.
On compact quotients it is a smooth embedding. Partitioning the
nilmanifold into cells of diameter $c_2\rho$ approximates the wave
without cutoff to $O(c_2\rho)$ by $\rho^{-O(1)}$ bounded products
of the other vertices. Smooth the cutoff, truncated first to the
supporting box, by averaging its translates over the sampling box.
The error in normalized $L^1$ is $O(c_1\rho+1/L)$ by the bounded
number of faces. The smoothed cutoff has Fourier $\ell^1$ norm
$O(\rho^{-k/2})$ by Parseval and the step densities have Fourier
$\ell^1$ norm $O(\rho^{-k})$. Expand these factors. Characters of
steps may be assigned to separate vertices, and a linear twist
preserves $U^s$ since $s\ge2$. The one-vertex inequality now proves
the fact, using zero extension. The same argument applies to intervals
or to a product of a bounded number of such polytope cutoffs.

\subsection*{A common prime estimate for both reductions}
We give the quantitative form needed for the shortest progression
lengths. The same estimate at fixed cutoff will be used in
Section~\ref{sec:weighted}. Write $\rho_K=\operatorname{res}_{z=1}
\zeta_K(z)$ and $\Lambda_K(x)$ for the von Mangoldt function of the
principal ideal $(x)$, with value zero at $x=0$. For rational primes $p$
and real $w\ge2$ put
\[
 c_p(x)=\frac{p^D}{|(\mathcal O/p\mathcal O)^\times|}
       1_{x\bmod p\in(\mathcal O/p\mathcal O)^\times},\qquad
 \mathcal C_w(x)=\rho_K^{-1}\prod_{p\le w}c_p(x).
\]
In particular $\|\mathcal C_w\|_\infty\ll_K(\log(2w))^D$ by the
rational Mertens bound. The notation $B_P$ below denotes the centered
box $[-C_2P,C_2P]^D\cap\Z^D$ containing $PU$, with $C_2$ fixed.

\begin{lemma}[Prime models on boxes]\label{lem:prime-model}
For any fixed full-dimensional bounded convex box $B$ and $m\ge2$,
uniformly for $2\le w\le(\log\log P)^{1/2}$,
\begin{equation}\label{eq:apx-prime}
 \|\Lambda_K-\mathcal C_w\|_{U^m(PB\cap\mathcal O)}
        \ll_{B,m,K}w^{-1/2^m}+(\log P)^{-1}.
\end{equation}
For any fixed $A,C>0$, $1\le q\le(\log P)^C$, $b\in\mathcal O$,
and convex $\mathcal R\subset[-C_2P,C_2P]^D$ one also has
\begin{equation}\label{eq:one-prime}
 \sum_{\substack{x\in\mathcal R\cap\mathcal O\\x\equiv b\bmod q\mathcal O}}
       \rho_K\Lambda_K(x)
 =\frac{\operatorname{vol}(\mathcal R)}{q^D}\prod_{p\mid q}c_p(b)
       +O_{A,C,C_2,K}(P^D(\log P)^{-A}).
\end{equation}
\end{lemma}

\begin{proof}
Use \cite[Theorem 12.1 and Remark 12.2]{Kai} with the fixed ideal
$\mathcal O$ and the chosen basis. The variable bound in that theorem
can be any sufficiently large fixed multiple of $P$, rounded up.
For \eqref{eq:one-prime} write $x=b+qy$ with $b$ represented in
$[0,q)^D$. Use two independent copies of the variables and of the
region for the two forms. This meets the two-form hypothesis, and each
linear part on the other kernel has image $q\mathcal O$. At $p\mid q$
the local factor is $c_p(b)^2$, and at $p\nmid q$ it is one. The product
sum is the square of the nonnegative sum on the left. Taking its
nonnegative square root, with error bounded by the square root of the
absolute error, proves the formula. Choose the exponent in the cited
theorem larger than both $2A$ and $C+2$.

For the first assertion let $\mathcal V=\{0,1\}^m$ and
$L_\omega(x,u)=x+\omega\cdot u$. Write $\mathcal R_P$ for the region
defined by all $L_\omega\in PB$, and $l=D(m+1)$. This region is convex
with volume $\asymp_{B,m}P^l$. For $S\subseteq\mathcal V$ let
\[
 \beta_p(S)=\E_{x,u\bmod p\mathcal O}
                    \prod_{\omega\in S} c_p(L_\omega(x,u)).
\]
On a single class $(x,u)\equiv b\bmod q$ the sum over $\mathcal R_P$
of $\prod_{\omega\in S}\rho_K\Lambda_K(L_\omega)$ is
\begin{equation}\label{eq:prime-mixed}
 \frac{\operatorname{vol}(\mathcal R_P)}{q^l}
 \prod_{p\mid q}\prod_{\omega\in S}c_p(L_\omega(b))
 \prod_{p\nmid q}\beta_p(S)+O_{A,C,B,m,K}(P^l(\log P)^{-A})
\end{equation}
for the same range of $q$. Indeed after substitution of the class the
coefficients are $O_m(q)$, and each pair of different linear forms has
a two-column minor $\pm1$ before scaling. After scaling, the image on
the other kernel is $q\mathcal O$, of finite index. Primes not dividing
$q$ see a bijective substitution, and each factor $\rho_K$ cancels the
reciprocal zeta residue in the prime theorem. With a single vertex use
the same independent-copy argument. For the empty set use an elementary
lattice count.

Take $q=\prod_{p\le w}p=(\log P)^{o(1)}$ in the stated range.
Expand the cube moment of $\rho_K(\Lambda_K-\mathcal C_w)$. For the
term with prime vertices $S$, multiply \eqref{eq:prime-mixed} by the
model factors at the other vertices, constant on each class. Sum over
all classes and divide by the number of cubes, which is
$\operatorname{vol}(\mathcal R_P)+O_{B,m}(P^{l-1})$.
The $q^l$ classes and all model bounds together cost
$(\log P)^{o(1)}$. With $A$ sufficiently large, the term before its
alternating sign is therefore
\[
 \prod_{p\le w}\beta_p(\mathcal V)\prod_{p>w}\beta_p(S)
                       +O_{B,m,K}((\log P)^{-2^m}).
\]
The probability of a nonunit is at most $D/p$, and distinct vertices
are pairwise independent modulo $p\mathcal O$ by the same minor.
Thus uniformly in $S$, $\beta_p(S)=1+O_{m,K}(p^{-2})$ including
the possible ramified primes after changing the constant. The first
product is bounded and the second equals $1+O_{m,K}(1/w)$. The common
term cancels in the alternating sum. Taking the $2^m$-th root proves
\eqref{eq:apx-prime}.
\end{proof}

\begin{lemma}\label{lem:apx-witness}
For $C$ as in Theorem~\ref{thm:apx}, if $A\in\mathcal A(Q_N)$
and $\|C-A\|_2>e^{-r}$, there exists a polynomial nilsequence $W$
of modulus at most one and fixed bounded degree such that
\[
   |\langle C-A,W\rangle_{Q_N}|\ge \exp(-r^{C_3}).
\]
Its dimension is $\le r^{C_3}$ and its rational complexity and
Lipschitz bound are $\le\exp(r^{C_3})$, for a fixed $C_3$.
\end{lemma}
\begin{proof}
Set $f=(C-A)/2$. A restriction of a global wave to $I_{\pi,b}$
is allowed, so $f$ itself is a weighted average of local mixtures.
Testing against $f$ gives the following for some
$\eta\ge\exp(-r^{O(1)})$. For a set of pairs $(\pi,b)$ with
\[
   \frac{\log P}{P^D}\sum_\pi\E_{b\bmod\Lambda_\pi}
                  1_{\text{selected}}(\pi,b)\ \ge\eta ,
\]
$f(b+M_\pi t)$ on $I_{\pi,b}$ pairs with a single local wave
with absolute mean at least $\eta$. Indeed
$|I_{\pi,b}|\asymp h^D$, and $w_\pi\ll e^r(\log P)/P^D$.
For $i\ge1$ the detection fact and Lemma~\ref{lem:apx-concat}
give a global Gowers norm bounded below by $\exp(-r^{O(1)})$.
Here the number of distinct labels with positive weight is at least
$P^D e^{-r}/(C_0\log P)$ and at most $O(P^D/\log P)$ by the prime
ideal bound. Also $P^2/N\le1/H_0$.

For $i=0$ we interchange the roles of two directions. We give the
details because in this step the parameter used for one direction
can be an ordinary integer. Choose an integer $k$ sufficiently large
in terms of $\eta$ with $k\ll\eta^{-O(1)}$. Put
$J=\lfloor h/(C_4 k)\rfloor$ for a sufficiently large fixed $C_4$
and use ordinary primes $j\in[J,2J)$. For each selected pair and
each $j$, average the local correlation over translates
$t=t_0+j u e$, $0\le u<k$, where $e$ is the integral coordinate
vector of $1\in\mathcal O$. With zero extension one may sum $t_0$
over a fixed box $[-C_5h,C_5h]^D$ containing all the translated
supports. This preserves the unnormalized sum exactly. A proportion
$\gg\eta$ of starts thus has a one-parameter correlation $\gg\eta$.
A simplex restricts to an interval and the degree is unchanged.
Apply the detection fact in one parameter and put $x=b+M_\pi t_0$.
For fixed $\pi$ the map $(b,t_0)\mapsto x$ is injective. Since
the resulting Gowers powers are nonnegative, enlarge the sum to the
whole box $B_P$ with weight $\Lambda_K$ using
$\Lambda_K(\pi)\gg\log P$ at the selected prime elements. With
$m=2^s$ this gives
\[
 \E_j \frac1{P^D}\sum_{\alpha\in B_P}\Lambda_K(\alpha)
 \frac1{N^D}\sum_{x\in\Z^D}
  \|u\mapsto f(x+j\alpha u)\|_{U^s([0,k)\cap\Z)}^{m}
 \gg \eta^{O(1)} .
\]
The bound is independent of $k$ once $k$ exceeds the detection
threshold. The mean mass of $\Lambda_K$ on $B_P$ is $O(1)$
by \eqref{eq:one-prime} with $q=1$.
On expanding the power, cubes with repeated vertices have relative
count $O_s(1/k)$ and contribute $O_s(1/k)$ since any single supported
vertex restricts $x$ to at most $N^D$ choices. Choose $k$ so this is
negligible. After translating the origin, there are distinct integers
$c_1=0,c_2,\ldots,c_m$ with $|c_i|\le k$ such that
\begin{equation}\label{eq:apx-pattern}
 \left|\E_j\frac1{P^D N^D}
 \sum_{\alpha\in B_P}\sum_{x\in\Z^D}\Lambda_K(\alpha)
                \prod_{\ell=1}^m f_\ell(x+jc_\ell\alpha)\right|
      \gg \eta^{O(1)},
\end{equation}
where each $f_\ell$ is $f$ or its conjugate. The integral coordinates
in this expression are ordinary vector coordinates.

Write $x=b+jy$ with $b\in Q_j$, $M_j=\lceil N/j\rceil$ and
$v_{j,b}(y)=f(b+jy)$ zero extended from $Q_{M_j}$. Embed
$y,\alpha$ into $(\Z/L\Z)^D$ for a prime $L\asymp M_j$ larger
than $10(M_j+kC_2P+1)$, with the same zero extensions. There is no
wraparound in the product because $c_1=0$ and the inputs are
supported in the indicated boxes. The normalization costs
$O((M_j/P)^D)=O(k^D)$. The forms $\alpha,y+c_\ell\alpha$
are pairwise independent in their two scalar coefficients over
$\Z/L\Z$. To bound the normalized average with one distinguished
function and the others bounded by one, average translations in
the kernel of each other form and use Cauchy--Schwarz successively.
Each translation changes the distinguished form by a uniform
independent vector, giving its $U^m$ norm. It need not be bounded.
With $\alpha$ distinguished, \eqref{eq:apx-prime} thus permits
replacement by $\mathcal C_w$ at negligible cost, choosing $w$
a sufficiently large fixed power of $1/\eta$ times a fixed constant.
This cutoff is allowed since $\log(1/\eta)\le r^{O(1)}$ and
$\log\log\log P=\log\log H_0+O(1)$, whereas
$r\le(\log\log\log H_0)^c$. It absorbs the factor $O(k^D)$.
With $y$ distinguished and
$\|\mathcal C_w\|_\infty\ll(\log(2w))^D$, we deduce
\[
    \E_j\E_{b\in Q_j}\|v_{j,b}\|_{U^m(Q_{M_j})}^{2^m}
       \gg\eta^{O(1)} .
\]
We used that a torus norm of an extended function is at most its
box norm by the integer face identities. Restricting to the actual
sets $I_{j,b}$ only decreases the denominators of these powers.
Now Lemma~\ref{lem:apx-concat} applies to the rational primes $j$
as integral elements since $J^2/N\ll h/P$ and there are
$\gg J/\log J$ such primes. This gives a global Gowers norm of
fixed order $\ge\exp(-r^{O(1)})$ also for $i=0$.

Finally the inverse theorem \cite[Theorem 1.2]{LSS} applies by a
one-dimensional encoding. Map $x\in Q_N$ to
$1+\sum_{j=1}^D x_j(4N)^{j-1}$ and extend by zero to
$[1,(4N)^D]\cap\Z$. The map preserves and reflects parallelogram
relations by the digit bounds. Therefore supported cubes correspond
bijectively and normalization loses only a fixed factor. A polynomial
sequence in the encoded variable restricts to a $D$-parameter
polynomial sequence of the same degree. Rescaling the observable
to modulus at most one gives the stated bounds.
\end{proof}

\subsection{Recurrence of homogeneous coefficients}

Write $\|x\|_{\R/\Z}$ for distance to the nearest integer. An
exceptional set of primes of size $P^D/(T\log P)$ will be counted
against the unweighted counting measure. No lower bound for the
number of primes in a chosen subfamily is needed.

\begin{lemma}\label{lem:apx-recur}
Let $F$ be a real homogeneous polynomial of fixed degree $j\ge1$
in $D$ variables. Let $Q,T\ge2$ be admissible. If at least
$P^D/(T\log P)$ primes $\pi$ satisfy
$\|F(\pi)\|_{\R/\Z}\le\epsilon=Qh^{-j}$, there is a positive
integer $q\ll T^{O(1)}$ such that each coefficient of $qF$ is within
$O(T^{O(1)}\epsilon P^{-j})$ of an integer.
\end{lemma}
\begin{proof}
First view these primes as lattice points of $B_P$. Their density
is $\gg 1/(T\log P)$, whereas $\epsilon\ll(\log P)^{-4}$.
The equal-side quantitative polynomial equidistribution theorem
on the circle \cite[Theorem 8.6, with the equal-side correction
in arXiv:1311.6170]{GT} yields
\[
      F(x)=A(x)/q + R(x/P),\qquad
      q,\ \|R\|_{\rm coeff}\le(\log P)^{C_6}.
\]
Here $A$ is homogeneous with integral coefficients primitive jointly
with $q$, $R$ is homogeneous, and the norm is the maximum coefficient.
Indeed a Lipschitz tent of width a small constant times the density
detects failure of equidistribution at a power of the density.
The horizontal character conclusion bounds all degree $j$ coefficients
modulo one after multiplying by an integer polynomially bounded in
the inverse density. Changing the binomial basis to monomials at
the top degree costs bounded factorials, and translating $B_P$ does
not change the top degree terms.

For a cube in normalized coordinates of side $(\log P)^{-B}$
with fixed $B$ and a residue modulo $q$, the number of primes in
that cell is at most
\[
 C_\sigma q^\sigma
           \frac{P^D}{\log P}\frac{(\log P)^{-BD}}{q^D}
 \qquad(\sigma>0).
\]
Apply \eqref{eq:one-prime} with exponent larger than
$D(B+C_6)+3$ and divide by the minimum prime weight $\gg_K\log P$
on the enlarged compact region. We use
$q^D/|(\mathcal O/q\mathcal O)^\times|\ll_\sigma q^\sigma$ by comparison
with $\prod_{p\mid q}(1-1/p)^{-D}$. Nonunit residues contain none
of the primes being counted since the rational prime below $(\pi)$
is $\gg P$. Apply the estimate only on boxes meeting $U$, enlarging
$U$ by a fixed small margin within $V^\times$.

Choose $B$ large enough that $R$ varies by at most $(\log P)^{-3}$
on each such cube. Therefore, with independent uniform
$b\in(\Z/q\Z)^D$ and normalized real variable $u$ in a fixed larger
box, one has
\[
   \Pr\left(\|A(b)/q+R(u)\|_{\R/\Z}
                 \le 2(\log P)^{-3}\right)
               \gg_\sigma T^{-1}q^{-\sigma}.
\]
For any arc of length $l$, the probability that $A(b)/q$ lies in
it is $O(l+q^{-\gamma})$ for some fixed $\gamma>0$. To verify this,
suppose the probability is $\rho>4l$. Replicate the residue
distribution on arbitrarily large equal-side boxes of side divisible
by $q$. A tent majorant and the same equidistribution theorem, with
the box size tending to infinity, give a common multiplier
$\ll\rho^{-O(1)}$ making all the top coefficients integral. In
fact the errors are smaller than $1/q$ for sufficiently large boxes.
Primitivity forces $q$ to divide the multiplier. This proves the
arc bound, also for $q=1$. Taking $\sigma$ small enough that
$\sigma<\gamma/2$ and $C_6\sigma<1$ gives $q\ll T^{O(1)}$.

Multiplication by $q$ removes the residue variable. Write
$S=\|qR\|_{\rm coeff}$ and $\ell=2q(\log P)^{-3}$. Then
$\|qR(u)\|_{\R/\Z}\le\ell$ holds on a fraction $\gg T^{-O(1)}$.
For clarity, a real homogeneous polynomial $G$ of coefficient norm
$S>0$ has
\[
 \Pr(\|G(u)\|_{\R/\Z}\le l)
              \ll l+(l/S)^{1/j}\qquad(0<l<1/4).
\]
Indeed on an enclosing ball the radial integral for the nonzero
integer targets is $O(l)$ on every ray. For
$G(t\omega)=t^j a$, $0\le t\le C$, the lengths at those targets
sum to $O(l |a|^{-1/j}\sum_{1\le n\ll |a|}n^{1/j-1})=O(l)$.
For the zero target choose a unit direction $\omega$ with
$|G(\omega)|\gg S$ by norm equivalence. On each parallel line the
leading coefficient has this magnitude, and factoring the univariate
polynomial shows the sublevel set lies in at most $j$ intervals of
length $O((l/S)^{1/j})$. This proves the estimate.

It follows that $S\ll T^{O(1)}(\log P)^{-3}$, including the case
$S=0$. Hence on the actual prime sample $|qR(\pi/P)|\le q\epsilon$,
since the nearest integer must be zero. We recover the true tolerance
even when $h$ is much larger than $P$. If $S>0$, apply the same
cell estimate now with modulus one, normalized mesh
$(\log P)^{-B'}$ and the zero-target polynomial $qR/S$.
Its derivative is bounded independently of $S$. This gives
\[
  T^{-1}\ll
     \left(q\epsilon/S+O((\log P)^{-B'})\right)^{1/j}.
\]
Taking $B'$ sufficiently large yields $S\ll T^{O(1)}q\epsilon$
and proves the claim.
\end{proof}

\subsection{Projecting the factorization}

Here are the size conventions for the remaining nilpotent group
arguments. Degrees are bounded by a fixed constant. Dimensions are
of the first kind, rational heights, complexities, inverse tolerances
and list sizes are admissible. We use the rational Mal'cev coordinate
estimates of \cite[Appendix B]{Leng} and \cite[Section A.12]{V}.
In particular rational Lie subspaces and quotients furnished by
bases of admissible height admit compatible bases and linear sections
of admissible height. In the coordinates used here, linear algebra
by minors in dimension $d$ costs at most $B^{(1+d)^{O(1)}}$ for
input height $B\ge2$. Products, inversion and changes to exponential
coordinates use the fixed nilpotence step and have admissible
coefficients. For the lattice in a rational subgroup one can first
clear denominators on a rational basis adapted to a flag of ideals,
then reduce successive logarithmic coordinates modulo those basis
multiples as in \cite[Section A.12]{V}. Here is a way to avoid iterating
a height loss $d$ times. In such a flag basis $(v_i)$, a single integer
$L\le B^{(1+d)^{O(1)}}$ puts all second-kind coordinates of the induced
lattice in $L^{-1}\Z$ and places every $\exp(Lv_i)$ in the lattice.
Indeed both coordinate changes use only minors and the fixed-step
Baker--Campbell--Hausdorff polynomials. A polynomial number of
denominators suffices since the step is fixed. The same observation
applies in a rational quotient by choosing a rational linear section
and projecting the original lattice. In the $i$th tail subgroup the
$i$th coordinate of the lattice is a subgroup between $L\Z$ and
$L^{-1}\Z$. Choose a preimage of its positive generator. By multiplying
on the right by integer powers of $\exp(Lv_j)$ for $j>i$ in order,
reduce its later coordinates to $[0,L)$, preserving all earlier ones.
Every intermediate point remains in the lattice, so the denominator
bound remains $L$. The resulting logarithms form a triangular adapted
basis, by removing successive coordinates of any lattice point.
These estimates concern
the target groups only, so their bounds are independent of the
number of input variables.

For a filtered group $B$ with Lie filtration $\mathfrak b_j$ write
$\operatorname{Poly}(B)$ for the group of polynomial maps of the
$D$ variables. In logarithmic coordinates these have the form
\[
   \log g(x)=\sum_{|\alpha|\le s_0} g_\alpha x^\alpha,\qquad
                g_\alpha\in\mathfrak b_{|\alpha|}.
\]
Here $s_0$ is the filtration degree. This follows by the binomial
Taylor expansion and the bracket filtration rule, or by removing
successive homogeneous terms by multiplication. These maps extend
to real arguments and are closed under affine substitution. We call
a map smooth at scale $L$ when $L^{|\alpha|}|g_\alpha|$ is
admissibly bounded for every $\alpha$, including zero, and rational
when the coefficients have an admissible common denominator with no
bound on numerator sizes. Each class is closed under products and
inversion with enlarged bounds. A rational polynomial gives periodic
cosets modulo the lattice with admissible scalar period. Indeed in
the coordinates of $g(x)^{-1}g(x+qy)$ every term has a factor $q$
and the denominators are bounded independently of the numerators.
Clear them in coordinates of the second kind. Conversely,
\cite[Definition 3.16]{LSS} supplies a common denominator for the
second-kind coordinates at positive integer arguments. Convert to
logarithmic coordinates and interpolate on $[1,s_0+1]^D\cap\Z^D$
to obtain an admissible coefficient denominator. For a metric smooth
factor $\varepsilon$ as in \cite[Theorem 5.4]{LSS}, the right
increments $\log(\varepsilon(x+e_j)\varepsilon(x)^{-1})$ are
polynomials of fixed degree and have size at most $B/L$ on the
first fixed positive grid for admissible $B$, by the local coordinate
comparison. Interpolation gives the same bound with enlarged $B$
on $\{0,1\}^D$, connecting the origin to the positive grid even
when the step estimate starts at $1$. On the full positive cube of
side $L$ the distance from the identity is now admissibly bounded
by summing the step bounds from the initial value. The
metric-coordinate comparison, followed by interpolation on a fixed
grid of separated points in each variable, proves the assertion.

\begin{lemma}\label{lem:apx-transport}
Let $B$ be as above and $B'\le B$ a rational connected subgroup
with rational filtration $B'_j\subseteq B_j$. Fix
$g\in\operatorname{Poly}(B)$, admissible bounds on the data and an
admissible $T\ge2$. Outside at most $P^D/(T\log P)$ prime labels,
simultaneously for all $b$ and all factorizations
\[
       L_{\pi,b}g=a u \rho,\qquad
       u\in\operatorname{Poly}(B'),\quad
       a\text{ smooth at }h,\quad \rho\text{ rational},
\]
one has $g=A g' R$ with $g'\in\operatorname{Poly}(B')$, $A$
smooth at $N$, $R$ rational, and
\[
        a^{-1}L_{\pi,b}A,\quad
              \rho(L_{\pi,b}R)^{-1}\in\operatorname{Poly}(B').
\]
The global triples may be taken from a fixed admissible list.
\end{lemma}
\begin{proof}
Use the lower central series $\mathcal B_{(t)}$ of
$\mathcal B=\operatorname{Poly}(B)$, starting at $t=1$. Set
$\mathcal U_t=\operatorname{Poly}(B')\mathcal B_{(t)}$.
Its successive quotients are vector groups since
$[\mathcal U_t,\mathcal U_t]\subseteq\mathcal U_{t+1}$.
Their Lie spaces have the form
\[
  \mathcal U_t/\mathcal U_{t+1}
       =\bigoplus_{j=0}^{s_0} V_j\otimes
               \operatorname{Sym}^j((\R^D)^*).
\]
Indeed in the pointwise bracket each monomial of degree $j+k$
is a product of a degree $j$ and a degree $k$ monomial, so the
bracket coefficient space is the same for every multi-index of
that degree. This property is preserved upon addition of the
subgroup algebra and passage to the quotient. The spaces at each
level before quotienting are nested with increasing degree, by
translation of polynomials. Thus lower-degree contributions under
translation are induced by fixed rational maps. All spaces admit
graded linear sections of admissible height.

At a given level project the equation to this quotient as
$L_{\pi,b}v=u_1+w_1$ with $v$ fixed, $u_1$ smooth and $w_1$
rational. Descend through homogeneous degrees $j>0$. At the top
degree the term is $v_j(M_\pi t)$. At each subsequent degree the
known higher terms contribute rational polynomials and smooth
polynomials with coefficients $O(B_1 h^{-j})$, where $B_1$ is
admissible, by $|b|\ll P$ and
$P^jP^{k-j}N^{-k}\le h^{-j}$ for $k>j$.
Clear all rational denominators, allowing every possible integer
multiplier up to their admissible bound. Evaluate the remaining
degree $j$ expression at the vector $e$ representing $1$. Since
$M_\pi e=\pi$, each scalar component now satisfies
$\|m v_j(\pi)\|_{\R/\Z}\le B_2 h^{-j}$. Lemma~\ref{lem:apx-recur}
applied to each component and multiplier splits all coefficients
of $v_j$ into rational numbers and errors $O(B_3 N^{-j})$,
with admissible $B_2,B_3$ and denominators, after excluding a
prescribed inverse admissible fraction. A component and multiplier
with fewer hits than the lemma's threshold contributes those hits
to the exceptional set. Taking common denominators is admissible
since the number of coordinates is of the first kind.

After substitution the discrepancy in each positive-degree rational
coefficient is rational of admissible denominator and has magnitude
$O(B_4/h)$ for admissible $B_4$, so vanishes. For degree zero
choose the rational term to match the constant of $w_1$ after
translation, using integrality of $b$. Its distance from the
original constant is admissibly bounded. This gives
$v=v_{\rm sm}+v_{\rm rat}$ with the two images exactly $u_1,w_1$.
There are only admissibly many possible splits since rational
coefficients are within admissible distance of fixed coefficients
and have bounded denominators. Lift through a graded section and
exponentiate, obtaining $A_t,R_t$. Replace the fixed map by
$A_t^{-1}gR_t^{-1}$ and the outer local factors by
$(L_{\pi,b}A_t)^{-1}a$ and $\rho(L_{\pi,b}R_t)^{-1}$.
They now lie in $\mathcal U_{t+1}$ and retain the size properties.
The number of stages is bounded by the step. At each stage the list
of fixed maps from preceding stages is available before applying
recurrence, so the prescribed exceptional budget can be divided
among the stages and the entries already on the list. Multiplying
the factors proves the lemma.
\end{proof}

\subsection{Comparison of lifts}

For variable tests $F_n$ on a nilmanifold allow dependence on
$n\bmod q$ for an admissible period $q$, and on $n/N$ in the
unit cube. Across an arrangement of at most an admissible number
of affine hyperplanes the function may change arbitrarily. Within
each sign cell and residue class it is jointly Lipschitz in the real
variable and the nilmanifold point with an admissible bound, and of
modulus at most one. Faces can be cells in their own right.

\begin{lemma}\label{lem:apx-lift}
Let $\varphi:J\to B$ be a rational surjection mapping each
filtration layer onto its counterpart. Give $J$ a lattice $\Gamma$
and suppose the dimension of the kernel is bounded by a fixed
constant. Fix $g\in\operatorname{Poly}(B)$, admissible bounds and an
admissible $T\ge2$. Except for pairs $(\pi,b)$ with
\[
 \frac{\log P}{P^D}\sum_\pi \E_{b\bmod\Lambda_\pi}
                    1_{\rm exceptional}(\pi,b)\le T^{-1},
\]
all allowed test families and all $l\in\operatorname{Poly}(J)$
with $\varphi l=L_{\pi,b}g$ satisfy
\begin{align}
 \Re\E_{t\in I_{\pi,b}} F_{b+M_\pi t}(l(t)\Gamma)
 \le
 \sup_{\substack{\widetilde l\in\operatorname{Poly}(J)\\
                    \varphi\widetilde l=g}}
       \Re\E_{n\in Q_N}F_n(\widetilde l(n)\Gamma)+T^{-1}.
 \label{eq:apx-lift}
\end{align}
\end{lemma}

\begin{proof}
We follow the kernel induction of \cite[Lemma A.12]{V}. In kernel
dimension zero the lift is unique. For any fixed $v:Q_N\to\C$ of
modulus at most one, orthogonality of residue characters gives
\begin{align*}
 &\frac{\log P}{P^D}\sum_\pi \E_b
 \left|\frac{d_\pi}{N^D}\sum_{\substack{n\in Q_N\\n\equiv b\bmod\Lambda_\pi}}
            v(n)-\E_{Q_N}v\right|^2\\
 &\hspace{10mm}=
 \frac{\log P}{P^D}\sum_\pi
 \sum_{\substack{\theta\in M_\pi^{-\mathsf T}\Z^D/\Z^D\\\theta\ne0}}
 \left|\E_{n\in Q_N}v(n)\exp(2\pi i n\cdot\theta)\right|^2
 \ll \frac{\log P}{P^D}\left(1+\frac{P^2}{N}\right)^D .
\end{align*}
Here $\exp(2\pi i n\cdot\theta)$ uses the circular constant.
Distinct quotients intersect only at zero by coprimality, and
frequency differences lie in the dual of the product lattice,
so the separation modulo $\Z^D$ is $\gg P^{-2}$. For the last
inequality use duality and majorize $1_{Q_N}$ by a nonnegative
Schwartz function of mass $O((N+P^2)^D)$ with Fourier support
inside a ball of radius less than half the separation. Such a
majorant is a dilated squared modulus of a band-limited Schwartz
function nonzero near zero. Poisson summation removes the off-diagonal
terms. The displayed bound is $O(H_0^{-4/5})$, and replacing the
normalization by the actual progression mean costs $O(1/h)$
by the lattice cell count.

Partition the compact quotient into cells of small inverse admissible
diameter, and use a grid of the same precision in $n/N$ together
with all residues for each allowed period. The number of sets is
admissible by the Mal'cev coordinate bounds. Apply the estimate to
their indicators on the fixed lifted trajectory and take a union
bound. Outside the stated budget, the empirical frequencies agree
in total variation to any prescribed inverse admissible accuracy.
The real cells touching one hyperplane have global mass
$O_D(\text{mesh}+1/N)$ by projecting along its largest normal
coordinate, uniformly in that hyperplane. Choose the mesh sufficiently
small for the given number of planes and the Lipschitz bounds.
This proves \eqref{eq:apx-lift} for every allowed family simultaneously.

For positive kernel dimension choose a rational central line
$Z\le\ker\varphi$ of admissible height. One obtains such a line by
taking the last nonzero space of repeated brackets of the kernel
with the full Lie algebra. Average $F_n$ over $Z/(Z\cap\Gamma)$.
If the real local average changes by at most $1/(4T)$, use induction
with increased accuracy on $J/Z\to B$. The quotient family is
allowed by the coordinate bounds. A global lift into $J/Z$ lifts
further into $J$ by a filtered linear section in logarithmic
coordinates, and the averaged integral is a mean of original
integrals over constant central translates. This suffices in this case.

Otherwise freeze the real variable on a finer grid, preserving the
residue parameter and the cells, at cost at most $1/(100T)$. Apply
Fej\'er approximation along the central circle to the same accuracy,
using an admissible order by the Lipschitz and length bounds. A
nonzero vertical frequency therefore has a correlation of inverse
admissible size on a single real cell and a single residue class,
measured relative to the total local volume. Its Lipschitz norm and
frequency height are admissible. The rational prime below $(\pi)$
exceeds every allowed period. Thus the residue condition on $t$
is $t=t_0+qv$ with $v\in\Z^D$. In these variables the domain lies
in a box of side $O(h/q)$ and has boundary in an admissible number
of hyperplanes. Tile by lattice cubes of side
$\lfloor h/(qB_5)\rfloor$. For sufficiently large admissible $B_5$
the cubes meeting these hyperplanes contain a negligible proportion
of the original volume, by the largest-normal-coordinate estimate.
One full cube therefore carries a correlation of inverse admissible
size. Its side is at least $h/B_6$ for admissible $B_6$.
In particular lower-dimensional cells cannot account for the
required correlation.

Apply the $D$-parameter central factorization theorem
\cite[Theorem 5.4]{LSS} to this cube. To arrange the initial value
write the value immediately preceding the cube in all coordinates
as $a_0\gamma_0$ in a bounded fundamental region times the lattice,
and normalize by $a_0^{-1}$ on the left and $\gamma_0^{-1}$ on
the right. Adjusting the observable by left translation preserves its
central character. The cube side exceeds the size threshold because
the dimension is of the first kind and all other bounds are
admissible. Restore these two constant factors and undo
$t=t_*+qv$, where $|t_*|\ll h$. We obtain, on the whole polynomial
domain,
\[
      l=\varepsilon l'\gamma,\qquad
      l'\in\operatorname{Poly}(J'),\quad J'\cap Z=\{1\},
\]
where $J'$ is a rational connected subgroup of admissible height,
$\varepsilon$ is smooth at $h$ and $\gamma$ is rational. The
extension is by polynomial identity. The substitution preserves the
claimed bounds by the side estimate and admissibility of $q$.
The induced filtration on $J'$ suffices. In the horizontal
splittings of the factorization one may work separately in each
coefficient space of total order $k$: if the horizontal map
restricted to that space sends a coefficient to an integral vector plus
an error of size $B_7 L^{-k}$ at side $L$, each integral relation
on its image from a minors basis annihilates the integral vector
by smallness for $k>0$. A rational section therefore lifts both
parts in that filtration layer. This is the degree argument of
\cite[Section A.14]{V}, applied to each multi-index.

Give $B'=\varphi(J')$ the filtration $\varphi(J'\cap J_j)$.
Apply Lemma~\ref{lem:apx-transport} to the projected factorization,
obtaining $g=A g' R$. In $\operatorname{Poly}(B')$ the two maps
\[
       (\varphi\varepsilon)^{-1}L_{\pi,b}A,\qquad
       (\varphi\gamma)(L_{\pi,b}R)^{-1}
\]
are respectively smooth and rational. Lift them through
$J'\to B'$ by a filtered linear section as $a_2,r_2$. Then
\[
   \varepsilon_1=\varepsilon a_2,\qquad
   l_1=a_2^{-1}l'r_2,\qquad \gamma_1=r_2^{-1}\gamma
\]
multiply to $l$ and project respectively to $L_{\pi,b}A$,
$L_{\pi,b}g'$ and $L_{\pi,b}R$.
The global map $\varepsilon_e(n)=\varepsilon_1(M_\pi^{-1}(n-b))$
is smooth at $N$ and projects to $A$. For the rational factor take
a rational filtered lift $R_0$ of $R$ and write
$\gamma_1=(L_{\pi,b}R_0)\tau$, with $\tau$ in the kernel and
rational. Choose a scalar coset period $q_0$ for $\tau$ and an
integral matrix $D_0$ inverse to $M_\pi$ modulo $q_0$. Then
\[
   \gamma_e(n)=R_0(n)\tau(D_0(n-b))
\]
projects to $R$, is rational with admissible denominator, and
$\gamma_e(b+M_\pi t)\Gamma=\gamma_1(t)\Gamma$. Using a modular
inverse prevents a large denominator in this step.

On $J'$ form the tests
\[
       F'_n(y)=F_n(\varepsilon_e(n)y\gamma_e(n)\Gamma).
\]
They descend to a fixed quotient of $J'$ of admissible complexity.
Indeed, in rational Mal'cev coordinates for $J'\cap\Gamma$ take a
sufficiently divisible common multiple $m_0$ and use the lattice
of coordinate multiples of $m_0$. The conjugation maps
$z\mapsto\gamma_e(n)^{-1}z\gamma_e(n)$ into $J$ have a common
admissible denominator in second-kind coordinates, because their
coordinate polynomials in $z,n$ have such a denominator and no
constant term in $z$. Clearing it and the group law denominators
suffices for the lattice to be closed and mapped into $\Gamma$
for every $n$. This requires no product of denominators over
residues. The cosets of $\gamma_e(n)$ are periodic with admissible
period. Choose a bounded representative for each. The right-invariant
metric, the bounded smooth left factor, and the subgroup coordinate
comparison give admissible Lipschitz bounds on each original real
cell after refining the period. The new family is allowed.

Induct for $J'\to B'$ with $l_1$ and $g'$. Its kernel dimension
strictly decreases since $J'\cap Z=\{1\}$. The local values agree
with the original ones and every resulting global lift $\widetilde
l_1$ gives a permissible global lift
$\varepsilon_e\widetilde l_1\gamma_e$. Finally the exceptional
sets are uniform: list rational subgroups and filtrations by their
bounded-height bases, the new lattices by the integer $m_0$, and
global base trajectories by Lemma~\ref{lem:apx-transport}. Each
list has admissible size. Continuous choices of the outer factors
belong to the family of tests already covered simultaneously.
Reserve part of the exceptional budget before each use of transport
and split what remains over its finite outputs for the next stage.
The depth is fixed by the original kernel dimension. This finishes
the induction.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:apx}]
Put $\tau=\exp(-r^{C_3})$ as in Lemma~\ref{lem:apx-witness}, and
include phase multiples in the class of witnesses. If the conclusion
fails, every $A\in\mathcal A(Q_N)$ has
$\sup_W\Re\langle C-A,W\rangle\ge\tau$. Finite-dimensional convex
minimax with the closed convex hull of the witnesses yields a
mixture $W$ with
\[
    \Re\langle C,W\rangle
       \ge\sup_{A\in\mathcal A(Q_N)}\Re\langle A,W\rangle+\tau/2 .
\]
One can take $O(\tau^{-2})$ summands by first approximating by a
finite mixture, then sampling in $L^2$ with expected squared error
at most the reciprocal sample size. Both sides without the gap are
one-Lipschitz. A product nilmanifold realizes the mixture as
$W_0(g(n)\Gamma_B)$, of dimension of the first kind and admissible
complexity. Interleave adapted bases by filtration depth, and take
the convex combination of the projected observables.

For each original group $G$, apply Lemma~\ref{lem:apx-lift} to
$J=B\times G\to B$ with the product lattice. For a local wave use
the joint lift $(L_{\pi,b}g,l)$ and the test
\[
   F_n(x,y)=1_{b+M_\pi\Delta}(n)
                  \overline{W_0(x)}\,z F(y).
\]
It is allowed since the image of a simplex is a simplex.
The supremum in \eqref{eq:apx-lift} is bounded by the global convex
supremum above. Thus the same upper bound, with error $1/T$, holds
on each nonexceptional progression for any local convex mixture.
The weight of $(\pi,b)$ in the global pairing is
$w_\pi |I_{\pi,b}|/N^D\ll e^r(\log P)/(P^D d_\pi)$.
After taking the union over the fixed list, an admissible $T$
can be chosen so the exceptional contribution and the comparison
error together are less than $\tau/2$. This contradicts the displayed
separation and proves the theorem.
\end{proof}

\section{From arbitrary short boxes to the marked estimate}\label{sec:shorttransfer}

We give the change of scale in detail.
The two inputs are Theorems~\ref{thm:apx} and~\ref{thm:marked}.
The argument follows Parts A.I and A.IV of \cite{V}.
The density of a narrow box of primes, the modulus for simultaneous conditioning and the motion of the archimedean region all depend on the dimension here.

\begin{theorem}[Short boxes]\label{thm:short}
Let $\Omega$ be compact in $V^\times$, $X\to\infty$, and $l=l(X)$ be an integer tending to infinity with $l=X^{o(1)}$.
Write $B_l=[0,l)^D\cap\Z^D$ in integral coordinates.
For any fixed complexity bound,
\[
 X^{-D}\sum_{y\in X\Omega\cap\mathcal O}
 \sup_{\Delta,F,g}\left|l^{-D}
 \sum_{n\in y+B_l}\lambda_K(n)1_\Delta(n) F(g(n)\Gamma)\right|=o(1),
\]
where $\Delta$ is a simplex, $F$ ranges over bounded Lipschitz observables on the indicated filtered nilmanifolds, and $g$ ranges over their polynomial maps in $D$ variables.
For every fixed $s\ge2$,
\[
 X^{-D}\sum_{y\in X\Omega\cap\mathcal O}
 \big\|\lambda_K(y+\cdot)\big\|_{U^s(B_l)}=o(1).
\]
\end{theorem}

\subsection{Geometry, costs and parameters}

In the proof write $\lambda=\lambda_K$.
We use $\mathrm N(n)=|N_{K/\Q}(n)|$ and the pairing
\[
 \langle A,C\rangle=\sum_{0\ne n\in\mathcal O}
 \frac{A(n)\overline{C(n)}}{\mathrm N(n)},\qquad
 \|A\|^2=\langle A,A\rangle .
\]
We only pair functions when at least one has finite support.
For $Z\in V^\times$ and a real $s>0$ put
\[
 I(Z,s)=\{n\in\mathcal O\setminus\{0\}:
       2^{-s}\le |n_v/Z_v|\le 2^s\ \text{at every infinite place }v\}.
\]
At complex places the absolute value here is the ordinary modulus.
Choose a fixed $s_*\ge 2$ so that $\Omega$ lies strictly within the corresponding region about $1$ of radius $s_*-1$.
Radii below stay between $s_*$ and $s_*+5$.
The centers used have $|Z_v|\asymp X^{1+o(1)}$, with the ratios of all these moduli bounded by a fixed constant.
The harmonic masses of the regions are bounded above and below by positive constants depending only on $K,s_*$.
Indeed the integral of $dn/\mathrm N(n)$ is invariant under multiplication by $Z$.
The Riemann sum has error $O(X^{-1+o(1)})$ by a unit mesh estimate at the boundary and differentiation of the weight in the interior.
In particular these limiting mass bounds are independent of any fixed upper bound on the ratios.

Use aligned blocks $y+B_h$, $y\in h\mathcal O$.
The support convention at $(Z,h,s)$ permits the union of \emph{whole} blocks meeting $I(Z,s)$, with zero on all other blocks.
This union lies in $I(Z,s+O(X^{-1+o(1)}))$ for $h=X^{o(1)}$.
The convention avoids cutting a wave by a curved archimedean boundary.

Fix a finite list of manifolds as in Theorem~\ref{thm:apx}, with a finite list of Lipschitz observables $|F|\le1$ on each.
A test has cost $L_0$ if on each aligned block its restriction belongs to $L_0$ times the closed convex hull $\mathcal A$ of the waves of that theorem (including phases and zero).
We use independent choices on distinct blocks.
Set
\[
 b_f(Z,h,s)=\sup_A\operatorname{Re}\langle f,A\rangle
\]
over supported tests of cost one.
Phases allow replacement of the real part by the absolute value.

We record two elementary facts about this definition.
In relative coordinates, the waves on $B_h$ have sup norm nets of cardinality $h^{O(1)}$ at any fixed inverse polynomial precision.
Indeed reduce the Taylor coefficients in order of total degree by right multiplication by lattice polynomials
$\gamma^{\binom{n}{\alpha}}$, with $\gamma\in\Gamma\cap G_{|\alpha|}$ and
$\binom{n}{\alpha}=\prod_i\binom{n_i}{\alpha_i}$.
Within a degree take any fixed order.
The coefficient at that index changes by right multiplication by $\gamma$, and earlier coefficients are unchanged, as can also be seen by evaluation on the lower multi-indices.
This puts each coefficient in a fixed compact set.
Polynomial coordinate growth in the nilpotent group then gives the claim by a polynomial mesh, using right invariance to pass to the quotient.
Simplex traces on $B_h$ add a polynomial factor by the hyperplane arrangement bound for a fixed number of halfspaces.
The same net property holds for products of two waves and their conjugates.

Second, let $p/P$ lie in a fixed sufficiently small neighborhood of $1$ and $N=Ph$ for positive integer $P$.
Multiplication by $p$ has singular values comparable to $P$ in our basis.
A lower block maps into $O_K(1)$ upper blocks of side $N$.
Conversely, after restriction to one residue class modulo $p$, division maps an upper block into $O_K(1)$ lower blocks.
In each operation, restriction and composition with the corresponding integral affine map in the new variable preserve polynomiality.
A block and a simplex cut give only a bounded number of linear inequalities after these operations.
Their intersection splits into $O_K(1)$ simplices.
For traces on finite sets one may first perturb the defining hyperplanes to avoid the sample points and then choose a triangulation using generic auxiliary interior points to avoid ties.
Consequently both operations increase the cost by at most a fixed factor $C_0$.
When $p/P$ is within $O(\zeta)$ of $u$ near $1$, the support center is multiplied or divided by $Pu$, with a radius increase at most $C_0\zeta$, after enlarging $C_0$ if necessary.
Here and below $\zeta\gg X^{-o(1)}$, so this also absorbs rounding to whole blocks.

Set $L=\log X$, $R=\log L$.
For a base side $H\to\infty$ put
\[
 z=(\log\log\log H)^c,\qquad \delta=\delta(H)=z^{-1/100},
 \qquad \eta=\delta^4,
\]
with $0<c<1/10$ strictly below the exponent in Theorem~\ref{thm:apx}.
We take all aligned side parameters in the transfer to be powers of two.
All primes used have odd norm.
Use a small closed box $U$ near $1$ as in that theorem.
We can work in a smaller concentric box whenever necessary so that generated ideals are distinct and the norm ranges of its dyadic dilates do not overlap.
The same property is used for the support of the smooth prime weight below.

\subsection{Two bands and removal of marks}

We first allow a function $f$ of bounded harmonic norm on the regions in use, with a fixed bound independent of $X$, such that
\begin{equation}\label{eq:trsign}
 f(pn)=-f(n)
 \quad\text{for all prime elements used at scales up to }
          \exp(R^{0.97}).
\end{equation}
Here $p$ is a prime element when $(p)$ is a prime ideal.
For a finite set $\mathcal P$ of such elements of distinct ideals define
\[
 V_{\mathcal P}=\sum_{p\in\mathcal P}\frac1{\mathrm N(p)},\qquad
 w_p=\frac1{V_{\mathcal P}\mathrm N(p)},\quad
 \mu_{\mathcal P}(n)=V_{\mathcal P}^{-1}\sum_{p\in\mathcal P}1_{p\mid n},
 \quad
 U_{\mathcal P} A(m)=-\sum_{p\in\mathcal P}w_p A(pm).
\]
For bands indexed by $j$ use subscripts $j$ in place of $\mathcal P$.
The symbols $\mu_j$ in this argument denote divisor counts, with no M\"obius signs.

Assume $H\le 2R^{12}$, $\frac12H^{1/15}\le\ell\le3H^{1/15}$, $\ell$ integral.
Let $H'=2^\ell H$, $Z'=2^\ell Z$ and
\[
 \mathcal K=[H^{29/400},H^{19/240}]\cap\Z .
\]
For $k\in\mathcal K$, take indices $j=k,k-\ell$.
The band $\mathcal P_j$ consists of prime elements in $2^j U_\eta$, where $U_\eta\subset U$ is a fixed box about $1$ contracted by $\eta$.
By the prime estimate of Lemma~\ref{lem:prime}, using smooth inner and outer cutoffs, uniformly
\[
 |\mathcal P_j|\asymp \eta^D 2^{jD}/j,\qquad
 V_j\asymp\eta^D/j\ge H^{-1/10},\qquad
 S_0=\eta^D\sum_{k\in\mathcal K}k^{-1}\asymp\eta^D\log H\ge e^{10z}.
\]
The last two lower bounds hold for large $H$.
For this application the auxiliary height parameter of Lemma~\ref{lem:prime} can be set to $2^j$, regardless of $X$.
The cutoff derivatives cost only powers of $\eta^{-1}=j^{o(1)}$.
Also $\ell=o(k)$ and $k=O(R^{19/20})$.
Thus even the product of all prime ideals in these bands has norm $X^{o(1)}$, since its log is $O(\exp(O_K(R^{19/20})))=o(\log X)$.

Here is a counting observation used several times.
On an aligned block of side $h=X^{o(1)}$, sampling the starts $y$ of the allowed blocks proportionally to $h^D/\mathrm N(y)$, the residues $-y\bmod p$ for any such family have joint density $1+O(X^{-1+o(1)})$ against independent uniform residues.
Indeed, write $\mathfrak d$ for the product ideal.
Since $h$ is a power of two, multiplication by $h$ permutes $\mathcal O/\mathfrak d$.
Partition the start lattice into cubes with step $h\mathrm N(\mathfrak d)$, using $\mathrm N(\mathfrak d)\mathcal O\subseteq\mathfrak d$.
Each complete cube contains each residue equally often, and both the relative weight variation and the boundary layer contribution are $O(X^{-1+o(1)})$.
For a fixed residue the partial cubes are bounded by the count for those same cubes completed, giving the pointwise density assertion.
In block averages freezing $1/\mathrm N(n)$ at the start has negligible error even against uniformly $X^{o(1)}$ weights.

\begin{lemma}\label{lem:trremove}
There is $k\in\mathcal K$ such that, for $j=k,k-\ell$, at either lower region $(Z,H)$ or $(Z',H')$, and for every test $A$ of cost $L_0$ supported there at radius at most $s_*+3$,
\[
 |\langle f(\mu_j-1),A\rangle|\le L_0 S_0^{-1/4}.
\]
In particular, if $C$ has cost $L_0$ at $(2^kZ,2^kH)$ and radius at most $s_*+2$, then
\begin{equation}\label{eq:trsamedestination}
 |\langle f,U_k C\rangle-\langle f,U_{k-\ell} C\rangle|
 \le 2 C_0 L_0 S_0^{-1/4}.
\end{equation}
\end{lemma}

\begin{proof}
At either lower length $h=H,H'$ and for either family of indices, the bands as $k$ varies are disjoint.
For any two distinct members $i,j$ of one family and any cost one test $A$, including products of two cost one tests, we claim
\[
 |\langle\mu_j-1,A\rangle|+
 |\langle\mu_i\mu_j-1,A\rangle|\ll H^{-1/10}.
\]
On $B_h$ replace the residues at block starts by independent ones as above.
Each prime can hit at most one position since $h=o(2^j)$ and the shortest nonzero vector in $p\mathcal O$ has length $\gg 2^j$.
Let $B_j(x)$ count the hits at $x$.
Then $\E B_j(x)=V_j$.
Outside probability $O(h^{-20D})$ the total count is at most $2h^DV_j$ and the maximum count is $O_D(\log h)$, by the tails for sums of independent indicators.
For a fixed wave $a$, Bernstein's inequality gives a tail $\ll\exp(-c_1H^{-1/4}h^DV_j)$ at tolerance $H^{-1/8}$ for
\[
 (h^D V_j)^{-1}\sum_{x\in B_h} a(x) B_j(x)
\]
about its mean.
Condition on the first band satisfying the displayed count bounds.
With coefficients $a(x)B_j(x)$ in the independent second band, the unnormalized variance is $O_D(h^D V_iV_j\log h)$ and the maximum summand is $O_D(\log h)$.
Thus the double average, divided by $h^D V_iV_j$, has tail $\ll\exp(-c_2H^{-1/4}h^D V_iV_j/\log h)$ at the same tolerance about the conditional mean.
These bounds allow the polynomial nets at mesh $h^{-2}$.
The normalized single and double masses have bounded second moments, since
$\E B_j(x)B_j(y)\le V_j^2+1_{x=y}V_j$ and the two bands are independent.
Hence the maxima satisfy the asserted mean bounds, and convexity allows arbitrary mixtures on each block.

Write $e_j$ for the supremum of $|\langle f(\mu_j-1),A\rangle|$ at cost one and select maximizing $A_j$.
The vectors $\sqrt{V_j}(\mu_j-1)A_j$ have bounded squared norms by the single point second moment.
Their pairwise inner products are $O(H^{-1/10}\sqrt{V_iV_j})$ by the claim.
The Gram matrix bound therefore gives
$\sum_{k\in\mathcal K}V_j e_j^2\ll 1+H^{-1/10} S_0$.
The four choices of lower region and index have comparable weights, so one $k$ works for all four by discarding the exceptional indices.
Finally substitution, \eqref{eq:trsign} and disjointness give exactly
\[
 \langle f\mu_{k-\ell},U_k C\rangle
 =\langle f\mu_k\mu_{k-\ell},C\rangle
 =\langle f\mu_k,U_{k-\ell} C\rangle.
\]
Apply the four bounds and the cost estimate to obtain \eqref{eq:trsamedestination}.
\end{proof}

\subsection{Raising one level}

Take $H\le2R^{12}$ and a dyadic $P$ with
\[
 H^{1/20}\le\log P\le H^{1/10},\qquad P^D\le (\log X)^{1/2}.
\]
Put $h=HP^i$ for an integer $i\ge0$ bounded independently of $X$, and $N=Ph$.
Let $\mathcal P$ be a set of $M$ prime elements in $P U$, with
\[
 M\gg e^{-z}P^D/\log P,\qquad
 \max_{p\in\mathcal P}|p/P-u|\ll\zeta
\]
for a point $u\in U$ and $e^{-z/2}\le\zeta=o(1)$.
Use $U_{\mathcal P}$ and $w_p$ from above, so $w_p\ll M^{-1}$.
Let $Y=Pu Z$.

\begin{lemma}\label{lem:trraise}
Suppose $A$ has cost $1\le L_0\le e^{\sqrt z}$ and support at $(Z,h,s)$, $s_*\le s\le s_*+2$.
Write $v=\|U_{\mathcal P} A\|$.
There exists a test $C$ of cost at most $C_0 L_0$ at $(Y,N,s+C_0\zeta)$, increasing the fixed constant $C_0$ if necessary, such that
\begin{align}
 \big|\|C\|^2-v^2\big|+
 \big|\langle A,U_{\mathcal P}C\rangle-v^2\big|
 +\max\big(0,\|U_{\mathcal P}C\|^2-v^2\big)&\le e^{-z/2}.
 \label{eq:trraise}
\end{align}
In particular $v\le\|A\|+O(e^{-z/4})$.
\end{lemma}

\begin{proof}
For $p\mid n$ put $B_p(n)=-\mathrm N(p)A(n/p)$, and otherwise put $B_p(n)=0$.
Set $B=\sum_p w_p B_p$. Coprimality and the harmonic pairing give
\[
 \langle A,U_{\mathcal P} C\rangle=\langle B,C\rangle,\qquad
 \langle B_p,B_q\rangle=\sum_{m\ne0}\frac{A(qm)\overline{A(pm)}}{\mathrm N(m)}
 \quad (p\ne q).
\]
The weighted off-diagonal sum of the latter pairings equals $v^2+O(L_0^2/M)$.
Indeed each diagonal term in the expansion of $v^2$ before weighting is $O(L_0^2)$ by the harmonic mass bound.

Round $A$ on each block to sup norm error at most $H^{-1/100}$, preserving cost and using zero on excluded blocks.
In the convex mixture for $A/L_0$ sample $O(L_0^2 H^{1/50}\log(2h))$ waves and use Hoeffding's inequality on the $h^D$ positions, followed by a wave net of mesh $h^{-3}$.
The resulting dictionary has log cardinality
$O(L_0^2 H^{1/50}\log^2(2h))\le H^{23/100}$.
Here $\log(2h)=O(H^{1/10})$ for a bounded set of $i$.
Rounding changes $v^2$ and the first pairing above against admissible $C$ by $O(L_0H^{-1/100})$, so we use the rounded test temporarily.

Sample the starts of all upper blocks in the support convention at $(Y,N,s+C_0\zeta)$, with weights proportional to $N^D/\mathrm N(y)$.
They cover the support of $B$.
The joint residue estimate applies, since $\log\prod_{p\in\mathcal P}\mathrm N(p)\ll P^D\le(\log X)^{1/2}$.
For every $p$, let $b_p$ be the chosen representative of $-y\bmod p$ in the fundamental parallelepiped
$M_p[0,1)^D$ of diameter $O(P)$ in the chosen coordinates.
On the set of $t\in\mathcal O$ for which $x=b_p+pt\in B_N$, write
\[
 a_p(t)=-A((y+b_p)/p+t),\qquad
 K_p(x)=\mathrm N(p)1_{x\equiv b_p\bmod p},\qquad
 B_p(y+x)=K_p(x)a_p(t)
\]
on that residue class, and use zero off it in the last expression.
Use the label $Y_p=(b_p,a_p)$.
The row has cost at most $C_0 L_0$ on its domain in $t$.
Since that domain meets only boundedly many translated lower blocks, the label is specified by the residue, the offset $(y+b_p)/p\bmod h\mathcal O$, and a bounded list of dictionary words.
Its entropy is at most $D_0=H^{1/4}$.

We detail how the weighted conditioning argument of \cite[Lemma A.4]{V} works on these rows.
Write $\E_x$ for the mean over $B_N$, and $\E$ for the expectation in the sampled blocks.
Uniformly over the residues,
\[
 \E_x K_p(x)\ll 1,\qquad
 L_{pq}:=\E_x K_p(x)K_q(x)\le A_*:=C_1(1+P^2/N)^D
 \quad(p\ne q).
\]
For the second bound use a single coset of $pq\mathcal O$, whose shortest spacing is $\gg P^2$.
The expectation of $L_{pq}$ in one uniform residue with the other fixed is bounded by a constant.
Put
\[
 \theta=(M A_*)^{-1/2},\qquad
 \varepsilon=D_0\sqrt{A_*/M}+X^{-1/2}.
\]
Since $A_*/M\ll e^z\log P\,(P^{-D}+h^{-D})$, we have $\varepsilon\ll H^{-0.18}$ even for $i=0$ and $D=1$.

Choose a finite partition $\omega$ of the finite sample space minimizing
$\sum_p w_p \mathsf H(Y_p\mid\omega)+\theta\mathsf H(\omega)$, where $\mathsf H$ is entropy.
Comparison with the trivial partition gives $\mathsf H(\omega)\le D_0/\theta$.
Comparison with each refinement by $Y_q$ gives
$\sum_p w_p I(Y_p;Y_q\mid\omega)\le \theta D_0$, where $I$ is conditional mutual information.
Thus
\begin{align*}
 \sum_p w_p \E_\omega
 D_{\rm KL}\big(\mathcal L(b_p\mid\omega)\,\|\,\mathrm{Unif}_p\big)
 &\ll\varepsilon,\\
 A_*\sum_{p,q}w_pw_q I(Y_p;Y_q\mid\omega)&\le\varepsilon .
\end{align*}
For the first line the sum of unweighted marginal entropy deficits is bounded by the joint deficit by subadditivity.
The latter is $O(X^{-1+o(1)})$ before conditioning, and conditioning increases it on average by at most $\mathsf H(\omega)$.

In an auxiliary law given $\omega$, use independent uniform residues, followed by independent rows sampled from the actual conditional distribution given $\omega,b_p$, with the zero word on null events.
Let $C_{0,p}(x)$ be the auxiliary mean of $B_p(y+x)$.
It is the conditional mean of $a_p((x-b)/p)$ for the unique selected representative $b$ of $x\bmod p$.
Consequently $C_{0,p}(b+pt)$ has cost at most $C_0 L_0$ in $t$.
Set $C_0'(x)=\sum_p w_p C_{0,p}(x)$, writing this word on each sampled upper block and using zero elsewhere.
With $\langle\, ,\,\rangle_N$ the uniform pairing in block coordinates, any $\omega$-measurable bounded word $G$ satisfies
\begin{align*}
 \big|\E\langle B-C_0',G\rangle_N\big|
 &\ll L_0\|G\|_\infty\sqrt\varepsilon,\\
 \big|\E\langle\mu_{\mathcal P}-1,G\rangle_N\big|
 &\ll\|G\|_\infty\sqrt\varepsilon .
\end{align*}
Indeed changing a single label law costs its total variation times the single-row mass bound times the sup bounds.
Apply Pinsker's inequality to the first entropy estimate and average.

For clarity the corresponding second moment comparison is
\begin{equation}\label{eq:trcross}
 \E\|C_0'\|_N^2
 =\sum_{p\ne q}w_pw_q\E\langle B_p,B_q\rangle_N
   +O(L_0^2(\varepsilon^{1/4}+M^{-1})).
\end{equation}
To verify it, for each $p$ we have
$\E(\sum_{q\ne p}w_q L_{pq})^2\ll 1+A_*/M\ll1$.
Use the uniform joint density bound, condition on $b_p$ under the uniform model and use $L_{pq}^2\le A_*L_{pq}$ on the diagonal.
At fixed $\omega$ discard residues whose conditional probability exceeds twice their uniform probability.
Averaged over $\omega,p$ with weights $w_p$, their probability is $O(\sqrt\varepsilon)$ in both the actual and auxiliary laws by Pinsker.
In the actual pair sum the discarded cost is $O(L_0^2\varepsilon^{1/4})$ by the preceding second moment and Cauchy--Schwarz.
In the auxiliary pair sum the bounded one-residue expectation of $L_{pq}$ suffices.
For the retained pairs write $\mu$ for the conditional joint law of $Y_p,Y_q$ and $\rho$ for the product of their conditional marginals.
On the good set $G_0$, factoring the difference of the densities into the sum and difference of square roots gives
\[
 \int_{G_0} L_{pq}|d\mu-d\rho|
 \le \left(\int_{G_0} L_{pq}\,d(\mu+\rho)\right)^{1/2}
       \left(2A_*D_{\rm KL}(\mu\|\rho)\right)^{1/2}.
\]
The first squared factor has bounded mean, by the original density estimate and the bound four for the product residue density on $G_0$.
The second squared factor has mean $O(\varepsilon)$ by the information estimate.
Finally replace the two retained marginals one at a time by the auxiliary laws, still on $G_0$.
The other residue has density at most two there, so the one-residue expectation bound and Pinsker cost $O(\sqrt\varepsilon)$ in normalized overlap.
This proves \eqref{eq:trcross} by conditional independence, adding the diagonal of the conditional means at cost $O(L_0^2/M)$.

Restore the harmonic weights by the block mass calculation.
Equation~\eqref{eq:trcross} gives $\|C_0'\|^2=v^2+O(L_0^2(\varepsilon^{1/4}+M^{-1})+X^{-1+o(1)})$.
On each value of $\omega$ apply Theorem~\ref{thm:apx} to $C_0'/(C_0 L_0)$ at parameter $z$.
The weight bound holds because $w_p\ll e^z\log P/P^D$.
Choose one approximant per value of $\omega$ and rescale.
This gives a supported test $C$ of cost $C_0 L_0$ with $\|C-C_0'\|\ll L_0 e^{-z}$.
Both $C$ and $|C|^2$ in block coordinates are $\omega$-measurable.
The first moment comparisons therefore give, with $E_0=L_0^2\sqrt\varepsilon+X^{-1+o(1)}$,
\[
 \langle B,C\rangle=\langle C_0',C\rangle+O(E_0),\qquad
 \|U_{\mathcal P}C\|^2\le
 \sum_{n\ne0}\frac{\mu_{\mathcal P}(n)|C(n)|^2}{\mathrm N(n)}
 =\|C\|^2+O(E_0).
\]
The inequality uses Jensen and substitution.
Combining these bounds and undoing the rounding proves \eqref{eq:trraise}.
Expanding $0\le\|A-U_{\mathcal P}C\|^2$ gives the last claim.
\end{proof}

\subsection{A step with two lower lengths}

Under the hypotheses of Lemma~\ref{lem:trremove}, for $s_*\le s\le s_*+1$ and some fixed $C_2$ we claim
\begin{equation}\label{eq:trjump}
 b_f(Z,H,s)\ge\delta
 \quad\Longrightarrow\quad
 b_f(Z',H',s+C_2\delta^2)\ge e^{-z/2}\ge\delta(H').
\end{equation}
Select $k$ as in that lemma, put $P=2^k$ and write $U_k$ for the first band operator.
The hypotheses of Lemma~\ref{lem:trraise} hold for $h=H$, $u=1$, $\zeta=\eta$.
In particular $P^D\le L^{1/2}$ for all large $X$, since $D$ is fixed.

Suppose the first lower bound in the conclusion fails.
Start with cost one and real pairing at least $0.99\delta$ with $f$.
As long as $A$ has real pairing at least $\delta/2$, cost $L_0\le e^{\sqrt z}$ and radius at most $s+C_2\delta^2-2C_0\eta$, we have
\[
 \operatorname{Re}\langle f,U_k A\rangle
 =\operatorname{Re}\langle f\mu_k,A\rangle\ge\delta/3.
\]
The support of $U_k A$ lies in the region about $Z/P$ with radius at most $s_*+3$.
The harmonic norm bound for $f$ gives $v=\|U_k A\|\gg\delta$.
Take $C$ from Lemma~\ref{lem:trraise} and replace $A$ by $A-U_kC$.
By \eqref{eq:trraise} its squared norm drops by at least a fixed positive constant times $\delta^2$.
On the other hand, the support of $U_{k-\ell}C$ is allowed in the target region at side $H'$.
The assumed failure and \eqref{eq:trsamedestination} give
\[
 |\langle f,U_k C\rangle|
 \le C_0^2 L_0(e^{-z/2}+2 S_0^{-1/4})\le e^{-z/3}.
\]
Each operation increases the radius by at most $2C_0\eta$ and multiplies the cost by at most $1+C_0^2$.
The initial squared norm is bounded by a fixed constant.
Take $\lceil C_3\delta^{-2}\rceil$ operations, with $C_3$ sufficiently large in terms of this bound and the decrement, and then fix $C_2>2C_0(C_3+2)$.
The cumulative pairing loss is $o(\delta)$ and the log cost is $O(\delta^{-2})=o(\sqrt z)$.
Thus all operations are permitted and the resulting squared norm would be negative.
This proves the first bound of \eqref{eq:trjump}.
For the second use $\log H'\asymp H^{1/15}$, so $\log(1/\delta(H'))$ grows as $(c/100)\log\log\log H$, which dominates $z$.

\subsection{Selecting the marks without a loss of angular measure}

We now prove Theorem~\ref{thm:short}.
Suppose first that the maximal correlations fail to vanish for some fixed finite list of observables and manifolds.
Pass to a sequence on which the normalized sum is bounded below.
Starting with the target $R^{12}$, prepend $(\log_2 T)^{15}$ whenever the current first target $T$ exceeds $l$.
This gives a finite list $T_0,\ldots,T_b=R^{12}$ with $T_0\le l$ and
$T_0\ge\min(R^{12},(\log_2 l)^{15})\to\infty$.
Put $H_i=2^{\lfloor\log_2 T_i\rfloor}$ and $\ell_i=\log_2(H_{i+1}/H_i)$.
The $\ell_i$ satisfy the bounds preceding Lemma~\ref{lem:trremove} for large $X$, since they equal $T_i^{1/15}-\log_2 H_i+O(1)$.
Write $H=H_b$, so $R^{12}/2<H\le R^{12}$.

Split each sliding wave at aligned blocks of side $H_0$.
Each such block can be used by at most $(l+H_0)^D$ starts.
On that block the restricted wave has bounded cost, by the simplex decomposition above.
It follows by summing the block maxima that the sum of their unnormalized absolute correlations is $\gg X^D$.
All these blocks meet $I(X,s_*)$.
On each, $\mathrm N(n)\asymp X^D$, and the relative variation of the weight is $O(H_0/X)$.
Choosing phases block by block yields, for a fixed $c_*>0$,
\[
 b_\lambda(X,H_0,s_*)\ge c_* .
\]

Fix $a_1=1/(4D)$.
Choose $0<a_0<a_1$ small, $B$ above the lower threshold of Theorem~\ref{thm:marked} with fixed slack, and $B'>B$ large.
We use here that this lower threshold is independent of $B'$ and of the fixed number of levels and upper exponent for the length chosen below.
For dyadic $P\in[L^{a_0},L^{a_1}]$ take all prime elements in a fixed smaller box $PU'\subset PU$ about $P$.
Let $\mathcal P_0$ denote their union.
For dyadic $Q\in[L^B,L^{B'}]$ use a fixed nonzero smooth weight $0\le w\le1$ supported within $U'$ and set $\alpha_q=w(q/Q)$ on these prime boxes.
Denote the latter family by $\mathcal Q_0$.
The ideals are distinct within and across these families.
For $\mathcal S=\mathcal P_0,\mathcal Q_0$ use $\alpha_p=1$ in the first family and define
\[
 m(\mathcal S)=\sum_{p\in\mathcal S}\frac{\alpha_p}{\mathrm N(p)},
 \qquad
 M_{\mathcal S}(n)=\frac{\sum_{p\in\mathcal S}\alpha_p1_{p\mid n}}{m(\mathcal S)}.
\]
By Lemma~\ref{lem:prime}, each dyadic piece at scale $P$ or $Q$ contributes mass comparable to $1/\log P$ or $1/\log Q$.
The two masses thus have lower bounds by positive constant multiples of $\log(a_1/a_0)$ and $\log(B'/B)$, respectively, for all sufficiently large $X$.
These can be made as large as needed before taking the limit.

Write $\bar\nu=M_{\mathcal P_0}$, $W_0=M_{\mathcal Q_0}$ and $f=\lambda\bar\nu W_0$.
For each of the regions in use,
\[
 \sum_{n\in I(Z,s)}\frac{|M_{\mathcal S}(n)-1|^2}{\mathrm N(n)}
 \ll m(\mathcal S)^{-1}+o(1).
\]
Indeed expand the square.
The normalized divisibility frequencies are those for independent uniform residues up to negligible errors, with the diagonal contribution bounded using $\alpha_p^2\le\alpha_p$.
Only one or two primes occur in each term, of total norm $X^{o(1)}$, and the number of terms is also $X^{o(1)}$.
The same count for at most four primes factors the mean of $\bar\nu^2 W_0^2$ as the product of the corresponding independent second moments up to $o(1)$, by disjointness.
This gives the required bounded harmonic norms for $f$, and also for $\lambda W_0$.
Using Cauchy--Schwarz on $(\bar\nu-1)(W_0-1)$ and taking both masses sufficiently large,
\[
 b_f(X,H_0,s_*)\ge c_*/2.
\]
Here the support convention merely adds a negligible boundary layer.
All marked primes are larger in scale than $\exp(R^{0.97})$ for large $X$, so \eqref{eq:trsign} holds.

Apply \eqref{eq:trjump} with centers $Z_i=X H_i/H_0$.
Uniformly $\delta(H_{i+1})\le\delta(H_i)/2$ eventually, so the sum of increases of radius is $O(\delta(H_0)^2)=o(1)$ even if the number of steps is unbounded.
This yields, with $z,\delta$ calculated at $H$,
\[
 b_f(Z_b,H,s_*+1)\ge\delta .
\]
It holds also if $b=0$.

Set $\xi=\delta^{10}$.
For each $P$ partition $U'$ into boxes of diameter $O(\xi)$ and volume $\asymp \xi^D$.
The mark $\bar\nu$ is a convex combination of the marks $\mu_{\mathcal P}$ on these small boxes over all $P$.
Thus one $P$ and one such box about $u$ give a cost one test $A_1$ there at side $H$ with
\[
 \operatorname{Re}\langle\lambda W_0\mu_{\mathcal P}, A_1\rangle\ge\delta/2 .
\]
Here the support is still at $(Z_b,H,s_*+1)$.
Uniformly for these pieces,
\[
 M=|\mathcal P|\asymp \xi^D P^D/\log P,\qquad
 V_{\mathcal P}\asymp \xi^D/\log P\gg R^{-2}.
\]
This follows as for the earlier bands by smooth cutoffs, since $\xi^{-1}=R^{o(1)}$.
The order of selection matters.
Using only one small box near the scalar point at every dyadic scale would give insufficient total reciprocal mass.
We take the full family first, and adjust the later centers to the selected $u$.

\subsection{The final finite set of levels}

Fix an integer $J\ge2$ so large that $(J-1)a_0>30B'$.
For $0\le j\le J$ let
\[
 Y_j=Z_b(Pu)^{j-1},\qquad
 \nu_j(n)=V_{\mathcal P}^{-j}
   \sum_{p_1,\ldots,p_j\in\mathcal P}1_{p_1\cdots p_j\mid n},
 \qquad F_j=\lambda W_0\nu_j .
\]
The empty list gives $\nu_0=1$ and repetitions are allowed.
Level $j\ge1$ has side $h_j=HP^{j-1}$, and level zero imposes just the regional support restriction.
All centers have the required bounds since $J$ is fixed.
Set $\mathcal U=U_{\mathcal P}$.
For every finitely supported $A$ and $1\le j\le J$,
\begin{equation}\label{eq:trlevels}
 \langle F_j,A\rangle=\langle F_{j-1},\mathcal U A\rangle.
\end{equation}
Indeed remove the last prime in the ordered list by substitution, using $W_0(pm)=W_0(m)$.
Each lowering increases the radius by at most $C_0\xi$.

For $1\le j<J$ Lemma~\ref{lem:trraise} applies to side $h_j$, with $\zeta=\xi$.
The inequalities $a_0 R\le\log P\le R/(4D)$ and $H\asymp R^{12}$ give the required range for $\log P$.
The upper endpoint ensures $P^D\le L^{1/4}$ for the joint residue count, and $\xi^{-D}\ll e^z$ allows the stated weights.
The support center on raising is exactly $Y_{j+1}$.

We have the endpoint bounds, for radii at most $s_*+2$ and cost at most $e^{\sqrt z}$ at the top,
\begin{equation}\label{eq:trendpoints}
 |\langle F_0,A\rangle|\ll\|A\|,\qquad
 |\langle F_J,A\rangle|\ll \exp(-R^{1/2}).
\end{equation}
For the second, $W_0$ is the convex combination of the $Q$-marks in \eqref{eq:ar-marks} with coefficients proportional to their reciprocal mass.
Use Theorem~\ref{thm:marked} at real scale $X_J=Z_b P^{J-1}$ and side $3h_J$ on a fixed enlarged compact archimedean region containing all the normalized supports.
The element $u^{J-1}$ ranges in a compact subset of $V^\times$.
Here $\log\log X_J=R+o(1)$, $j=J$ is fixed, $h_J\ge Q^{20}$ and $3h_J\le(\log X_J)^{C_*}$ for a fixed sufficiently large $C_*$.
The bounds on $P$ and $Q$ have slack by using $a_0/2$ and slightly enlarging the allowed range of exponents of $Q$.
Each aligned block lies in $\gg h_J^D$ sliding boxes of the stated side, and each sliding box contains only boundedly many such blocks.
The simplex and block intersections can be triangulated with bounded cost.
Freezing the harmonic weight on a block has negligible error since the marked weights are $X^{o(1)}$ pointwise and $h_J=X^{o(1)}$.
By convexity the total bound is $O(e^{\sqrt z}P^{-c_4})$ for some fixed $c_4>0$, proving \eqref{eq:trendpoints}.
Also, for $1\le j<J$, norm at most one, radius at most $s_*+3/2$ and cost at most $e^{\sqrt z/2}$,
\begin{equation}\label{eq:trinterior}
 |\langle F_j,A\rangle|\ll 1.
\end{equation}
Iterate \eqref{eq:trlevels} to level zero, applying the norm bound of Lemma~\ref{lem:trraise} each time.
The bounded number of steps preserves the required radius and cost bounds.

We include the final increase argument of \cite[Section A.18]{V} to make the losses explicit.
Let
\[
 q=\delta^2,\qquad \vartheta=1/(4J),\qquad d_j=q(1-2\vartheta)^{j-1},
 \qquad D_j=\prod_{i=1}^j d_i,\qquad g=\vartheta^2 q^2/100 .
\]
Thus $D_0=1$ and $q/2\le d_j\le q$.
At norm at most one use the value
$s_j(A)=\operatorname{Re}\langle F_j,A\rangle/D_j$.
Rescaling $A_1$ by a fixed constant gives initial value $\gg\delta/q\to\infty$.
At either endpoint this is impossible by \eqref{eq:trendpoints}, since $D_J\ge(q/2)^J$.

Consider an interior test of value $s$ at least the initial one.
Let $v=\|\mathcal U A\|\le1+O(e^{-z/4})$.
If $v\le d_j/(1+g)$, then $(1+g)\mathcal U A/d_j$ at level $j-1$ has norm at most one and value $(1+g)s$ by \eqref{eq:trlevels}.
Otherwise $v>q/3$.
Choose $C$ by Lemma~\ref{lem:trraise}.
The test $C/(v+\epsilon)$ with $\epsilon=e^{-z/4}$ has norm at most one.
If it attains value at least $(1+g)s$ at level $j+1$ we are done with this step.
If it does not, \eqref{eq:trlevels} gives
\[
 \operatorname{Re}\langle F_j,\mathcal U C\rangle
 \le (1+g)sD_j(1-2\vartheta)d_j(v+\epsilon)
 \le (1-3\vartheta/2)v^2sD_j,
\]
since $d_j<(1+g)v$ and $g+\epsilon/v=o(\vartheta)$.
Remain at level $j$ with
\[
 A'=\frac{A-\vartheta\mathcal U C}{1-\vartheta(1-\vartheta)v^2}.
\]
The denominator is at least $1/2$.
By \eqref{eq:trraise},
\[
 \|A-\vartheta\mathcal U C\|^2
 \le 1-(2\vartheta-\vartheta^2)v^2+O(e^{-z/2})
 \le (1-\vartheta(1-\vartheta)v^2)^2,
\]
where $\vartheta^2v^2$ absorbs the error.
The new value satisfies
\[
 s_j(A')\ge s\frac{1-\vartheta(1-3\vartheta/2)v^2}
 {1-\vartheta(1-\vartheta)v^2}\ge(1+g)s.
\]
Each step adds at most $2 C_0\xi$ to the radius and multiplies the cost bound by at most $C_5/q$, for a fixed $C_5$.
Through $\lceil\delta^{-5}\rceil$ steps the total increase of radius is $O(\delta^5)$ and log cost is $O(\delta^{-5}\log(1/\delta))=o(\sqrt z)$.
Thus \eqref{eq:trinterior} bounds every possible interior value by $O((2/q)^J)$.
But the successive gains have product at least $\exp(c_J/\delta)$ for a constant $c_J>0$.
This contradiction proves vanishing for each fixed finite list.

Finally, bounded rational complexity gives finitely many manifold models in adapted bases by the bounded rational structure constants and lattice coordinates.
A fixed Lipschitz ball admits finite uniform nets at every fixed tolerance.
As $|\lambda|\le1$, taking such nets first proves the stated maximal estimate.
If the averaged Gowers norms failed to vanish, a fixed positive proportion in the $X^D$ normalization would exceed a fixed positive threshold.
Lemma~\ref{lem:boxinverse} would then give a fixed positive correlation on each such box with bounded complexity, contrary to the estimate just proved.
A whole box is allowed by taking a simplex containing it.
This completes the proof of Theorem~\ref{thm:short}.

\section{Recovery in the ordinary limit law}\label{sec:recovery}

We give the details of the recovery argument over a number field.
The strategy and the entropy iteration are those of Vojdanovski
\cite[Sections 1 and 3--7]{V}.
Three features matter in the passage to a general field.
Distinct prime labels are distinct ideals, all spatial budgets are
volumes, and the size and orientation of an iterated dilation have
to be controlled separately.
We use principal prime ideals only, with no assumption on the class
group.
All implied constants in this section can depend on the field,
the fixed integral basis and the fixed archimedean windows.

\subsection{The measure and its symmetries}

Write $V^\times$ for the elements of $V$ invertible at every
archimedean place.
We use the absolute norm $\mathrm N$ on elements and ideals, with
$\mathrm N(t)=\prod_{v\mid\infty}|t_v|^{[K_v:\R]}$ on $V^\times$.
Use additive Haar measure $dt$ for which $\mathcal O$ has covolume one,
and $d^\times t=dt/\mathrm N(t)$.
Write $\lambda(a)=(-1)^{\Omega((a))}$ on $K^\times$, using signed
valuations on fractional ideals, and set $\lambda(0)=1$ for the
construction of the sign process only.
Changing this last value has no effect on its limiting laws.

Given a sequence of real $L\to\infty$, take a subsequential vague limit
\begin{equation}\label{eq:ordinary-law}
 \sum_{a\in\mathcal O\setminus\{0\}}\frac{1}{\mathrm N(a)}
   \delta_{\left(a/L,\,a,\,(\lambda(a+r))_{r\in K}\right)}
 \ \longrightarrow\
 d\mathcal M(y)=d^\times t\,d\mu_t(z,X),
 \qquad y=(t,z,X).
\end{equation}
The space is $V^\times\times\widehat{\mathcal O}\times\{-1,1\}^K$,
where the completion is over nonzero integral ideals.
The last two factors are compact metrizable.
Lattice Riemann sums on compact time windows give the indicated
marginal, local boundedness, and hence subsequential compactness.
The same sums in any fixed residue class imply that under $\mu_t$
the marginal of $z$ is Haar probability $dz$ for almost every $t$.
For a relatively compact measurable window $J\subset V^\times$ of
positive measure put $\ell(J)=\int_J d^\times t$ and let
$\mathcal M_J$ denote normalized restriction to $t\in J$.

For $i\in\mathcal O$ and $a\in\mathcal O\setminus\{0\}$ put
\[
 S^i y=(t,z+i,(X_{r+i})_{r\in K}),\qquad
 D_a y=(at,az,(\lambda(a)X_{r/a})_{r\in K}),\qquad
 K_a(z)=\mathrm N(a)\mathbf 1_{a\mid z}.
\]
Here $a\mid z$ means $z\in a\widehat{\mathcal O}$.
We use $K_{\mathfrak a}$ with the same meaning for an ideal.
Then
\begin{equation}\label{eq:dilation-law}
 (S^i)_*\mathcal M=\mathcal M,\qquad
 (D_a)_*\mathcal M=K_a\,\mathcal M,\qquad
 D_a S^i=S^{ai}D_a,\qquad D_aD_b=D_{ab}.
\end{equation}
Indeed a fixed translation changes time and relative weight by
$o(1)$ on a fixed compact time set.
Substitution of $aa'$ for $a'$ in the defining sums gives the
dilation identity, since exceptions at zero disappear on each
finite cylinder.
The multiplication map is an isomorphism onto the slice $a\mid z$.
In particular, the same assertions hold on the completed spaces.

Let
\[
 \mathcal B=\sigma(t,z),\qquad
 F_i=\E[X_i\mid\mathcal B,(X_r)_{r\in K\setminus\{i\}}],
 \quad F=F_0,\qquad
 \mathcal A=\sigma(\mathcal B,(F_i)_{i\in K}).
\]
One may multiply the measure by a strictly positive integrable
function of time of integral one for these conditional expectations.
The image slice belongs to the base, and the exterior indices are
permuted bijectively.
Consequently
\begin{equation}\label{eq:r-equiv}
 F_i\circ S^j=F_{i+j},\qquad F_{ai}\circ D_a=\lambda(a)F_i .
\end{equation}
These countably many identities can be used simultaneously up to
null sets.

Fix a closed box $U$ of positive volume about $1$ in $V^\times$ so
small that $UU^{-1}$ contains no unit of $\mathcal O$ other than $1$.
For dyadic $P$ let $\mathcal P_P$ be the prime elements in $PU$,
and put $\nu_P=\E_{p\in\mathcal P_P}K_p$.
By the prime element theorem of Mitsui, as used in \cite{Kai},
$\#\mathcal P_P\asymp P^D/\log P$.
These elements represent distinct prime ideals.
Boxes of the form $[0,L)^D$ below use the fixed integral basis.

\begin{lemma}\label{lem:exterior}
For each finite $E\subset K$ and $i\in K$, $F_i$ is measurable
from $\mathcal B$ and the signs outside $E$.
Conditional on $\mathcal A$, the signs are independent with means
$F_i$.
\end{lemma}

\begin{proposition}\label{prop:recovery}
For every ordinary law and every fixed compact $I\subset V^\times$
there is a sequence of dyadic $P\to\infty$ and real observations
$|C_P|\le1$ such that
\begin{equation}\label{eq:r-final}
 \E_{p\in\mathcal P_P}
 \int_{t\in I}|C_P(D_p y)-F(y)|^2\,d\mathcal M(y)=o(1).
\end{equation}
The sliding words $(C_P(S^v y))_{v\in[0,P)^D\cap\mathcal O}$ belong
almost surely to a deterministic finite list of logarithmic size
$o(P^D/\log P)$.
The observation is common to the entire prime box.
\end{proposition}

\subsection{A family of divisors and exterior prediction}

Call a multiplier $a\in V^\times$ balanced if
$a/\mathrm N(a)^{1/D}$ lies in a fixed compact subset of
$V^\times$.
We enlarge this compact set by fixed factors when indicated.
By the unit theorem we may balance any multiplier by a unit, using
a fixed choice of representatives in logarithmic absolute values.
In particular a principal ideal has a balanced generator.
For such a generator, multiplication and its inverse on $V$ have
operator norms $O(\mathrm N(a)^{1/D})$ and
$O(\mathrm N(a)^{-1/D})$, respectively.
Every residue class modulo $a$ has a representative of size
$O(\mathrm N(a)^{1/D})$, by using a fundamental parallelepiped.
A translate of a cube of volume $H\ge\mathrm N(a)$ contains
\begin{equation}\label{eq:r-lattice}
 \frac{H}{\mathrm N(a)}
 \left(1+O\left((\mathrm N(a)/H)^{1/D}\right)\right)
\end{equation}
points of that class.
Indeed the boundary layer of width $O(\mathrm N(a)^{1/D})$
contains all the possibly cut fundamental cells.
The same estimate holds for uniformly well-conditioned
parallelepipeds.

Take an auxiliary integer $Q\to\infty$ and put
$L_0=\log Q$, $u=\log L_0$.
The parameter $Q$ measures a norm, unlike the side length $P$.
For a fixed nonempty finite $J\subset K\setminus\{0\}$ of size $k_0$,
choose $a_0\in\Z_{>0}$ clearing its denominators.
Let $\mathcal S$ be the principal prime ideals of norm in
$(\exp(L_0^{1/5}),\exp(L_0^{2/5})]$, and put
\[
 A=\sum_{\mathfrak p\in\mathcal S}(\mathrm N\mathfrak p)^{-1}
   =(1/(5h_K)+o(1))u,\qquad m_0=\lfloor L_0^{1/5}\rfloor ,
\]
where $h_K$ is the class number.
Here we use the prime ideal theorem in the principal ideal class
and partial summation.
For each product $\mathfrak h$ of $m_0$ distinct members of
$\mathcal S$ and principal prime $\mathfrak r$ satisfying
\[
 Q\le\mathrm N((a_0)\mathfrak h\mathfrak r)<2Q
\]
take one balanced generator $d$ of this product ideal.
Write $\mathcal D$ for the set of these generators and $n_d=\mathrm N(d)$.
Since $\mathrm N\mathfrak h\le\exp(L_0^{3/5})$, the large prime
$\mathfrak r$ is distinguished and has norm at least $Q^{1/2}$.
Unique ideal factorization avoids all repetitions.
Uniformly in $\mathfrak h$ the reciprocal norm mass of admissible
$\mathfrak r$ is comparable to $1/L_0$.
Two independent draws from $\mathcal S$ with weights
$1/(A\mathrm N\mathfrak p)$ coincide with probability at most
$1/(A\exp(L_0^{1/5}))$.
It follows that
\[
 \mu=\sum_{d\in\mathcal D}n_d^{-1}
 \asymp\frac{A^{m_0}}{\mathrm N(a_0)L_0m_0!},\qquad
 \log(1/\mu)=O_{a_0}(L_0^{1/5}u).
\]
Set
\[
 w(z)=\sum_{d\in\mathcal D}\mathbf 1_{d\mid z},\qquad
 w^+(z)=\sum_{d\in\mathcal D}\mathbf 1_{(d/a_0)\mid z},\qquad
 G(z)=w(z)/\mu.
\]
The two counts have Haar means $\mu$ and $\mathrm N(a_0)\mu$.

Let $b_0=1/(25h_K)$ and fix $0<\gamma<b_0$.
Put $U_0=\exp((b_0-\gamma)u^2)$,
$V_0=\exp((b_0+\gamma)u^2)$.
Choose $d$ with probabilities $1/(n_d\mu)$ and independently
choose Haar $z'$.
With probability $1-o(1)$,
\begin{equation}\label{eq:r-div}
 U_0\le w(dz')\le V_0,\qquad
 w^+(dz'+ds)\ge U_0\quad(s\in J).
\end{equation}
To see this, let $N_{\mathcal S}$ count the prime ideals of
$\mathcal S$ dividing its argument.
For $s\in J\cup\{0\}$ the argument
$(d/a_0)(a_0z'+a_0s)$ has the $m_0$ forced divisors, and the
remaining indicators are independent with reciprocal norm
probabilities.
The omitted reciprocals sum to $o(1)$.
By Chebyshev, simultaneously
$|N_{\mathcal S}-m_0-A|\le u^{3/4}$ with probability tending to one.
At the center the number of prime ideal divisors of norm in
$[Q^{1/2},2Q]$ has bounded expectation, so it is at most $u$
with high probability.
The upper bound follows from
\[
 \log\binom{m_0+j}{m_0}=(b_0+o(1))u^2
 \quad(j=A+O(u^{3/4})).
\]
For $j=\lfloor A-u^{3/4}\rfloor$ the Haar probability of
$N_{\mathcal S}\ge m_0+j$, divided by $\mu$, is at most
\[
 \frac{A^{m_0+j}}{\mu(m_0+j)!}
 \le \exp((-b_0+o(1))u^2).
\]
This follows from the factorial moment bound and the formula for
$\mu$ above.
The density at the center is $G$, and the density at the shifted
point is at most $w^+/\mu$, by summing over the classes
$z\equiv ds\bmod d$.
Restricting either count to be below $U_0$ therefore gives
probability $o(1)$ on the high-count event.
This proves \eqref{eq:r-div}.

\begin{proof}[Proof of Lemma \ref{lem:exterior}]
First treat $F$ on a compact time window $I$.
Choose a compact window $J_1$ of positive volume such that
$Q^{-1/D}dI\subset J_1$ for every balanced $d$ above, and a
compact $J_2$ containing $(Q^{1/D}/d)J_1$ for all such $d$.
The windows can be fixed before selecting any finite approximation.
Choose a bounded function $f$ of the base and finitely many signs
outside zero, $|f|\le1$, with
$\int_{t\in J_2}|f-F|^2d\mathcal M<\epsilon$.
Use the queried indices as $J$ in the construction, adjoining a
dummy index if needed.
Draw $d$ as above and $y$ with law $\mathcal M_{(Q^{1/D}/d)J_1}$.
The point $x=D_d y$ has density $G(z(x))$ against
$\mathcal M_{Q^{1/D}J_1}$ by \eqref{eq:dilation-law}.
Indeed the joint measure at a specified $d$ is
$\mu^{-1}\mathbf 1_{d\mid z(x)}\,d\mathcal M_{Q^{1/D}J_1}(x)$,
since the factor $n_d$ on dilation cancels its reciprocal in sampling.
Given $x$, the conditional distribution of $d$ is uniform on its
$w(z(x))$ possibilities.
Draw $q$ independently from this same conditional distribution.
By exchangeability and \eqref{eq:r-equiv},
$\lambda(dq)f(D_q^{-1}D_d y)$ estimates $F(y)$ with mean square
error at most $\epsilon/\ell(J_1)$.
It asks only for signs at $qs/d$ with $s\in J$.
For fixed $x,d$ the chance of hitting $E$ is bounded by
$\min(1,|E||J|/w(z(x)))$, whose expectation tends to zero by
\eqref{eq:r-div}.
Set the estimate to zero on such hits and average over $q$
given $d,y$.
Its coefficients depend only on the base and $d$.
For some $d$, Jensen's inequality and restriction to $I$ now
give an exterior approximation with integrated squared error
$\le\epsilon+o(1)$.
Exhaust time by compact windows and let $\epsilon$ decrease to zero.
For $i\in K$ choose a positive integer $a$ with $ai\in\mathcal O$
and use $F_i=\lambda(a)F\circ S^{ai}D_a$ with forbidden set
$a(E-i)$.
Finally $\mathcal A$ belongs to the exterior field of each one site.
In a product of distinct signs tested against a bounded
$\mathcal A$-measurable function, we can replace each sign in turn
by its conditional mean.
These mixed moments prove the conditional independence.
\end{proof}

\subsection{The initial dictionary}

Fix a large constant $A_0>1$, and use the window
$I_0=\{t:A_0^{-1}\le|t_v|\le A_0\text{ for all }v\mid\infty\}$.
All subsequent requirements on $A_0$ involve only $I$, the field,
the balancing constants and $U$.
Let $\mathcal B_0$ be the lattice points of the centered cube of
side $Q^{2/D}$, $H_0=|\mathcal B_0|\sim Q^2$, and $T_0=Q^{1/D}$.
For a word $a$ on a finite set, its dictionary is the deterministic
list of allowed words, and its cost is the logarithm of the number
of choices, including the information needed to identify a single
word but excluding the deterministic decoding rule.

Along a sequence of $Q$ there exist
\begin{align}
 &0\le W_0\le G=\E_{d_0}K_{d_0},\quad
 \int W_0\,dz=1-o(1),\quad W_0\le B_0,\quad
 1\le B_0\le \exp(e^{u/4}), \label{eq:r-initial}\\
 &\log(2|\mathcal W_0|)\le H_0 e^{-u^{19/10}}/B_0,\qquad
 \int \E_{i\in\mathcal B_0} W_0(z+i)
 |F_i-a^{(0)}_i|^2\,d\mathcal M_{T_0 I_0}=o(1), \label{eq:r-word}
\end{align}
where $d_0$ has the above divisor law and $a^{(0)}(y)$ is a
measurably chosen word in $\mathcal W_0\subset[-1,1]^{\mathcal B_0}$.

Here are the details, to specify the order in which the approximation
and the scales are chosen.
Fix $\epsilon>0$ and approximate $F$ on a fixed compact containing
$(T_0/d)I_0$ for every permitted $d$, with squared integral below
$\epsilon\ell(I_0)$.
The approximant $f$ takes values in $[-1,1]$ and uses a finite
box partition of time, a fixed residue modulus and the signs at a
fixed nonempty $J$ outside zero.
Construct the family above for this $J$.
Set $\tau=b_0/(4k_0)$, $\gamma=\tau/8$,
$W_0=G\,\mathbf1_{U_0\le w\le V_0}$ and $B_0=V_0/\mu$.
On the support of $W_0(z+i)$ form the average over $d\mid z+i$
in $\mathcal D$ of
$\lambda(d)f(D_d^{-1}S^i y)$.
By Jensen, stationarity, and the substitution
$S^iy=D_d x$, its weighted squared error relative to $F_i$ is at
most $\epsilon$ after integration.
Delete summands for which $w^+(z+i+ds)<U_0$ for some $s\in J$,
retaining the original denominator $w(z+i)$.
The change in weighted squared mean is $o(1)$ by
\eqref{eq:r-div}, with the same substitution.

All queried lattice points $i+ds$ lie in the original cube enlarged
by $O_J(Q^{1/D})$ in each direction.
The number of points $j$ there with $w^+(z+j)\ge U_0$ is
$O_J(H_0\mu/U_0)$ by \eqref{eq:r-lattice}, summed over $d/a_0$.
Likewise $\E_i W_0(z+i)\le1+O(Q^{-1/D})$ uniformly in $z$.
Independently sample the eligible points with probability
$\theta=\exp(-\tau u^2)$.
Keep each remaining summand if all its $k_0$ queried signs were
sampled, multiplying its value by $\theta^{-k_0}$.
Before clipping this is unbiased for the truncated average.
For fixed $i$ a summand intersects at most $k_0^2$ others including
itself, since $ds=d's'$ determines $d'$.
Each covariance has modulus at most $\theta^{-k_0}$.
The variance on the support is at most
$k_0^2/(U_0\theta^{k_0})$.
Clipping to $[-1,1]$ can only reduce the distance to the truncated
average.
By Markov's inequality a mask exists of size
$O_J(H_0\mu\theta/U_0)$ and weighted squared error
$O_J((U_0\theta^{k_0})^{-1})$ relative to that average.
Choose such a mask by finite enumeration and output zero off the
support.

To store the divisor and quotient tests, use the residue modulo the
product of the ideals $(d)$ and the fixed modulus, at cost
$O_f(Q\log Q)$ since there are $O(Q)$ balanced elements.
The box tests at $t/d$ require the signs of $O_f(Q)$ affine forms
in a fixed dimension, costing at most $O_f(Q)$.
The sampled locations and signs require
$O_J((1+H_0\mu\theta/U_0)\log H_0)$.
The sum of these costs, divided by $H_0/B_0$, is
$Q^{-1+o(1)}+O_f(\exp(-(\tau-2\gamma)u^2+u))$.
For each fixed approximant this is smaller than $e^{-u^{19/10}}$
for large $Q$, even with an additional $\log 2$ in the numerator.
The error is $O(\epsilon)+o(1)$ and the mass loss is $o(1)$.
Choosing the approximants first for $\epsilon\downarrow0$ and then
$Q$ sufficiently large gives \eqref{eq:r-initial}--\eqref{eq:r-word}.

\subsection{The entropy step}

We record the finite information estimate used below, following
\cite[Lemma 10]{V}.
Let $v$ range over finitely many sites, $d$ over finitely many
rows and $\mathcal B_*$ be finite public data.
Suppose $\pi(v,d)\ge0$ is determined by $\mathcal B_*$ and
$\E\sum_{v,d}\pi(v,d)\le1$.
Put
\[
 m_v=\sum_d\pi(v,d),\quad q_d(v)=\pi(v,d)/m_v\le\beta,\qquad
 \omega_d=\max_{d'\ne d}\sum_v\pi(v,d)q_{d'}(v),
\]
using zero when undefined.
Given the public data, a message $A_d$ of at most $\exp(c_d)$
possible values determines readings $a_d(v)\in[-1,1]$.
For arbitrary $Y_v\in[-1,1]$ and $0<\theta<1$ let
\[
 e^2=\E\sum_{v,d}\pi(v,d)|Y_v-a_d(v)|^2,\qquad
 J_*=\theta^{-1}\E\sum_d\omega_d c_d.
\]
One fixed subset $\Gamma$ with $\sum_{d\in\Gamma}c_d\le
\theta\sum_dc_d$ suffices to output $C(v)\in[-1,1]$ satisfying
\begin{equation}\label{eq:r-info}
 \left(\E\sum_v m_v|Y_v-C(v)|^2\right)^{1/2}
 \le e+2\sqrt\beta+(8J_*)^{1/4}.
\end{equation}

Indeed put $\mathcal G_G=\sigma(\mathcal B_*,(A_d)_{d\in G})$
and use conditional entropy $H_b$ and information $I_b$
on each fiber $\mathcal B_*=b$.
Minimize
$\Phi(G)+\alpha\sum_{d\in G}c_d$ with
$\Phi(G)=\E_b\sum_d\omega_d(b) H_b(A_d\mid\mathcal G_G)$ and
$\alpha=\Phi(\varnothing)/(\theta\sum_dc_d)$.
If $\Phi(\varnothing)=0$ use the empty set.
Comparison with the empty set gives the cost bound.
Adding one message at a time and summing the comparisons gives
\[
 \E_b\sum_{d,d'}\omega_d(b)
 I_b(A_d;A_{d'}\mid\mathcal G_\Gamma)\le J_*.
\]
Write $P_G$ for projection onto $\mathcal G_G$ and take
$C=P_\Gamma\bar a$, $\bar a=\sum_d q_d a_d$.
For $z_d=a_d-P_\Gamma a_d$, expand
$\E\sum_vm_v|\sum_d q_d(v)z_d(v)|^2$.
The diagonal costs at most $4\beta$.
For each $d\ne d'$ project $z_d$ onto
$\mathcal G_{\Gamma\cup\{d'\}}$ inside the cross term.
Its squared norm on each fiber at each $v$ is bounded by
$2I_b(A_d;A_{d'}\mid\mathcal G_\Gamma)$ by Pinsker's inequality.
Summing against $\pi(v,d)q_{d'}(v)$ costs at most $2J_*$.
The other factor has weighted squared norm at most four, so
Cauchy--Schwarz bounds the cross terms by $\sqrt{8J_*}$.
Jensen bounds the distance of $\bar a$ to $Y$ by $e$.
The triangle inequality proves \eqref{eq:r-info}.

\subsection{The prime ranges and the geometry of the rows}

Along the sequence fixed above put
\[
 \begin{gathered}
 m=\lceil100u\rceil,\quad h=\lceil100\log u\rceil,\quad
 k=\lceil5\log u\rceil,\quad n=mk,\quad\delta=n^{-2},\\
 g_j=u^{19/10}(13/10)^j,\quad\rho_j=e^{-g_j}.
 \end{gathered}
\]
We use $m$ stages of $k$ slots each, with prefix through stage $h$.
Write $E_j=\{(j-1)k+1,\ldots,jk\}$.
For slots $i\le hk$ let $v_i=(\log u)^{10}$, and take $v_i=n^6$
thereafter.
Starting with $X^*_0=10Q^2$, take
\[
 A_i=(X^*_{i-1})^4,\qquad Z_i=A_i^{\exp(C_Kv_i)},\qquad
 X_i^*=X^*_{i-1}Z_i,
\]
where $C_K$ is a sufficiently large fixed constant.

Use the principal prime ideals in $[A_i,Z_i]$ by norm.
Choose a balanced generator $r$ for each.
Partition full dyadic ranges $[X,2X)$ into norm intervals
$[x,e^\delta x)$, shortening the last one if necessary.
Subdivide each interval by the location of $r/x^{1/D}$ in
grid cells of diameter at most $\delta$ in a fixed compact
subset of $V^\times$.
There are $O_K(n^{2D+2})$ cells per dyadic range.
Discard each cell of cardinality below $x/(n^{2D+6}\log x)$.
By the prime ideal theorem in the principal class the retained
cells still have total cardinality $\gg_K X/\log X$ there.
In a retained cell $J$ of size $m_J$ and lower endpoint $x_J$
one also has $m_J\ll_K x_J/\log x_J$.
Since $\log\log Z_i-\log\log A_i=C_Kv_i$, the sum of
$m_J/x_J$ exceeds $v_i$ in slot $i$.
Select successively enough cells to have
$V_i=\sum_J m_J/x_J\in[v_i,v_i+1]$.
Choose a cell independently in each slot with probabilities
$m_J/(x_JV_i)$, then choose a uniform generator $r_i$ in it.
For the chosen cell $J_i$ write $x_i=x_{J_i}$ and take a nominal
multiplier $s_i$ of norm $x_i$ by normalizing a representative
of the cell.
In each embedding $r_i/s_i=1+O_K(\delta)$.
The atom of any particular generator in its slot is at most
$2/(V_i\mathrm N(r_i))$.

For $r$ in a chosen cell $J$ put
\[
 U_{J,r}(z)=\frac1{m_J-1}\sum_{\substack{s\in J\\s\ne r}}
 K_s(z)\prod_{\ell\in J\setminus\{r,s\}}
 \frac{\mathbf1_{\ell\nmid z}}{1-1/\mathrm N(\ell)},\qquad
 L_J=\E_{r\in J}K_rU_{J,r}.
\]
Both have Haar integral one.
On the support of $L_J$ exactly two primes in the cell divide
the residue, and either may be the first with equal conditional
probability.
Set $R_i=C n^{2D+6}\log X_i^*$.
Then $U_{J_i,r_i}\le R_i$, $L_{J_i}\le R_i^2$ since
$\sum_{\ell\in J_i}1/\mathrm N(\ell)\ll_K1/\log A_i$ and for
fixed $r_i$ at most one summand survives.
For any subset $E$ of slots,
\begin{equation}\label{eq:r-marks}
 \left\|\E_{\text{cells},r}\prod_{i\in E} U_{J_i,r_i}-1\right\|_2
 \ll\left(\sum_{i\in E}1/v_i\right)^{1/2}
\end{equation}
in Haar probability, also with any factors replaced by $K_{r_i}$.
Indeed
$\int K_aK_b\,dz=\mathrm N((a)+(b))$
by the Chinese remainder theorem.
For $K_{r_i}$ the atom bound gives a second moment
at most $1+2/V_i$ for the averaged function.
Dropping the exclusions in $U$ costs a factor $1+O_K(1/\log A_i)$
and gives the same marginal on its other label.
Multiplication over the disjoint slots proves the assertion since
$\sum_i1/v_i=o(1)$.

Here is the geometric normalization.
For each cell tuple up to stage $j$ choose a unit $\eta_j$ such that
\[
 T_j=Q^{1/D}\eta_j\prod_{i\le jk}s_i
\]
is balanced, with $\eta_0=1$.
Put $X(j)=\prod_{i\in E_j}x_i$.
Every new row is indexed by the actual multiplier
$d=(\eta_j/\eta_{j-1})\prod_{i\in E_j}r_i$.
With the earlier choices fixed, different tuples at this stage give distinct ideals, and
\[
 d\,T_{j-1}/T_j=1+O_K(k\delta)
 \quad\text{in every embedding},\qquad
 \mathrm N(d)=X(j)(1+O(k\delta)).
\]
In particular $d$ is balanced with a fixed enlarged constant
uniformly through all stages.
Choose a constant $C_1$ sufficiently large for the following
time and space inclusions.
Define
\[
 \begin{gathered}
 I_j=\{t:A_0^{-1}e^{C_1jk\delta}\le |t_v|
              \le A_0 e^{-C_1jk\delta}\ (v\mid\infty)\},\\
 \mathcal B_j=\mathcal O\cap T_j Q^{1/D}
             e^{-C_1jk\delta}[-1/2,1/2)^D,\quad H_j=|\mathcal B_j|.
 \end{gathered}
\]
Hence $(T_j/d)I_j\subset T_{j-1}I_{j-1}$ and
$\ell(I_{j-1})/\ell(I_j)=1+O(k\delta)$.
The boundary estimate gives
\begin{equation}\label{eq:r-size}
 H_j=(1+o(1))Q^2\prod_{i\le jk}x_i,\qquad
 \frac{\mathrm N(d) H_{j-1}}{H_j}
   =1+O(k\delta+Q^{-1/D}).
\end{equation}
Every hit $d\mid z+v$ with $v\in\mathcal B_j$ can be written
$v=b_d+di$ with $i\in\mathcal B_{j-1}$, taking the fixed small
representative $b_d$ of $-z$ modulo $d$.
In the coordinates of the preceding cube the linear distortion
before the shrinkage is $1+O_K(k\delta)$ in operator norm and
the translation is $O_K(H_{j-1}^{-1/D})=o(k\delta)$.
This proves the inclusion even at the faces.
Two different rows meet at most once.
Otherwise a prime ideal in the second and absent from the first
would divide a nonzero difference of preceding indices.
Its norm exceeds $A_{(j-1)k+1}/2$, whereas the absolute norm of
this difference is $O_K(H_{j-1})$.

\subsection{Iteration of the dictionaries}

Define $W_j=W_0\prod_{i\le jk} L_{J_i}$,
$B_j=B_0\prod_{i\le jk} R_i^2$ and $R(j)=\prod_{i\in E_j}R_i$.
The Haar mass of $W_j$ is the mass of $W_0$ and $W_j\le B_j$.
All these weights are unchanged by multiplication by an element
supported on future prime ideals.
Uniformly in the cells,
\begin{align}
 \log\log X^*_{hk}&\le u+O_K((\log u)^{12}),&
 \log\log X^*_n&=O_K(n^7), \label{eq:r-budgets}\\
 \log B_m&\le e^{u/4}+O_K(n^8),&
 \max_{1\le j\le m}\frac{\log R(j)}{g_{j-1}}&=o(1).
 \nonumber
\end{align}
Indeed the double logarithm increases by $C_K v_i+O(1)$ per slot.
Each prefix stage costs $O_K(ku)$ in $\log R(j)$, and
$g_h\gg u^{26}$ dominates even the total $O_K(n^8)$ afterwards.
Also $\log H_j\ge 2^j\log Q$ by the separation of ranges.

For each tuple through stage $j$ we claim there are measurable
words $a^{(j)}$ with dictionaries $\mathcal W_j$ on $\mathcal B_j$
satisfying
\begin{equation}\label{eq:r-dicts}
 \begin{split}
 \log(2|\mathcal W_j|)&\le H_j\rho_j/B_j,\\
 e_j^2&=\E_{\text{cells}}\int
  \E_{v\in\mathcal B_j} W_j(z+v)|F_v-a^{(j)}_v|^2\,
                  d\mathcal M_{T_j I_j}=o(1)
 \end{split}
\end{equation}
uniformly for $0\le j\le m$.
An earlier word is never chosen using later cells.
The initial case is \eqref{eq:r-word}.

Fix the cells through a new stage and take
$y=(t,z,X)$ of law $\mathcal M_{T_j I_j}$.
For each row put $\xi_d=\prod_{i\in E_j}m_{J_i}^{-1}$,
$U_d=\prod_{i\in E_j}U_{J_i,r_i}$ and assign weight
\[
 \pi(v,d)=\frac{\xi_d}{H_j}
     (W_{j-1}K_d U_d)(z+v).
\]
The public data consist of the initial divisor residues and
the residue at every prime in the chosen cells through this stage.
They determine the weights and $b_d$.
The site weights equal $W_j(z+v)/H_j$, the expected total
mass is at most one, and on positive mass the row distribution is
uniform on $2^k$ possibilities.
Write $\beta=2^{-k}$.
The message of row $d$ is the preceding word at
$y_d=D_d^{-1}S^{b_d}y$, read at $v=b_d+di$ as
$\lambda(d)a_i^{(j-1)}(y_d)$.
By \eqref{eq:r-equiv} the corresponding target is
$F_v(y)=\lambda(d) F_i(y_d)$.
For each representative $c$ the conditional law of $D_d^{-1}S^c y$
given $b_d=c$ is $\mathcal M_{(T_j/d)I_j}$ by \eqref{eq:dilation-law}.
Indeed $S^c$ takes this residue class to the slice $d\mid z$,
and $z+v=d(z(y_d)+i)$ on the row. The conditional normalization
$\mathrm N(d)$ is exactly the one in the dilation identity.
This conditional statement is used before conditioning on any of
the other public data.

For the input error $e$ in \eqref{eq:r-info}, extend each row
sum to all preceding indices and the time domain to
$T_{j-1}I_{j-1}$.
The two weights $W_{j-1}$ and $U_d$ are unchanged by multiplication
by $d$.
Thus the upper bound for $e^2$ is the preceding squared error
integral with extra weight $\sum_d\xi_d U_d(z+i)$ and factor
$1+O(k\delta+Q^{-1/D})$ by \eqref{eq:r-size}.
Average in the new cells.
The extra weight can be replaced by one with absolute cost
$O(\sqrt{k/v_{jk}})$ by \eqref{eq:r-marks}, since the squared
error is at most four and the residues in the old weight are
independent of all new ones.
No independence from the signs is being used.
Consequently
\[
 \E_{\text{cells}}e^2\le
 (1+O(k\delta+Q^{-1/D}))e_{j-1}^2+O(\sqrt{k/v_{jk}}).
\]

Apply \eqref{eq:r-info} with $\theta=\rho_{j-1}^{1/2}$.
By the one-intersection property, with $c_d=H_{j-1}\rho_{j-1}/B_{j-1}$ we obtain
\[
 \omega_d\le \beta \xi_d\mathrm N(d) B_{j-1}R(j)/H_j,\qquad
 J_*\ll\beta\theta^{-1}\rho_{j-1}R(j)\le e^{-2g_{j-1}/5}.
\]
The retained messages cost at most
$\theta X(j)H_{j-1}\rho_{j-1}/B_{j-1}$ since
$m_{J_i}\le x_i$ for large $Q$.
Dividing this by $H_j\rho_j/B_j$ gives a bound
$O(R(j)^2e^{-g_{j-1}/5})=o(1)$.
The public data cost
$O_K(Q\log Q+\sum_{i\le jk}x_i)=O_K(nX(j))$.
The corresponding ratio is
$O_K(n B_j e^{g_j}/H_{j-1})=o(1)$ by
\eqref{eq:r-budgets} and $\log H_{j-1}\ge2^{j-1}\log Q$.
This leaves room for the extra $\log 2$.

Taking the root mean square over cells in \eqref{eq:r-info} gives
\[
 e_j\le (1+O(k\delta+Q^{-1/D}))e_{j-1}
       +O\big((k/v_{jk})^{1/4}+2^{-k/2}+e^{-g_{j-1}/10}\big).
\]
The multiplicative factors have product $1+o(1)$.
The first additive errors sum to
$O(h k^{1/4}(\log u)^{-5/2}+m k^{1/4}n^{-3/2})=o(1)$.
The other two sums are $o(1)$ since $k\ge5\log u$
and $g_0=u^{19/10}$.
This proves \eqref{eq:r-dicts}.

\subsection{The two records and the final prime scale}

Denote a prefix cell tuple by $b$ and a suffix tuple by $b'$.
Write $H=H_b=H_h$, $T_b=T_h$, $W=W_b=W_h$, $B=B_h$,
$a=a^{(h)}$ and $\rho=\rho_h$.
Set
\[
 \begin{gathered}
 H_*=\max_b H_b,\qquad
 X'=\prod_{i>hk}x_i,\qquad P=2^{\lfloor(\log_2 X')/D\rfloor},
 \qquad Z=P^D,\\
 R=\prod_{i>hk}R_i,\qquad
 R_*=\log(16\max_{b'} Z).
 \end{gathered}
\]
This $P$ is independent of $b$.
We will use
\begin{align}
 & H_*\le \exp(e^{2u}),\qquad H_*=Z^{o(1)},\qquad
 B+R+R_*=Q^{o(1)},\qquad \rho(R+R_*)=o(1), \label{eq:r-budget2}\\
 & \log(2|\mathcal W_m|)=o\left(\frac Z{H_*^5\log Z}\right).
 \nonumber
\end{align}
The first line follows from \eqref{eq:r-budgets}, since every
suffix prime ideal has norm $>H_*^3$ and there are arbitrarily
many such slots.
For the second, $H_m\asymp ZH_b$ and
$H_*^6 \rho_m\log(16\max Z)=o(1)$ as $g_m\ge e^{26u}$.
All estimates are uniform in the tuples.

For the chosen suffix let
$d=(\eta_m/\eta_h)\prod_{i>hk}r_i$,
$U_d=\prod_{i>hk}U_{J_i,r_i}$ and let $p$ denote a uniform member
of $\mathcal P_P$.
The products $d$ and the elements $p$ are balanced with norms
$\asymp Z$.
For $d$ this follows from $dT_b/T_m=1+O(n\delta)$ in each
embedding.
The ideals $(d)$ and the weights $U_d$ are independent of $b$
in their definition.
The top prime norms exceed those in every chosen cell by a
factor tending to infinity.
Use the notation
\[
 M=\#\mathcal P_P\asymp Z/\log Z,\qquad
 \nu=\nu_P,\quad \nu^{(-p)}=\nu-K_p/M,\quad
 V'=\E_{d\mid b,b'}K_d.
\]
Here and below conditioning the average on the cell tuples means
only that we average the generators within their cells.
The weight $W_m$ is $W\,\E_{d\mid b,b'}K_d U_d$.
For fixed cells we have $\int V'\,dz=1$ and $\int (V')^2dz\le R$
after increasing the constant in $R_i$.
Indeed two independent draws of a generator in slot $i$ have
expected norm of their ideal gcd at most $1+2x_i/m_{J_i}$.
Moreover
\begin{equation}\label{eq:r-avmarks}
 \|\E_{b'} V'-1\|_1+
 \|\E_{b',d} U_d-1\|_1+
 \|\E_{b'}\nu-1\|_1=o(1).
\end{equation}
The first two assertions follow from \eqref{eq:r-marks}.
For the last, fix all cells except the last.
A given $Z$ restricts $x_n$ to a multiplicative interval of
ratio $2^D$, and $\log x_n\gg\log Z$ by the separation of slots.
The sum of $m_J/x_J$ over these cells is $O_K(1/\log Z)$ by the
prime ideal theorem, also after the shape subdivision.
Thus the atom of this $Z$ has probability $O_K(1/(v_n\log Z))$.
Each principal prime ideal belongs to at most $O_K(1)$ possible
top boxes and occurs once per box.
Its total probability is $O_K(1/(v_n\mathrm N\mathfrak p))$.
The ideal gcd identity gives $\int(\E_{b'}\nu)^2dz\le1+O_K(1/v_n)$.
All averaged functions in \eqref{eq:r-avmarks} use residues
disjoint from those used by $W$.

We detail the windows needed to compare all rows.
Choose fixed closed archimedean annuli $I_{\rm in},J_{\rm up},J_{\rm low}$, each specified
by lower and upper bounds on every $|t_v|$, so that the following
inclusions hold uniformly.
\begin{align*}
 d_1 I&\subset T_b I_{\rm in},\quad
   d_1=d_0\eta_h\prod_{i\le hk}r_i,\\
 p I_{\rm in}&\subset P J_{\rm up},\qquad
 (P/e)J_{\rm up}\subset J_{\rm low}\quad(e=p,d),\\
 T_b J_{\rm low}&\subset T_b I_h,\qquad
 T_b P J_{\rm up}\subset T_m I_m .
\end{align*}
These choices are possible in the indicated order because
$d_1/T_b$, $p/P$, $d/P$, and $T_m/(P T_b)$ belong to fixed
compact subsets of $V^\times$.
The last two inclusions require only that the original constant
$A_0$ be sufficiently large.
The ratios of the relevant time normalizations are bounded.

Take a half-open centered lattice cube $\mathcal C$ of side an integer power
of two $L$ satisfying $L\asymp_K (ZH)^{1/D}$ with a sufficiently
small fixed comparison constant.
Write $N=|\mathcal C|=L^D$.
We require $\mathcal C\subset\mathcal B_m$ and, for $e=p,d$,
all hits of $e$ in $\mathcal C$ to have the form
$v=b_e+ei$ with $i\in\mathcal B_h$, where $b_e$ is the small
representative of $-z$ modulo $e$.
Both requirements follow from the uniform condition numbers
and the bound $|b_e|\ll_K P$.
All these cubes represent the quotient by $L\mathcal O$.
Let $A$ be the restriction of $a^{(m)}$ to $\mathcal C$.
It follows from \eqref{eq:r-dicts}, the inclusions and bounded
volume ratios that
\begin{align}
 \E_b\int\E_{i\in\mathcal B_h}W(z+i)|F_i-a_i|^2
          d\mathcal M_{T_bJ_{\rm low}}&=o(1),\label{eq:r-two}\\
 \E_{b,b'}\int\E_{v\in\mathcal C}W_m(z+v)|F_v-A_v|^2
          d\mathcal M_{T_bP J_{\rm up}}&=o(1).\nonumber
\end{align}

\subsection{Fitting a new prime row from composite rows}

In this subsection take $y$ of law $\mathcal M_{T_bP J_{\rm up}}$,
write $Y(v)=F_v(y)$, and let $\E$ without a subscript include
all the cells, generators, the top prime and $y$ as applicable.
For $e=p,d$ write
\[
 k_e(v)=K_e(z+v),\qquad
 \mathcal L_e(f)=\E_{v\in\mathcal C}k_e(v)f(v),\qquad
 a_e(b_e+ei)=\lambda(e)a_i(D_e^{-1}S^{b_e}y).
\]
When used as functions of $v$, all arithmetic weights are
evaluated at $z+v$.
The conditional law given $b_e$ on the divided chart is
$\mathcal M_{(T_bP/e)J_{\rm up}}$.
We have
\begin{align}
 \E\mathcal L_d\big(W(1+U_d+\nu)|Y-a_d|^2\big)&=o(1),
 \label{eq:r-rowerrors}\\
 \E\mathcal L_p\big(W(1+V'+\nu^{(-p)})|Y-a_p|^2\big)&=o(1).
 \nonumber
\end{align}
In fact $\mathrm N(e)/N\ll_K 1/H$.
Extend the divided sums and integrals to the whole lower block
and time $T_bJ_{\rm low}$.
The extra weights are invariant under multiplication by $e$
since all their prime ideals are coprime to $e$.
After division we may increase $\nu^{(-p)}$ to $\nu$.
The lower error is then independent of the choice of suffix
in its definition.
Use \eqref{eq:r-avmarks}, bounding the squared error by four in
the difference and separating the Haar residues from those
of $W$.
Equation \eqref{eq:r-two} gives \eqref{eq:r-rowerrors}.

For each row let $f$ range over squared distances between two
words in its lower dictionary, restricted to the actual hits.
We need the comparisons
\begin{align}
 \E\max_f|\mathcal L_d(W(U_d-1)f)|&=o(1), \label{eq:r-conc}\\
 \E\max_f\big(\mathcal L_p(W(1-V')f)\big)_+&=o(1),\nonumber\\
 \E\max_f|\mathcal L_d(W(\nu-1)f)|
 +\E\max_f|\mathcal L_p(W(\nu^{(-p)}-1)f)|&=o(1).\nonumber
\end{align}
For the first two condition on the row label, its starting residue,
the cell tuples, and the residues defining $W$.
At each prime ideal $\mathfrak l$ in the extra weight we have
$\mathrm N\mathfrak l>H_*^3$ and $\mathfrak l\nmid(e)$.
The row has at most $H$ points.
Two hits of $\mathfrak l$ there are impossible by the norm
bound on the differences of the divided indices.
Each singleton has probability $1/\mathrm N\mathfrak l$.
The distance in total variation of this vector of flags from
independent Bernoulli flags is $O(H^2/(\mathrm N\mathfrak l)^2)$.
To see this, compare the probabilities of zero and one, and bound the
probability of two or more by the second factorial moment.
The vectors at distinct primes are independent.
Coupling to the independent model thus costs probability
$O_K(H^2\sum_{\mathrm N\mathfrak l>H_*^3}
(\mathrm N\mathfrak l)^{-2})=O_K(1/H_*)$.

For the second comparison decrease $V'$ to $\min(V',gR)$,
where $g\to\infty$ so slowly that $g=Q^{o(1)}$ and
$\rho g R=o(1)$.
This increases the expression to be bounded and costs at most
$1/g$ in the single-site mean by the second moment.
The first extra weight is already bounded by $R$.
The change caused by coupling in either estimate is
$O_K(BgR/H_*)=o(1)$.
In the independent model the centered terms of a fixed sum
are independent, with maximum $O_K(BgR/H)$ and sum of variances
$O_K(BgR\,\mathcal L_e(W)/H)$ by the first absolute moment bound.
There are at most $|\mathcal W_h|^2$ tests.
Bernstein's inequality and a union bound give an expected maximum
\[
 \ll_K \sqrt{\rho gR\,\mathcal L_e(W)}+\rho gR
\]
for the centered sums.
For instance, apply the exponential tail estimate with parameter
$2\log(2|\mathcal W_h|)+s$ and integrate in $s\ge0$.
The mean bias is at most $4\mathcal L_e(W)/g$.
Since $\E\mathcal L_e(W)\le1$, this suffices.
For the last line of \eqref{eq:r-conc} use independence across the
included top primes directly.
Each such prime hits the row at most once.
The corresponding bounds on the maximum and variance sum are
$O_K(BR_*/H)$ and $O_K(BR_*\,\mathcal L_e(W)/H)$, respectively.
Omission of $p$ costs $1/M$ in the mean.
This proves \eqref{eq:r-conc} by \eqref{eq:r-budget2}.

Make a record $\sigma$ of the upper word $A$ and the residues for
$W$ and all the selected cells.
This excludes the top prime residues as explicit data, though
the word may depend on them.
The number of possible records satisfies
\begin{equation}\label{eq:r-records}
 \log(2\#\{\sigma\})\ll_K
 \log(2|\mathcal W_m|)+ Z/H_*^{12}+H_*\log(2H_*).
\end{equation}
Indeed the initial divisor residues and prefix residues fit the last
term.
Each selected suffix prime has norm $O_K(Z/H_*^{12})$,
since at least five other slots have norms above $H_*^3$.
The sum of log norms up to this bound is $O_K(Z/H_*^{12})$.
All composite row labels, their starting residues and their marks
are thus available from the record.

Choose $\widetilde a_d$ in the lower dictionary multiplied by
$\lambda(d)$ to minimize $\mathcal L_d(WU_d|w-A|^2)$ on this row,
using fixed tie rules.
The value at $Y$, on average, is $o(1)$ by the second line of
\eqref{eq:r-two}.
Using $a_d$ as a competitor and \eqref{eq:r-rowerrors} gives
$\E\mathcal L_d(WU_d|\widetilde a_d-a_d|^2)=o(1)$.
The first and last comparisons of \eqref{eq:r-conc} replace $U_d$
by $\nu$ on this dictionary pair.
Consequently
\[
 \E\mathcal L_d(W\nu|\widetilde a_d-Y|^2)=o(1).
\]
For a given top prime $p$ and its starting residue choose
$\widetilde a_p$ in the signed lower dictionary to minimize
\[
 \mathcal L_p\big(W\,\E_{d\mid b,b'} k_d|w-\widetilde a_d|^2\big).
\]
Only the record, the prime and that residue are required.
Interchanging the two row averages shows that the value at $Y$
is $o(1)$ in expectation.
Testing at $a_p$ and applying \eqref{eq:r-rowerrors} bounds
$\E\mathcal L_p(W V'|\widetilde a_p-a_p|^2)$ by $o(1)$.
Use the one-sided and last comparisons of \eqref{eq:r-conc}
and return to $Y$ via \eqref{eq:r-rowerrors}.
This proves
\begin{equation}\label{eq:r-primefit}
 \E\mathcal L_p\big(W(1+\nu^{(-p)})
                |\widetilde a_p-Y|^2\big)=o(1).
\end{equation}
By averaging we can now fix a single suffix tuple $b'$ retaining
\eqref{eq:r-primefit} with the average over $b$.
This fixes the same $P$ and $\mathcal P_P$ for every prefix.

\subsection{One observation for all top primes}

For each $b$ condition the upper sample on a class $z\bmod L\mathcal O$
for which the conditional error in \eqref{eq:r-primefit} is
no larger than its mean for that prefix.
Fix this class deterministically for each prefix and call such points aligned starts.
Since $L$ is a power of two, the top prime ideals are all coprime
to $L$ for large $Q$.
Under this conditioning and conditional also on the residue portion
of the record, their residues remain independent and uniform.
We do not condition on the upper word.

For a hypothetical record $\sigma$ and a fixed $v\in\mathcal C$,
let $A^\sigma_p(v)$ be the prime row reconstruction at $v$ obtained
with starting representative congruent to $v$ modulo $p$.
The reconstruction uses this hypothetical residue even if the actual
row does not hit $v$.
Use zero if the input is undefined.
Thus $A^\sigma_p(v)$ is fixed before drawing the top residues.
Set $C^\sigma(v)=\E_p A^\sigma_p(v)$ and
\[
 B^\sigma=M^{-2}\sum_{p\ne p'}\E_{v\in\mathcal C}
     W k_p k_{p'}|A^\sigma_p(v)-A^\sigma_{p'}(v)|^2.
\]
Its expectation $B^\sigma_0$ over fresh top residues omits both
marks $k_p,k_{p'}$.
We show that $\E\max_\sigma |B^\sigma-B^\sigma_0|=o(1)$ under the
indicated conditioning.

Except on a set of probability $O_K(M\exp(-c_K H/R_*))$,
we have $\mathcal L_p(\nu^{(-p)})\le C_K$ for every $p$.
Indeed, for fixed $p$ and its residue, each other top prime meets
the row at most once, so the independent contributions are
$O_K(R_*/H)$ with total mean $O_K(1)$.
Bernstein and the union bound give the assertion.
The exceptional probability times $O_K(B Z^2)$ tends to zero,
since $\log Z\le R_*=Q^{o(1)}$ and $H\gg Q^2$.
On the good set $B^\sigma$ is bounded by $O_K(B)$ and is
$O_K(B/M)$-Lipschitz for Hamming distance on the full vector
of top residues.
Indeed every changed ordered pair is incident to a changed
prime, and each such prime contributes $O_K(B/M)$ at either
endpoint of the comparison.
Extend by the infimum of the values on the good set plus the
Lipschitz constant times distance, and clip to the same range.
For any record the expectation changes by $o(1)$ uniformly.
The bounded differences inequality applied to the extensions
and then a union bound give expected maximum deviation
\[
 O_K\left(B\sqrt{\log(2\#\{\sigma\})/M}\right)=o(1)
\]
by \eqref{eq:r-budget2} and \eqref{eq:r-records}.
The exceptional event is common to the records and on it the raw
values are $O_K(BZ^2)$.
This proves the required bound.

Use now the actual record $\sigma(y)$.
At a hit the hypothetical reconstruction equals the fitted word.
Comparison of both entries through $Y$ in
\eqref{eq:r-primefit} gives $\E B^{\sigma(y)}=o(1)$,
averaging also over the prefixes.
The preceding estimate transfers this to $B^{\sigma(y)}_0$.
The variance identity for the latter yields
\[
 \E\E_{v\in\mathcal C} W(v)
       |C^{\sigma(y)}(v)-A^{\sigma(y)}_p(v)|^2=o(1),
 \qquad W(v)=W_b(z+v).
\]
The mark $k_p$ may be inserted in this display.
For each fixed record the marked summands after the site average
are independent in $p$, bounded by $O_K(B)$ by the row length,
and their means are the unmarked values.
Hoeffding and the same record budget give a uniform error $o(1)$.
By \eqref{eq:r-primefit},
$\E\mathcal L_p(W|C^{\sigma(y)}-Y|^2)=o(1)$.

Define $C_b(S^v y)=C^{\sigma(y)}(v)$ on aligned starts of time
$T_bP J_{\rm up}$ and $v\in\mathcal C$, and use zero at other times.
The translates of the aligned starts by $\mathcal C$ partition
that time window since $\mathcal C$ represents $\mathcal O/L\mathcal O$.
Averaging over the translates restores the unconditional upper
law by stationarity.
Every aligned block has at most the record count plus one choices.
Use \eqref{eq:dilation-law} to remove the mark by $y=D_px$.
Since $W_b(pz)=W_b(z)$, $F(D_p x)=-F(x)$ and
$pT_b I_{\rm in}\subset T_bP J_{\rm up}$, this gives
\begin{equation}\label{eq:r-window}
 \E_{b,p}\int_{t\in T_b I_{\rm in}} W_b(z)|C_b(D_p x)+F(x)|^2
                      d\mathcal M(x)=o(1).
\end{equation}

\subsection{Removal of the prefix}

Write $d_1=d_0\eta_h\prod_{i\le hk}r_i$ and
$U_{\rm pre}=\prod_{i\le hk}U_{J_i,r_i}$ with the original independent
laws for $d_0$, $b$ and its generators.
Replacing $W_0$ by $G$ in $W_b$ in \eqref{eq:r-window} changes
the integral by $o(1)$ by \eqref{eq:r-initial} and disjointness
of the sets of primes.
The resulting weight is $\E_{d_0,r\mid b}K_{d_1}U_{\rm pre}$.
For each choice restrict time to $d_1 I$ and substitute $x=D_{d_1}y$.
The marks $U_{\rm pre}$ ignore the prime ideals of $d_1$ and $p$.
Thus
\[
 \E_{b,d_0,r,p}\int_{t\in I} U_{\rm pre}(z)
  |-\lambda(d_1)C_b(D_{d_1}D_p y)-F(y)|^2\,d\mathcal M(y)=o(1).
\]
Set $R_{\rm pre}(z)=\E_{b,r}U_{\rm pre}(z)$ and define
\[
 C_P(y)=\frac{\E_{b,d_0,r}
        [-\lambda(d_1)U_{\rm pre}(z)C_b(D_{d_1}y)]}{\max(1,R_{\rm pre}(z))}.
\]
This observation has absolute value at most one.
At $D_p y$ its weights are the same as at $y$, since
$U_{\rm pre}(pz)=U_{\rm pre}(z)$ and
$R_{\rm pre}(pz)=R_{\rm pre}(z)$ for every top prime.
Since $\|R_{\rm pre}-1\|_2=o(1)$ by \eqref{eq:r-marks},
Jensen's inequality, with any missing mass assigned to the
zero word, proves \eqref{eq:r-final}.

Finally, there are at most $H_*$ prefix tuples.
Indeed the number of cells per slot is
$O_K(n^{2D+2}\log X_i^*)$, so the product over prefix slots
is $\exp(O_K(hku))=Q^{o(1)}$ by \eqref{eq:r-budgets}.
All prefix residues needed for $U_{\rm pre}$ can be stored at cost
$O_K(H_*\log(2H_*))$ since every used prefix prime ideal has
norm $O_K(H_*)$.
For each tuple there are $O_K(H_*)$ choices of $d_1$, by its
balanced shape and norm $O_K(H_*)$.
The points $d_1 v$ for $v\in[0,P)^D\cap\mathcal O$ fit a cube
of side $O_K((ZH_b)^{1/D})$, hence meet $O_K(1)$ aligned blocks
of side $L$ at the point $D_{d_1}y$.
The offset costs $O_K(\log(2ZH_*))$.
The identities under these maps justify using all the lists on a
common conull set.
In the next display $|\mathcal W_m|$ denotes the maximum of the final
list sizes over the prefix choices with the selected suffix. All size
bounds above were uniform over these prefixes.
The total logarithmic word count is therefore at most a constant
times
\[
 H_*^2\left(\log(2|\mathcal W_m|)+Z/H_*^{12}
       +H_*\log(2H_*)+\log(2ZH_*)\right)
   =o(Z/\log Z)
\]
by \eqref{eq:r-budget2}.
This proves Proposition \ref{prop:recovery}.
\hfill$\square$

\section{From ordinary local uniformity to ordinary correlations}
\label{sec:weighted}

Fix an integral basis and write $Q_h=\{0,\ldots,h-1\}^D$ in its coordinates.
Use the ordinary law and the recovery proposition of Section~\ref{sec:recovery}, writing $\lambda_K$ for its $\lambda$ away from zero.
For $s\ge2$ let $\|f\|_{U^s(B)}^{2^s}$ be the average of
$\prod_{\omega\in\{0,1\}^s}\mathcal C^{|\omega|} f(x+\omega\cdot u)$
over all additive cubes with vertices in $B$, where $\mathcal C$ denotes conjugation.
For an integral parallelepiped this is equivalently the group norm of a zero extension in a sufficiently large torus, divided by the group norm of its indicator.
With ordinary absolute values at the archimedean places, the analytic hypothesis at order $s$ is
\begin{equation}\label{eq:regular-local}
 \lim_{h\to\infty}\limsup_{X\to\infty}
 \frac1{X^D}
 \sum_{\substack{n\in\mathcal O\\ X/L\le |n_v|\le LX\ \text{for all }v}}
 \big\|i\mapsto\lambda_K(n+i)\big\|_{U^s(Q_h)}=0
 \qquad\text{for each fixed }L>1 .
\end{equation}
The value at zero can be set to zero. The order of the limits matters in this formulation.

\begin{theorem}\label{thm:local-chowla}
Assume \eqref{eq:regular-local} at a single order $s\ge2$.
Let $1\le k\le s+1$, and let $a_j,b_j\in\mathcal O$ satisfy
$a_j\ne 0$ and $a_ib_j-a_jb_i\ne0$ for distinct indices.
For any bounded Jordan measurable $\Omega\subset V$ and any periodic function $c$ on $\mathcal O$ one has
\[
 \lim_{X\to\infty}X^{-D}
 \sum_{n\in\mathcal O\cap X\Omega} c(n)
       \prod_{j=1}^k\lambda_K(a_j n+b_j)=0.
\]
Any of the displayed factors may be replaced by $\mu_K$, and arbitrary fixed additional squarefree indicators of nonconstant integral affine forms may be inserted.
Conversely the unweighted conclusions for all orders of distinct integral shifts of $\lambda_K$ imply \eqref{eq:regular-local} for all $s$.
\end{theorem}

We give a proof of the weighted step and the prime replacement.
The scheme of the weighted step, including the choice of two bands, the entropy minimization and the Hilbert space subtraction, comes from \cite[Part II]{V}.
The geometry of prime sublattices matters at several points.
In particular a residue class on an upper box pulls back to a generally tilted set, and the indices of two different prime sublattices need not be coprime integers.

\subsection{Tests on prime sublattices}

A wave on a box is a restriction of
\[
 i\longmapsto {\bf1}_{E}(i)\,F(g(i)\Gamma)
\]
where $E$ is an intersection of a bounded number of real affine half-spaces (strict or weak), $g:\Z^D\to G$ is polynomial in a rational filtration of degree $\le s-1$, and $F$ is Lipschitz and $1$-bounded on $G/\Gamma$.
We allow an arbitrary constant phase. We work with fixed finite lists of filtered nilmanifolds as in \cite[Appendix A]{Kai}, with connected simply connected nilpotent groups and fixed Lipschitz bounds. The cutoffs, bounds and lists can be enlarged finitely many times independently of the lengths.
A word has cost at most $A$ if it belongs to $A$ times the closed convex hull of these waves and zero. Products of words of costs $A,B$ have cost at most $AB$ on the enlarged list obtained by taking products and intersecting the cutoffs. Affine integral reparametrization preserves the class.

We record three facts about these tests.
\begin{enumerate}
\item For $|f|\le1$ on $Q_h$, correlation at any fixed positive threshold with a wave implies $\|f\|_{U^s(Q_h)}\gg1$. Conversely a lower bound on this norm gives correlation bounded away from zero with a wave of bounded complexity. Constants in the first implication may depend on the initial class, and in the second only on $s,D$ and the lower bound.
For the uncut direct estimate use the corner argument in the proof of
\eqref{eq:ar-direct}, with $v$ the zero extension of $f$ and no
multiplier. The first use of Gowers--Cauchy--Schwarz there gives
\[
 |\E_{Q_h} f(i)\overline{F(g(i)\Gamma)}|
       \ll \varepsilon + C_\varepsilon\|f\|_{U^s(Q_h)}
\]
directly. No Fourier expansion of the rectangular cutoff is needed
because the extension already vanishes outside the box. This argument
uses no analytic input on primes. The inverse is Lemma~\ref{lem:boxinverse},
also cf.\ \cite[Appendix A]{Kai}. For the direct estimate with the cutoff, approximate the half-space intersection on $Q_h/h$ in normalized $\ell^1$ by a union of grid boxes of mesh $\theta$, at error $O(\theta+h^{-1})$ for fixed face count. This follows by counting grid boxes meeting each hyperplane, solving for the coordinate with largest normal component. Replace the grid cutoffs by continuous ramps, then by bounded trigonometric sums on a larger fixed torus. Their frequencies add circle factors of degree one. Taking the errors successively smaller than the threshold proves the assertion. In particular the inverse implication can always supply an uncut wave.
\item At lengths $h=H^{1+o(1)}$ there are supremum norm nets of size $H^{O(1)}$ and accuracy $o(1)$. Indeed the bounded Lipschitz balls have finite nets by compactness, with accuracy decreasing slowly enough for their size to be $\le H$. In the multivariate Taylor expansion one reduces the coefficient of each multi-index $\alpha$ in increasing total degree by right multiplication by a lattice polynomial $\gamma^{\binom{i}{\alpha}}$ with $\gamma\in\Gamma\cap G_{|\alpha|}$. Evaluation at multi-indices of degree $\le|\alpha|$ shows that the earlier coefficients are unchanged. The reduced coefficients lie in fixed compact sets. In Mal'cev coordinates the derivatives with respect to them are polynomially bounded in $h$ by nilpotence and the right-invariant metric, so a mesh $h^{-C}$ suffices. Half-spaces cut out only polynomially many subsets of $Q_h$: the possible signs are the faces of the arrangement of the $h^D$ hyperplanes in the $(D+1)$-dimensional space of coefficients. This also treats strict inequalities.
\item Let $M_a$ denote multiplication by $a$ in the fixed coordinates. For $a\in P U$ one has $\|M_a\|\ll P$, $\|M_a^{-1}\|\ll P^{-1}$ and $\mathrm N(a)\asymp P^D$. The same statements hold for products of two such elements with the product scale. For every translate of $(a)$ the number of points in $Q_h$ is $O((1+h/P)^D)$, by applying the inverse matrix. Representatives for $\mathcal O/(a)$ can be chosen of size $O(P)$ by reduction in the fundamental parallelepiped. The constants here are uniform for all smaller boxes around $1$ in $U$.
\end{enumerate}

\begin{lemma}\label{lem:wt-approx}
Suppose $P\to\infty$, $P=H^{o(1)}$, $N=PH$ is integral, and $\pi$ range over prime elements of $P U$ with distinct ideals.
Let $w_\pi\ge0$ have sum one and maximum $o(1)$.
Write $C=\sum_\pi w_\pi C_\pi$ on $Q_N$.
On each residue class $x=b+M_\pi i$, suppose $C_\pi(x)$ has cost one as a function of $i$ on the valid set, allowing zero extension by the parallelepiped cutoff.
Then for every fixed $\epsilon>0$ there is an uncut wave of enlarged fixed complexity, bounded by one, within normalized $\ell^2$ distance $\epsilon$ of $C$ on $Q_N$.
\end{lemma}

\begin{proof}
Suppose $|f|\le1$ and $|\E_{Q_N} f\overline C|\ge \delta>0$.
A positive weight of the primes have a positive fraction of their classes on which the pairing with $C_\pi$ has modulus $\gg_\delta H^D$ in counting measure. This follows from the third fact above, since the number of classes is $\asymp P^D$ and no class contributes more than $O(H^D)$. With the indicated choice of $b$, the valid $i$ lie in a box of side $O(H)$. After extension by zero to such a box the first fact and convexity give a uniform positive lower bound on the $U^s$ norm of the restricted $f$.

Choose $T=J^s$ distinct good primes for a fixed large $J$. Choose an integer $L\in[10N,11N]$ divisible by the product of their absolute norms, possible since the product is $H^{o(1)}$. Put $G=\mathcal O/L\mathcal O$, $G_\pi=\pi G$. Extend $f$ by zero in $G$. For subgroups $H_i\le G$ write
\[
 B(H_1,\ldots,H_s)
   =\E_{x\in G,\,h_i\in H_i}
       \prod_{\omega}\mathcal C^{|\omega|} f(x+\omega\cdot h).
\]
Then $B(G_\pi,\ldots,G_\pi)\gg_\delta 1$ for each chosen prime.
Indeed the average splits into nonnegative coset cube averages. On a good coset the supported cubes correspond exactly to the integral cubes in the $i$ variables. Each square-face identity in $Q_N$ lifts modulo $L$, and applying $M_\pi^{-1}$ to the differences gives the equivalence. Each coset has size $L^D/\mathrm N(\pi)\asymp H^D$, so the normalizing factors differ by bounded ratios.

For completeness,
\[
 \frac1T\sum_\pi B(G_\pi,\ldots,G_\pi)
       \le \|f\|_{U^s(G)}^{2^s}+s/J .
\]
With other increments fixed the average in $x$ and one increment in $H$ is $\|\mathsf P_H g\|_2^2$ for a bounded iterated difference $g$, where $\mathsf P_H$ averages translates by $H$. Shrinking $H$ increases this quantity. For any $J$ subgroups with pairwise sum $G$, the projections $\mathsf P_H-\mathsf P_G$ have mutually orthogonal ranges. Thus averaging that direction over the $J$ choices costs at most $1/J$ above the full-group average. Split the $T$ primes into batches of $J$ and shrink all but the first direction in a batch to the common intersection before applying this bound. The intersections belonging to different batches again have pairwise sum $G$ by the Chinese remainder theorem for the products of disjoint prime ideals. Repeat for each remaining direction. This proves the inequality without any condition on the rational primes below the ideals.

Taking $J$ sufficiently large and lifting the supported cubes gives $\|f\|_{U^s(Q_N)}\gg_\delta1$, hence correlation with a bounded-complexity wave. To obtain the approximation, start with $C'=0$ and put $R=C-C'$. If $\|R\|_2^2>\epsilon^2$, one of the real pairings against $C$ and $-C'$ exceeds $\epsilon^2/2$. In the first case use the detection just proved on $R/2$ and choose the phase. In the second use $-C'$ itself. In either case there is a $1$-bounded wave $V_0$ with real pairing at least $\eta>0$ depending only on the original bounds and $\epsilon$. Project $C'+\eta V_0$ pointwise onto the unit disk. The error squared drops by at least $\eta^2$. The approximant is a nilsequence by products and Lipschitz composition, since the inverse step can use an uncut wave. At most $\lceil\eta^{-2}\rceil$ updates are needed.
\end{proof}

\subsection{One weighted change of length}

For a scalar $B>0$ and $r>0$ put
\[
 I(B,r)=\{t\in V^\times:2^{-r}B\le |t_v|\le2^r B\ \text{at every archimedean place}\}.
\]
Its multiplicative Haar mass depends only on $r$ with the field and normalization fixed.
Use $\mathcal M$ for the ordinary law, $K_a(z)=\mathrm N(a){\bf1}_{a\mid z}$, and write $X_i$ for the sign coordinate. For powers of two $H$ put
$W(z)=|\mathcal P_H|^{-1}\sum_{a\in\mathcal P_H}K_a(z)$,
where $\mathcal P_H$ consists of prime elements of $HU$ as in Proposition~\ref{prop:recovery}.

\begin{proposition}\label{prop:weighted}
Assume \eqref{eq:regular-local}. For any fixed class of waves of degree $\le s-1$ and every fixed $r>0$, uniformly in the ordinary law and $B>0$,
\[
 \int_{I(B,r)}
 \sup_w\left|\E_{i\in Q_H} W(z+i)X_i\,\overline{w(i)}\right|\,d\mathcal M=o(1)
 \qquad(H\to\infty).
\]
\end{proposition}

\begin{proof}
Use inner products $\langle A,C\rangle_W=\int A\overline C W\,d\mathcal M$, omitting the subscript when $W=1$. A test at length $h$ has cost $A_0$ if its words on aligned boxes have cost $A_0$ almost surely. The starts are the points with $z\equiv0\bmod h\mathcal O$, and the orbit points on such a box are $S^i y$, $i\in Q_h$. Every point has a unique such representation. In a time window the law is the average of the translates of the start law, with the latter normalized to the same mass as the window. Let $b_W(B,h,r)$ denote the supremum of $\Re\langle X_0,A\rangle_W$ over cost-one tests supported on $I(B,r)$. It equals the integral on starts of the maximal weighted box pairing. Standard measurable selection here only uses a countable dense list and a choice within a prescribed tolerance. A sliding box meets at most $2^D$ aligned boxes. Cutting the wave to each intersection and averaging offsets bounds the sliding integral by $2^D b_W(B,h,r)$. Conversely, for each start, tile with boxes displaced by a uniformly random offset in $Q_h$. At most $2^D$ such boxes meet the given box. Integrating over starts and offsets gives the reverse inequality with the same factor, by stationarity and the possibility of rectangular cutoffs. In each direction the receiving class may use up to $2D$ additional half-spaces. Such an enlargement is fixed before applying the corresponding estimate.

For the unweighted quantity, for every fixed list and $r$,
\begin{equation}\label{eq:wt-unweighted}
 \sup_{\mathcal M,B} b_1(B,h,r)=o(1)\qquad(h\to\infty).
\end{equation}
For each fixed $h,B$ the sliding integrand depends only on the finite sign word, and the window boundary is null. In the defining limit for the ordinary law, the harmonic mass at a site on this window is $O_r((BX)^{-D})$ when the original scale is $X$. The direct estimate for waves and \eqref{eq:regular-local} at scale $BX\to\infty$ therefore give a bound independent of $B$ and the subsequence. This proves \eqref{eq:wt-unweighted} by the reverse comparison.

Suppose $b_W(B,H,r)\ge\delta>0$ along a sequence. Constants below may depend on $K,U,r$.
Choose a small positive $\eta$ later, and a convex box $U_\eta$ near $1$ such that the absolute values of each component lie between $2^{-\eta}$ and $2^\eta$, with $\eta<1/4$. It can be taken inside a fixed small neighborhood with no distinct associates. For
\[
 \ell=\lfloor(\log H)^{1/5}\rfloor,\quad H'=2^\ell H,\quad B'=2^\ell B,\qquad
 (\log H)^{3/10}\le k\le(\log H)^{1/2}
\]
take $j=k,k-\ell$. Let $\mathcal A_j$ be the prime elements in $2^j U_\eta$ and put
\[
 V_j=\sum_{\pi\in\mathcal A_j}\frac1{\mathrm N(\pi)},\qquad
 w_\pi=\frac1{\mathrm N(\pi)V_j},\qquad
 \nu_j=\sum_{\pi\in\mathcal A_j}w_\pi K_\pi,\qquad
 U_j C=-\sum_{\pi\in\mathcal A_j} w_\pi C\circ D_\pi .
\]
Here $\nu_j$ is local notation for the auxiliary bands only. The prime element theorem gives $V_j\asymp_\eta1/j$, $w_\pi\asymp_\eta |\mathcal A_j|^{-1}$ and $\sum_k V_k\to\infty$.
All distinct bands have disjoint prime ideals by their separated absolute norms.
Their cardinalities exceed any fixed power of $\log H$, and $\mathrm N(\pi)=H^{o(1)}$. The prime ideals used by $W$ are disjoint from these bands. Put $P=2^k$, $N=PH$.
An upper test at $(PB,N)$ pulls back by $D_\pi$, $\pi\in\mathcal A_j$, to a test at $(B,H)$ for $j=k$ and $(B',H')$ for $j=k-\ell$, with support width increased by at most $\eta$ and cost multiplied by at most a fixed $c_0$. Indeed the image of a lower box meets $O(1)$ upper boxes, with preimages cut out by a bounded number of affine inequalities. This assertion and its cost bound are uniform in small $\eta$.

\medskip\noindent\textit{Removing auxiliary weights.}
For a dyadic $h=H^{1+o(1)}$ and any cost-one test $D_0$ at that length on a window of bounded width,
\begin{equation}\label{eq:wt-remove}
  \int (W-1)G_0D_0\,d\mathcal M=o(1)
   \qquad (G_0=1,\nu_j,\nu_i\nu_j,\ i\ne j).
\end{equation}
Indeed, conditional on the auxiliary residues at a start, all the residues at the primes of $W$ are independent uniform by the Chinese remainder theorem, since the start modulus is a power of two. For a deterministic wave $w$ the variables
\[
  \E_{x\in Q_h}(K_a(z+x)-1)G_0(z+x)w(x),\qquad a\in\mathcal P_H,
\]
are centered, independent and bounded by $O((1+H/h)^D\|G_0\|_\infty)=H^{o(1)}$.
Hoeffding at tolerance $1/\log H$ beats the polynomial net. The expected average of $(W+1)G_0$ on the box is two, so the mesh error is $o(1)$. This proves \eqref{eq:wt-remove} even for tests chosen after observing all residues.

One also has
\[
 \int W(\nu_j-1)D_0\,d\mathcal M=o(1),\qquad
 \int W(\nu_i\nu_j-1)D_0\,d\mathcal M=o(1)\quad(i\ne j).
\]
Remove $W$ as above. For fixed waves, the remaining centered box averages have oscillation $O(w_\pi)$ when a single residue at $\pi$ is changed. Indeed both $\E_x K_\pi(z+x)$ and $\E_x K_\pi(z+x)K_{\pi'}(z+x)$ for different primes are uniformly bounded by the lattice count, since the product scale is $H^{o(1)}$. The bounded differences inequality now beats the net, and the same deterministic counts control the mesh error.

Consequently one may select a single $k$ so that on both lower levels, at either $j=k,k-\ell$,
\begin{equation}\label{eq:wt-gram}
 |\langle X_0(\nu_j-1),D_0\rangle_W|=o(1)
\end{equation}
uniformly for all tests of fixed bounded cost in any prescribed finite enlarged list on windows of width at most $r+4$ about the respective centers.
For one level and one family $j=k$ or $j=k-\ell$, take near maximizers $D_j$ of cost one, with suprema $e_j$. The weighted Gram matrix of $\sqrt{V_j}(\nu_j-1)D_j$ has bounded diagonal by $\int(\nu_j-1)^2\,dz\le1/V_j$ and independence from $W$. Off-diagonal entries are $o(1)\sqrt{V_iV_j}$ by the preceding bounds on product tests.
Thus $\sum_k V_j e_j^2\ll 1+o(1)\sum_k V_j$ by the operator norm bound and the bounded weighted mass of the window. Summing for the four choices proves the selection since $V_k\asymp_\eta V_{k-\ell}$. For each upper test $C$ at $(PB,N)$ of fixed cost on a window of width at most $r+2$,
\begin{equation}\label{eq:wt-compare}
 \langle X_0,U_k C\rangle_W-\langle X_0,U_{k-\ell} C\rangle_W=o(1).
\end{equation}
Indeed the two pairings with $X_0$ replaced respectively by $X_0\nu_{k-\ell}$ and $X_0\nu_k$ both equal $\langle X_0\nu_k\nu_{k-\ell},C\rangle_W$ by \eqref{eq:dilation-law}. Here $\lambda_K(\pi)=-1$ and $W(\pi z)=W(z)$.

\medskip\noindent\textit{Upper box conditioning.}
Let $A$ be a test of fixed cost $A_0\ge1$ at $(B,H)$ supported in $I(B,r_0)$ with $r\le r_0\le r+1$, and let $\pi$ range over $\mathcal A_k$. Write
\[
 B_\pi=-K_\pi\cdot (A\circ D_\pi^{-1}),\qquad B_*=\sum_\pi w_\pi B_\pi,\qquad v=\|U_k A\|_2 .
\]
The inverse is used only on its slice. The dilation identities give
\begin{equation}\label{eq:wt-slice}
 \langle A,U_k C\rangle=\langle B_*,C\rangle,\qquad
 \langle B_\pi,B_{\pi'}\rangle
     =\langle A\circ D_{\pi'},A\circ D_\pi\rangle\quad(\pi\ne\pi').
\end{equation}
The second follows by substitution of $D_{\pi\pi'}$. Furthermore
\[
 \langle X_0,U_k A\rangle_W=\langle X_0\nu_k,A\rangle_W,\qquad
 \|U_k A\|_{2,W}^2=v^2+o(1).
\]
For the latter identity use \eqref{eq:wt-remove} on the square at length $H/P$, since the image of a box meets a bounded number of $H$-boxes. If $\Re\langle X_0,A\rangle_W\ge\delta/2$, then by \eqref{eq:wt-gram} and Cauchy--Schwarz,
\begin{equation}\label{eq:wt-v}
 v^2\ge c_1\delta^2
\end{equation}
for all sufficiently large $H$, with $c_1>0$ independent of the test cost and of small $\eta$.

We next construct an upper word $C$ supported on $I(PB,r_0+\eta)$, determined on starts by a finite label $\omega$. It will have the form in Lemma~\ref{lem:wt-approx} with row costs at most $c_0 A_0$ after increasing the fixed $c_0$ if needed. We claim
\begin{align}
 \|C\|_2^2&=v^2+o(1),&
 \langle B_*,C\rangle&=\|C\|_2^2+o(1),\label{eq:wt-cond}\\
 \int(\nu_k-1)E_0\,d\mathcal M&=o(1)\|E_0\|_\infty
 \label{eq:wt-label}
\end{align}
for every word $E_0$ supported on the upper window and determined there by $\omega$ and relative position.

To see this, round $A$ uniformly to accuracy $o(1)$ with cost unchanged and with a dictionary on aligned lower boxes of logarithmic size $O((\log H)^4)$. Sample $O_{A_0}((\log H)^3)$ waves or zeros from the convex mixture for $A/A_0$ so that the error is at most $1/\log H$ simultaneously at the $H^D$ sites by Hoeffding, and use the nets above. The change in $v^2$ is $o(1)$ and the pairing with any uniformly bounded word against $B_*$ changes by $o(1)$ since $|B_*|\le A_0\nu_k$. The rounded words can be chosen measurably, preserving support.

On the normalized upper start law let $b_\pi$ be the chosen representative of $-z\bmod\pi$ and let $Y_\pi$ consist of $b_\pi$ and the row
\[
 a_\pi(i)=-A(S^iD_\pi^{-1}S^{b_\pi}y),
 \qquad i\in M_\pi^{-1}(Q_N-b_\pi)\cap\Z^D.
\]
In particular $B_\pi(S^x y)$ equals $\mathrm N(\pi)a_\pi(i)$ if $x=b_\pi+M_\pi i$ and vanishes off that class.
Each row lies in a box of side $O(H)$, so the full label is specified by its residue, a lower offset and boundedly many lower dictionary words. Its entropy is at most $D_0=(\log H)^5$ for large $H$. The $b_\pi$ are independent uniforms on the start law because $N$ is a power of two.

Put $m=|\mathcal A_k|$, $J=\lfloor\sqrt m\rfloor$. Choose a deterministic subset $S$ minimizing
\[
 \sum_\pi w_\pi \operatorname{Ent}(Y_\pi\mid Y_S)+D_0|S|/J,\qquad \omega=Y_S .
\]
Comparison with the empty set gives $|S|\le J$. The joint residue entropy can drop by at most $\operatorname{Ent}(\omega)\le JD_0$, hence the weighted sum of expected marginal relative entropies from the uniform residue laws is $O(JD_0/m)=o(1)$ by subadditivity and $w_\pi\ll1/m$.
Comparison with $S\cup\{\pi'\}$ gives
$\sum_\pi w_\pi I(Y_\pi;Y_{\pi'}\mid\omega)\le D_0/J=o(1)$
for each $\pi'$.

Condition on $\omega$, omit $S$, and sample all remaining labels independently with uniform residues and their actual conditional row kernels given $\omega,b_\pi$, putting zero on null fibers. Pinsker's inequality and the preceding two estimates show that the weighted mean changes in total variation for single labels and for pairs of distinct labels are $o(1)$, averaged over $\omega$. For pairs first replace by the product of the two conditional marginals, then uniformize their residues. The weight omitted is $O(J/m)$. These comparisons remain valid with $o(1)$ error for the normalized block pairings containing one or two distinct row multipliers $K_\pi$, since for arbitrary residues $\E_{Q_N}K_\pi$ and $\E_{Q_N}K_\pi K_{\pi'}$ are bounded by the lattice count. This last bound uses $P^2=o(N)$.

Define $C$ to be the conditional mean of $B_*$ in this experiment on the actual labeled box. It is a sum of row means with weights $w_\pi$, the row in class $x=b+M_\pi i$ being $\E[a_\pi(i)\mid\omega,b_\pi=b]$ for a retained prime. The factor $\mathrm N(\pi)$ cancels the probability of the residue. Convexity and cutting to the boundedly many lower boxes give the asserted row cost. The single-label comparison yields \eqref{eq:wt-label} and the second equality of \eqref{eq:wt-cond}. By conditional independence the off-diagonal sum of pairings in the experiment equals $\|C\|_2^2+O(A_0^2/m)$, after restoring the window mass. The actual off-diagonal sum is $v^2+O(A_0^2/m)$ by \eqref{eq:wt-slice}, since each omitted diagonal of the pullbacks has squared norm $O(A_0^2)$ before weighting. The pair comparison proves the first equality of \eqref{eq:wt-cond}.

\medskip\noindent\textit{Subtraction.}
For any fixed $\epsilon>0$, apply Lemma~\ref{lem:wt-approx} to $C/(c_0 A_0)$ at accuracy $\epsilon/(c_0 A_0)$ and rescale. This supplies a test $C'$ of cost $\le c_0 A_0$ on the upper boxes with normalized $\ell^2$ error $\le\epsilon$ on each box. Choose it as a function of the finite label, and use zero off the window. By \eqref{eq:wt-label} the integrals of $|C-C'|^2$ and $|C'|^2$ against $\nu_k\,d\mathcal M$ differ from their unweighted counterparts by $o(1)$. Using $|B_*|\le A_0\nu_k$, \eqref{eq:wt-slice}, \eqref{eq:wt-cond} and Jensen, we get
\[
 2\Re\langle A,U_k C'\rangle-\|U_k C'\|_2^2
 \ \ge\ v^2-O_{A_0}(\epsilon)-o(1).
\]
Indeed the first pairing differs from $\langle B_*,C\rangle$ by $O_{A_0}(\epsilon)+o(1)$ and $\|U_k C'\|_2^2\le\int\nu_k|C'|^2\,d\mathcal M$.

At the longer lower length $H'$ all tests $D_1$ of fixed cost on $I(B',r+3)$ satisfy $\langle X_0,D_1\rangle_W=o(1)$. Substitute $D_a$, $a\in\mathcal P_H$, to write this pairing as the negative average of $\langle X_0,D_1\circ D_a\rangle$. Each pullback has bounded cost at length $2^\ell$ on a bounded-width window about $B'/H$, so \eqref{eq:wt-unweighted} applies. Thus \eqref{eq:wt-compare} gives $\langle X_0,U_k C'\rangle_W=o(1)$.

Start with a cost-one $A$ of real weighted pairing $\ge 3\delta/4$. Replace $A$ by $A-U_k C'$ repeatedly. The initial squared norm is at most the mass $m_r$ of the window, while each step decreases it by at least $c_1\delta^2/2$ by \eqref{eq:wt-v} once the errors are small. To specify the order of choices, take $n_0>2m_r/(c_1\delta^2)$ integral and $\eta<1/(4n_0)$. The support width grows by at most $2\eta$ and the cost by a factor at most $1+c_0^2$ per step. Take $\epsilon$ small enough for these finitely many costs. Generate the finite list of enlarged wave classes for $n_0$ steps by the approximation lemma, products, cuts and restrictions before selecting $k$ in \eqref{eq:wt-gram}. All estimates are now uniform for these steps, and the weighted real pairing stays above $\delta/2$ for large $H$. This would give negative squared norm, proving the proposition.
\end{proof}

\subsection{Prime replacement and the final cutoffs}

We use the following consequence of the number-field linear forms theorem. Write $\Lambda_K(a)$ for the von Mangoldt function of the ideal $(a)$, $\rho=\operatorname*{res}_{z=1}\zeta_K(z)$, and for $w\ge2$ put
\[
 W_w=\prod_{\substack{p\le w\\p\ {\rm rational\ prime}}}p,\qquad
 C_w(a)=
 \frac{|\mathcal O/W_w\mathcal O|}{|(\mathcal O/W_w\mathcal O)^\times|}
 {\bf1}_{a\bmod W_w\in(\mathcal O/W_w\mathcal O)^\times}.
\]
For every fixed $m\ge2$,
\begin{equation}\label{eq:wt-prime}
 \lim_{w\to\infty}\limsup_{P\to\infty}
 \|\rho\Lambda_K-C_w\|_{U^m(PU\cap\mathcal O)}=0 .
\end{equation}
Here and below $U$ is the fixed box used in the recovery proposition.
Indeed $C_w=\rho\mathcal C_w$ by the Chinese remainder theorem.
Apply Lemma~\ref{lem:prime-model} with $B=U$, first letting $P$ tend
to infinity with $w$ fixed. That lemma uses only the linear forms
theorem and elementary counting, independently of $(\mathrm H_K)$.

\begin{proof}[Proof of Theorem~\ref{thm:local-chowla}]
We first work with integral shifts $h_1,\ldots,h_k$, in any ordinary law. We claim that for every compactly supported continuous $a$ on $V^\times$ and every additive character $\chi$ of $\mathcal O/d\mathcal O$, $d$ a positive integer,
\begin{equation}\label{eq:wt-goal}
 \int a(t)\chi(z)\prod_{j=1}^k X_{h_j}\,d\mathcal M=0 .
\end{equation}
A common translation of the shifts changes the character by a fixed phase, so take $h_1=0$.
Choose $r$ with $U\operatorname{supp}a$ in $I(1,r)$.
Apply Proposition~\ref{prop:recovery} on a fixed compact window containing both $\operatorname{supp}a$ and all $u^{-1} I(1,r)$ for $u\in U$. Use its sequence of $P$ and observations $C_P$. Write $\nu_P=\E_{\pi\in\mathcal P_P} K_\pi$ for the weight in Proposition~\ref{prop:weighted} at length $P$ (independently of the auxiliary band notation above).

First we show
\begin{equation}\label{eq:wt-word}
 \int_{I(P,r)} \big\|i\mapsto C_P(S^i y)\big\|_{U^s(Q_P)}\,d\mathcal M(y)=o(1).
\end{equation}
By the sign rule for the exterior means $F_i$ and the dilation formula, recovery gives
\[
 \int_{I(P,r)}\E_{i\in Q_P}
 \nu_P(z+i)|C_P(S^i y)+F_i(y)|^2\,d\mathcal M(y)=o(1).
\]
Indeed the assertion at $i=0$ follows after averaging the slice identity over $\pi$ and the other sites follow by stationarity. Lemma~\ref{lem:exterior} and conditional Jensen show that the bound in Proposition~\ref{prop:weighted} holds also for $F_i$ in place of $X_i$, since the weight and time are measurable in the conditioning field. By Cauchy--Schwarz the same bound therefore holds for $C_P(S^i y)$.

For a deterministic array $A(\pi,i)$ bounded by one, the variables $\E_{i\in Q_P}(K_\pi(z+i)-1)A(\pi,i)$ are independent, centered and uniformly bounded under Haar residues. The last assertion uses the lattice count above with $h=P$. For any deterministic list of such arrays with logarithmic cardinality $o(|\mathcal P_P|)$, Hoeffding and a union bound give
\begin{equation}\label{eq:wt-delete}
 \int \max_A\left|
   \E_{\pi\in\mathcal P_P}\E_{i\in Q_P}
      (K_\pi(z+i)-1)A(\pi,i)\right|\,dz=o(1).
\end{equation}
The list may depend on time since the marginal residue law given time is Haar. For each dictionary word choose a wave within $1/P$ of its maximal unweighted correlation. Apply \eqref{eq:wt-delete} to the products of each word and its conjugated wave, constant in $\pi$. This removes the weight from the upper test. The inverse implication for waves now gives \eqref{eq:wt-word}, since the weighted estimate holds for every fixed enlarged list.

By Lemma~\ref{lem:exterior}, replace the signs in \eqref{eq:wt-goal} by $F_{h_j}$. By stationarity, telescoping and recovery they can in turn be replaced, with integrated error $o(1)$, by $C_P(D_\pi S^{h_j}y)$ averaged using one common prime $\pi$. Changing variables shows that the left side of \eqref{eq:wt-goal} is
\[
 \int_{I(P,r)} \E_{\pi\in\mathcal P_P}
 K_\pi(z)a(t/\pi)\chi(\pi^{-1}z)
 \prod_{j=1}^k C_P(S^{\pi h_j} y)\,d\mathcal M(y)+o(1).
\]
The inverse in the character is taken modulo $d$, possible for all large $P$.
Insert the common shift $S^i$, $i\in Q_P$, by stationarity. At fixed time the array accompanying $K_\pi(z+i)$ is specified by $z\bmod d$ and $O_{U,h_1,\ldots,h_k}(1)$ sliding dictionary words covering all $i+\pi h_j$. Thus \eqref{eq:wt-delete} removes $K_\pi(z+i)$ at cost $o(1)$. Split the primes into unit classes modulo $d$. The character of $z+i$ in each class factors into a constant in $i$ and a linear twist of the word at $h_1=0$.

We justify cancellation of the remaining average.
For $k=1$ simply bound the absolute mean of the twisted word by a constant times its $U^s(Q_P)$ norm, using a zero extension to a torus of comparable side and monotonicity.
Suppose $k\ge2$. Averages over $\mathcal P_P$ can be replaced by a bounded scalar times $P^{-D}\sum_{\pi\in PU\cap\mathcal O}\rho\Lambda_K(\pi)$ applied to the same summand extended to integral $\pi$ in that box. Indeed $\log\mathrm N(\pi)=D\log P+O(1)$, $|\mathcal P_P|\asymp P^D/\log P$, and proper prime powers have total weight $o(P^D)$. For the latter, there is at most one generator in $PU$ for each ideal, and an ideal of the form $\mathfrak p^j$, $j\ge2$, has $\mathrm N\mathfrak p\ll P^{D/2}$ and $j\ll\log P$.

Take a rational prime $q$ between $cP$ and $2cP$ for a sufficiently large fixed $c$, and set $G=\mathcal O/q\mathcal O$. Use zero extensions of the prime weight from $PU$ and of the first word from $Q_P$. The other words can be specified on $G$ by their values at the required sites, since all these sites fit in an injectively embedded box by the choice of $c$. The conversion to the normalized mean on $G^2$ costs a bounded factor. For all large $q$, multiplication by each nonzero $h_i-h_j$ is invertible on $G$, as $q$ does not divide its norm. Thus any two forms among
\[
 \pi,\quad i+h_1\pi,\ \ldots,\ i+h_k\pi
\]
map $G^2$ bijectively to $G^2$. For any list of $m+1$ such forms the mean of a product of functions of the forms is bounded in modulus by the $U^m(G)$ norm of a distinguished function when all the others are bounded by one. To see this, average translations along the kernel of the first unwanted form, then apply Cauchy--Schwarz in the original variables and difference the two translates. Repeat for each unwanted form keeping earlier differences as parameters. Each kernel maps bijectively onto $G$ under the distinguished form, yielding independent uniform increments. No field hypothesis on $G$ is used.

Apply this estimate first with $\pi$ distinguished. Uniformly for $t/P\in I(1,r)$, the factors $a(t/\pi)$ on $PU$ are approximable to any fixed precision by bounded finite sums of phases linear in the coordinates of $\pi/P$, by compactness and trigonometric approximation on a larger torus. The residue cutoff has an exact finite Fourier expansion. These approximations cost $O(\text{precision})$ in the limiting normalized average for both prime and model weights by their bounded means, first taking $P\to\infty$ at fixed $w$. Twists by ordinary linear phases preserve the zero-extended $U^k$ norm since all supported cubes lift without wraparound and $k\ge2$. Consequently \eqref{eq:wt-prime} permits replacement by $C_w$ with error tending to zero in the successive limits $P\to\infty$, $w\to\infty$.

For fixed $w$, the whole remaining function of $\pi$, including the box cutoff, is approximable in normalized $\ell^1(G)$ to any fixed precision by a bounded sum of characters of $G$ with uniformly bounded coefficients. Expand the periodic factors into phases, smooth the box boundary within width $\theta P$ at cost $O_w(\theta+1/P)$, and round each frequency vector $\beta$ to $q^{-1}$ times an integral vector. The residual phases as functions of $\pi/q$ have bounded frequencies, so on the smoothed support there is a uniformly bounded equicontinuous family on the torus. Uniform trigonometric approximation proves the assertion. Each character of $\pi$ factors into characters of $i+h_2\pi$ and $i$ because $h_2$ is invertible on $G$. Absorb them and apply the preceding inequality to the remaining $k$ forms, distinguishing $i$. The bound is at most the $U^s(Q_P)$ norm of the first word up to a fixed factor, since $s\ge k-1$ and linear twists disappear for $s\ge2$. By \eqref{eq:wt-word} its integral tends to zero at fixed $w$. Sending the approximation errors to zero in the stated order proves \eqref{eq:wt-goal}.

Finite Fourier expansion and approximation of time functions now allow every periodic multiplier and bounded compactly supported measurable time test, in the limiting law. To pass to $r_j=b_j/a_j\in K$ use a common positive integer $m$ with $m r_j\in\mathcal O$. Substitution of $D_m$ changes the shifts to $m r_j$, giving a fixed sign $\lambda_K(m)^k$ and the periodic multiplier $K_m(z)c(z/m)$ on the slice, set to zero elsewhere. This is periodic modulo
$md\mathcal O$ if $c$ is periodic modulo $d\mathcal O$.
The time test becomes $a(t/m)$ under this change of variables. Thus the same vanishing holds for distinct $r_j$. Since $\lambda_K(a_j n+b_j)=\lambda_K(a_j)\lambda_K(n+r_j)$ away from zeros, this treats the required forms. On compact subsets of $V^\times$ the conversion to ordinary averages is exact.
In the defining measures at scale $L$ the time multiplier is
$\mathrm N(t)1_\Omega(t)$, and at $t=n/L$ one has
$\mathrm N(n/L)/\mathrm N(n)=L^{-D}$. Jordan measurable sets are permitted by approximation, since the marginal in time is absolutely continuous. The excluded part near the coordinate hyperplanes has arbitrarily small upper normalized lattice count by boundedness and ordinary Riemann sums. Every original sequence of scales has such a subsequence, yielding the asserted limit.

Finally for any fixed nonconstant form $an+b$, its squarefree indicator is approximated by periodic exclusions of $\mathfrak p^2\mid an+b$ for $\mathrm N\mathfrak p\le w$. For $w$ large the remaining primes are coprime to $a$. Away from the at most one zero of the form they satisfy $\mathrm N\mathfrak p\ll X^{D/2}$. A nonzero element of $\mathfrak p^2$ has coordinate size $\gg(\mathrm N\mathfrak p)^{2/D}$ by its absolute norm. Packing in one coset therefore bounds the number of hits by
\[
 O\!\left((1+X/(\mathrm N\mathfrak p)^{2/D})^D\right)
   \ll X^D/(\mathrm N\mathfrak p)^2 .
\]
The normalized tail tends to zero as $w\to\infty$ by convergence of the ideal zeta series at two. This proves the squarefree and M\"obius assertions.

For the converse, take a fixed $h$, expand the $2^s$-th power of the local norm, and average over the regular window in \eqref{eq:regular-local}. Distinct cube vertices give zero in the limit by the assumed shift correlations. Coincidences occupy $O_{D,s}(h^{-D})$ of the cubes, since a nonzero signed sum of increments must vanish. Taking the root by H\"older and then $h\to\infty$ finishes the proof.
\end{proof}

\section{Proofs of the main theorems}\label{sec:return}

\begin{proof}[Proof of Theorem~\ref{thm:affine}]
For fixed $s$ and $L$, failure of \eqref{eq:regular-local} supplies a sequence
of side lengths $l_i\to\infty$ and arbitrarily large $X_i$ on which the
averages stay above a fixed positive threshold. Choose $X_i\ge l_i^i$ and
apply Theorem~\ref{thm:short} on the indicated compact annulus. This proves
\eqref{eq:regular-local} at every order. Theorem~\ref{thm:local-chowla}
gives the asserted ordinary correlations.

\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:field}]
We use only the assertion for distinct shifts of $\lambda_K$ in
Theorem~\ref{thm:affine}. On
$Q_H=[0,H)^D\cap\Z^D$ take a finite set $\mathcal W_H$ of observation words
forming an $\epsilon$-net in supremum norm. For a real continuous $F$ of
modulus at most one, the net may consist of actual orbit names
$(F(T^h y))_{h\in Q_H}$. Zero topological entropy and uniform continuity
give $\log|\mathcal W_H|=o_\epsilon(H^D)$. Fix $H$ first.
For $n$ sampled uniformly from $\mathcal O\cap X\Omega$ in a bounded
Jordan region of positive volume the sign word
$(\lambda_K(n+h))_{h\in Q_H}$ converges in distribution to $H^D$
independent fair signs. Indeed every nonempty Walsh moment tends to zero
by the correlation assertion, and exceptions at zero have density zero.

Translation by a fixed element changes the normalized average of a
one-bounded function by $o(1)$ by Jordan measurability. Averaging over the
translations in $Q_H$, approximating the orbit words and taking the
supremum over starting points therefore bounds the limiting absolute
correlation by
\[
 \epsilon+\E \max_{w\in\mathcal W_H}
       \left|H^{-D}\sum_{h\in Q_H}\varepsilon_h w_h\right|
 \le \epsilon+\sqrt{2H^{-D}\log(2|\mathcal W_H|)} .
\]
Here the $\varepsilon_h$ are the independent signs. The inequality follows
by summing their exponential moment bounds over both signs of every word
and optimizing the parameter. Send $H\to\infty$, then $\epsilon\downarrow0$.
Here the average has been divided by the number of lattice points.
Multiplication by $\#(\mathcal O\cap X\Omega)/X^D\to\operatorname{vol}(\Omega)$
returns the stated normalization. Take real and imaginary parts and rescale
for complex observables.
The same reasoning permits any fixed finite periodic multiplier by including
a finite translation system. Approximate $\mu_K$ by $\lambda_K$ times
the exclusions of the finitely many squares $\mathfrak p^2$ with
$\mathrm N\mathfrak p\le w$. The packing bound at the end of
Theorem~\ref{thm:local-chowla} makes the remaining upper density
$O_{\Omega,K}(\sum_{\mathrm N\mathfrak p>w}(\mathrm N\mathfrak p)^{-2})$.
This tends to zero, uniformly in the orbit. Regions of volume zero are
immediate with normalization $X^{-D}$.
\end{proof}

\appendix
\section{A limitation on transfer from the integers}\label{sec:obstruction}

Fix $K\ne\Q$ and the integral coordinates used in Section~\ref{sec:statements}.
Write $\N=\{1,2,\ldots\}$. For a completely
multiplicative sign $f:\N\to\{-1,1\}$ extend the prime values to integral
ideals by the rule $f_K({\mathfrak p})=f(p)$ for $\mathfrak p\mid p$, with complete
multiplicativity. At $z\in\OK\setminus\{0\}$ set
\[
 F_K(z)=f_K((z)),\qquad
 G_K(z)=\mu_K(z)^2 F_K(z),\qquad g(n)=\mu(n)^2 f(n).
\]
Set the two field weights to zero at zero. Here $\mu_K$ has the meaning of Section~\ref{sec:statements}. When $f=\lambda$, the two lifts are exactly the
principal-ideal Liouville and M\"obius weights. The definition uses the
rational prime below each prime ideal, regardless of its residue degree.

\begin{proposition}\label{prop:liftlimit}
There exists such an $f$, depending on $K$,
with the following properties.
\begin{enumerate}
\item For each $k\ge1$, integers $a_i>0,b_i$ with $a_i b_j\ne a_j b_i$
for $i\ne j$, periodic $c$ on $\Z$, and $u_i\in\{f,g\}$, one has
\[
 \lim_{X\to\infty}\frac1X\sum_{n\le X}c(n)
             \prod_{i=1}^k u_i(a_i n+b_i)=0 .
\]
Here $n\ge1$ and nonpositive arguments are omitted. Fixed additional
squarefree indicators of positive-slope affine forms are also permitted.
Both $f$ and $g$ are uniformly orthogonal to continuous observations
of zero-entropy systems on the integers.
\item On the coordinate boxes $Q_L=[1,L]^D\cap\Z^D$, $D=[K:\Q]$, both
$\E_{z\in Q_L} F_K(z)$ and $\E_{z\in Q_L}G_K(z)$ tend to strictly
positive limits. Thus both lifted weights correlate with the constant
observation on a one-point system.
\end{enumerate}
\end{proposition}

\begin{proof}
\emph{Choice of primes.}
Let $\mathcal B$ consist of the unramified rational primes having no degree-one
prime above them in $K$. This set has prime density $\delta>0$. In fact
the Galois group of a normal closure acts transitively on the $D$
embeddings. Its mean number of fixed points is one by orbit counting.
The identity has $D>1$ fixed points, so some element fixes none.
The residue degrees at an unramified prime are the cycle lengths of
Frobenius in this action. Applying Chebotarev to the union of conjugacy
classes with no fixed point proves the assertion, as in
\cite[Section~4]{Burness}.
Partial summation then gives
\[
 \sum_{\substack{p\le y\\p\in\mathcal B}}\frac1p
       =(\delta+o(1))\log\log y.
\]
Choose the signs $f(p)$ independently and fairly on $\mathcal B$, and set all
other prime signs equal to $1$. A rational prime from $\mathcal B$ has
harmonic cost $1/p$ on the integers. In $K$ each prime above it has
reciprocal norm at most $1/p^2$. For example, in $K=\Q(i)$ these are exactly the
primes $p\equiv3\pmod4$. Such a prime divides $m+in$ precisely when it
divides both coordinates, an event of density $p^{-2}$. In this case
$f(m^2+n^2)=1$ away from the origin since inert prime exponents in a
norm are even. The ideal lift $F_K(m+in)$ instead counts the inert
exponents in the ideal, with no doubling.

\medskip\noindent\emph{Affine correlations on the integers.}
Fix the forms $L_i(n)=a_i n+b_i$ and a periodic $|c|\le1$.
Initially take $u_i=f$ and denote the normalized sum by $S_X$, for
integral $X$. Choose an integer $r$ with $r\delta>4$. Expanding the
$2r$-th absolute moment and bounding the periodic coefficients by one
gives
\[
 \E_f |S_X|^{2r}\le
 \Pr_{n_1,\ldots,n_{2r}\in[1,X]}
 \left(\text{every }p\in\mathcal B\text{ has even valuation in }
         \prod_{t=1}^{2r}\prod_{i=1}^k L_i(n_t)\right).
\]
The event requires all arguments positive. The inequality follows
because the expectation of each random-sign product is zero or one.

Omit the finitely many primes dividing a slope or a determinant
$a_i b_j-a_j b_i$ for $i\ne j$, and all primes $\le2k$.
For every remaining $p\in\mathcal B$, let $E_p$ be the event that exactly one
of the $2rk$ values is divisible by $p$ and that value is not divisible
by $p^2$. This event is forbidden. Under independent uniform residues
of the $2r$ variables modulo $p^2$ it has probability
\[
 d_p=2rk\,(p^{-1}-p^{-2})(1-k/p)^{2r-1}
        =2rk/p+O_{r,k}(p^{-2}).
\]
Indeed the $k$ roots modulo $p$ are distinct, and each lifts uniquely
to a root modulo $p^2$.

Set $y=\exp(\sqrt{\log X})$ and take the even integer
$J=2\lfloor(\log X)^{1/4}\rfloor$. Use only the remaining primes up to
$y$. For any subset $A$ of at most $J$ such primes the Chinese remainder
theorem gives
\[
 \Pr\Big(\bigcap_{p\in A}E_p\Big)=\prod_{p\in A}d_p+
          O_r\bigg(X^{-1}\prod_{p\in A}p^2\bigg).
\]
Indeed a single uniform integer in $[1,X]$ has total variation error
at most the modulus divided by $X$, and there are $2r$ independent
variables. Upper Bonferroni through order $J$, followed by lower
Bonferroni through order $J+1$ in the independent residue model, gives
\[
 \E_f |S_X|^{2r}\le
 \prod_p(1-d_p)+\frac{(\sum_p d_p)^{J+1}}{(J+1)!}
                +O_r((J+1)y^{3J}/X).
\]
Both errors are smaller than every negative power of $\log X$. Since
$\sum_p d_p=(rk\delta+o(1))\log\log X$, the moment is at most
$(\log X)^{-rk\delta+o(1)}$.

For $X_j=\lfloor\exp(\sqrt j)\rfloor$ these moments are summable. Thus
$S_{X_j}\to0$ almost surely. Bounded summands and $X_{j+1}/X_j\to1$
give every $X$. Intersect the probability-one events over the countably
many form systems and residue indicators. Linearity gives every periodic
$c$. Each squarefree multiplier is approximable in mean by finitely
many periodic square exclusions. Indeed for $w$ exceeding the prime
divisors of the slopes, the omitted primes cost
$O_L(\sum_{p>w}p^{-2}+X^{-1/2})$ for each form $L$, by counting residues
up to $p\ll_L\sqrt X$. This proves the first correlation assertion.

\medskip\noindent\emph{Uniform disjointness on the integers.}
Fix a realization satisfying the preceding assertions. For fixed $H$ the
word $(f(n+h))_{0\le h<H}$ converges in distribution under uniform
sampling of $n\le X$ to independent fair signs, since all nonempty
products have limiting mean zero. Take any zero-entropy compact metric
system $(M,T)$ and continuous real $|A|\le1$. Its observation words of
length $H$ admit a supremum norm $\epsilon$-net $\mathcal W_H$ of
actual words with $\log|\mathcal W_H|=o_\epsilon(H)$.
Sliding the average by the $H$ shifts costs $O(H/X)$ uniformly over
the starting point. The upper limit of the absolute correlation,
with the supremum over the point taken before the limit, is at most
\[
 \epsilon+\E_\varepsilon\max_{w\in\mathcal W_H}
 \left|H^{-1}\sum_{h<H}\varepsilon_h w_h\right|
 \le \epsilon+\sqrt{2H^{-1}\log(2|\mathcal W_H|)} .
\]
The last bound follows by the exponential moment inequality for fair
signs. Send $H$ to infinity and then $\epsilon$ to zero. A finite
periodic factor preserves zero entropy, so the same squarefree
approximation proves the conclusion for $g$. Scaling and taking real
and imaginary parts suffice for complex observations.

\medskip\noindent\emph{Positive means over the field.}
Write $q=\Nm{\mathfrak p}$ and $\sigma_{\mathfrak p}=f(p)$ for $\mathfrak p\mid p$. For any fixed
finite set of prime ideals the valuations of uniformly sampled $z\in Q_L$
converge jointly to independent geometric variables with probabilities
$(1-1/q)q^{-j}$ for $j\ge0$, by the Chinese remainder theorem and lattice
counting. Thus the limits for the two weights are respectively
\[
 \prod_{{\mathfrak p}}\frac{1-q^{-1}}{1-\sigma_{\mathfrak p} q^{-1}},
 \qquad
 \prod_{{\mathfrak p}}(1-q^{-1})(1+\sigma_{\mathfrak p} q^{-1}).
\]
To justify the tails, a nonzero element of an ideal $\mathfrak a$ has
coordinate norm at least $c_K(\Nm\mathfrak a)^{1/D}$, since its absolute
field norm is divisible by $\Nm\mathfrak a$. The same lower bound holds
for distances between distinct elements. Consequently the proportion
of points in $\mathfrak a$ is $O_K(1/\Nm\mathfrak a)$ by packing, with
no points when $\Nm\mathfrak a$ exceeds a constant times $L^D$.
The negative signs occur only above $\mathcal B$, so
\[
 \sum_{\sigma_{\mathfrak p}=-1} q^{-1}\le D\sum_{p\in\mathcal B}p^{-2}<\infty,
 \qquad \sum_{{\mathfrak p}}q^{-2}<\infty.
\]
These two sums control the omitted negative signs and square exclusions.
Both products have positive factors and summable deviations from one.
\end{proof}

\begin{remark}
This argument does not use \eqref{eq:hecke}. In general $F_K$ need
not agree with $f$ on rational elements of $\mathcal O$. The rule
$f_K(\mathfrak p)=f(p)$ was chosen because it takes the Liouville
function to the principal-ideal Liouville function. The example leaves
open arguments using the extra information that $\lambda(p)=-1$ at
every rational prime.
\end{remark}


\begin{thebibliography}{OAI26b}
\bibitem[Bur]{Burness} Timothy C. Burness,
\href{https://seis.bristol.ac.uk/~tb13602/docs/permgroups_14.pdf}{\emph{Topics in permutation group theory}},
lecture notes, Section~4.
\bibitem[GT12]{GT} Ben Green and Terence Tao,
\emph{The quantitative behaviour of polynomial orbits on nilmanifolds},
Ann. of Math. (2) \textbf{175} (2012), no.~2, 465--540.
See also \href{https://annals.math.princeton.edu/2014/179-3/p08}{\emph{On the quantitative distribution of polynomial nilsequences---erratum}},
Ann. of Math. (2) \textbf{179} (2014), no.~3, 1175--1183.
\bibitem[GTZ12]{GTZ} Ben Green, Terence Tao and Tamar Ziegler,
\emph{An inverse theorem for the Gowers $U^{s+1}[N]$-norm},
Ann. of Math. (2) \textbf{176} (2012), no.~2, 1231--1372.
\bibitem[Hu26]{Hecke} Boyang Hu,
\emph{A seven-eighths zero-free half-plane for unitary Weil $L$-functions},
preprint, \href{https://hexagonmath.org/pdf/2610.00216v2}{Hexagon 2610.00216v2} (2026).
\bibitem[Kai23]{Kai} Wataru Kai,
\emph{Linear patterns of prime elements in number fields},
\href{https://arxiv.org/abs/2306.16983}{arXiv:2306.16983}.
\bibitem[KT01]{KT} Nets Hawk Katz and Terence Tao,
\emph{New bounds on Kakeya problems},
\href{https://arxiv.org/abs/math/0102135}{arXiv:math/0102135}.
\bibitem[Len23]{Leng} James Leng,
\emph{Efficient equidistribution of nilsequences},
\href{https://arxiv.org/abs/2312.10772v5}{arXiv:2312.10772v5}.
\bibitem[LSS24]{LSS} James Leng, Ashwin Sah and Mehtaab Sawhney,
\emph{Quasipolynomial bounds on the inverse theorem for the Gowers
$U^{s+1}[N]$-norm}, \href{https://arxiv.org/abs/2402.17994}{arXiv:2402.17994}.
\bibitem[OAI26a]{ETG} OpenAI,
\href{https://github.com/openai/math/blob/main/preprints/Euclidean-geometry-in-the-asymptotic-spectrum-of-tensors-November-24-2026/paper.pdf}{\emph{Euclidean geometry in the asymptotic spectrum of tensors}},
OpenAI Math Release, preprint, November 24, 2026.
\bibitem[OAI26b]{ATG} OpenAI,
\href{https://github.com/openai/math/blob/main/preprints/Arithmetic-tensor-geometry-December-11-2026/paper.pdf}{\emph{Arithmetic tensor geometry}},
OpenAI Math Release, preprint, December 11, 2026.
\bibitem[Sar]{Sarnak} Peter Sarnak,
\href{https://publications.ias.edu/sites/default/files/MobiusFunctionsLectures(2)_0.pdf}{\emph{Three lectures on the M\"obius function, randomness and dynamics}},
lecture notes, Institute for Advanced Study.
\bibitem[Sun19]{Sun} Wenbo Sun,
\emph{Sarnak's conjecture for nilsequences on arbitrary number fields and applications},
\href{https://arxiv.org/abs/1902.09712v2}{arXiv:1902.09712v2}.
\bibitem[Voj26]{V} Vlado Vojdanovski,
\emph{Ordinary Chowla correlations of all orders},
preprint, \href{https://hexagonmath.org/pdf/2612.02033v2}{Hexagon 2612.02033v2} (2026).
References to Appendix~A use the 98-page version of December 14.
\bibitem[WZ25]{WZ} Hong Wang and Joshua Zahl,
\emph{Volume estimates for unions of convex sets, and the Kakeya set conjecture
in three dimensions}, \href{https://arxiv.org/abs/2502.17655}{arXiv:2502.17655}.
\end{thebibliography}
\end{document}